\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amsthm,amssymb,mathtools,enumitem,booktabs,longtable,array}
\usepackage[margin=28mm,headheight=15pt,footskip=12mm]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{RGB}{22,56,91}
\definecolor{refblue}{RGB}{27,78,108}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=refblue,urlcolor=refblue,bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}

\allowdisplaybreaks[2]
\setlist{topsep=5pt,itemsep=2pt}
\hypersetup{pdftitle={Explicit Cohomological Degrees of Relative Deligne-Lusztig Varieties in Classical Types},pdfauthor={Yifeng Zhang},bookmarksdepth=2}
\title{\bfseries Explicit Cohomological Degrees of Relative Deligne--Lusztig Varieties in Classical Types}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Relative Deligne--Lusztig varieties realize induction from a
Levi subgroup with a prescribed coefficient.
For the classical groups the character rules determine
alternating multiplicities, while individual cohomology
groups require an absolute degree.
We give explicit formulas for the compact degree and
Frobenius weight of every constituent for a negative cycle
in types \(B,C,D,{}^2D\) and for each elementary unitary
word, with arbitrary unipotent inner label.
Iteration gives the complete bigraded multiplicities for
every minimum of a signed elliptic class over every finite field.
\end{abstract}

\section{Introduction}\label{intro}

A virtual character records the difference between even
and odd multiplicities. Even if a constituent is known
to occur just once, its sign only gives the parity of the
degree. This distinction arises already in the varieties
introduced by Deligne and Lusztig \cite{DL}. Given a
connected reductive group \(G\) over
\(\overline{\mathbb F}_q\) and a Frobenius \(F\) defining
an \(\mathbb F_q\)-structure, one prescribes the position
of a flag relative to its Frobenius image. Compactly
supported cohomology carries commuting actions of \(G^F\)
and a power of Frobenius. Lusztig determined these actions
in basic cases, including Coxeter elements and longest
elements \cite{LusCox,Luslongest}. The parametrizations
in \cite{LusChars,Carter,GeckMalle,LSunitary} make it
possible to ask for the degree directly in terms of the
character label.

The question is particularly concrete for a Levi subgroup
with one distinguished cycle on its torus. In type \(A\)
the character operation is addition of a rim hook. In the
other classical types one uses the two rows of a symbol.
For the character formulas see Asai's rule in
\cite{MalleAsai} and the corrected Fourier calculation of
Larsen, Taylor and Tiep \cite[\S3.1 and Theorem~4.8]{LTT}.
Harish--Chandra restriction provides a second operation on
the labels \cite{DVV,DVVU}. We compare the two operations
by taking invariants for the unipotent radical of the
stabilizer of an isotropic line. The degrees are determined
by the strata in this comparison and the possible weights
of their cohomology.

Digne, Michel and Rouquier \cite{DMR} developed the geometry
of galleries, sequences of flags with prescribed successive
positions, and their Hecke trace formula. The parabolic
galleries of Digne and Michel \cite{PDM} allow a coefficient
from the Levi. Dudas \cite{DudasQuotient,DudasGL} used
quotients by unipotent radicals to compute the elementary
degrees in split type \(A\), subject to the full-twist
input supplied by Bonnaf\'e, Dudas and Rouquier
\cite{BDR}. In the setting of generic blocks
\cite{BMM,BM97}, Craven \cite[Definition~1.2 and
Conjecture~1.3]{CravenII} predicted degrees using the
roots of a quotient of generic degrees. The arithmetic for
unitary hooks and signed cohooks in cyclic defect occurs
in \cite[\S\S11.2--11.4]{CravenII}. See also
\cite[proof of Proposition~9.2, Proposition~11.2
and \S11.2]{CravenI}. Here the inner label can have
arbitrary size relative to the cycle.

Several earlier calculations determine individual cases.
Digne and Michel \cite[Theorem~12.4]{DMEnd} give the
complete cohomology for the fourth root of the full twist
in split \(D_4\) with two negative cycles of length two.
Dudas \cite[Proposition~3.13 and Remark~3.14]{DudasQuotient}
computes the principal series in type \(B_n\) with one
inner coordinate and cycle size \(n-1\), for both the
trivial and the Steinberg coefficient. For sizes two and
one the principal series of the ordinary variety also
appears in \cite[Proposition~5.6]{Barinaga}. We obtain the
degrees and Frobenius eigenvalues of the remaining series
as well. The Coxeter calculations in
\cite{DudasCox,MullerSym,MullerUni} give comparisons for
one cycle. In the unitary group with one new coordinate and
trivial coefficient, the complement of a Hermitian
hypersurface was studied by Hotta and Matsui
\cite[proof of Theorem~1]{HottaMatsui}. Imai and Tsushima
\cite[\S6.1]{ImaiTsushima} give the induction description
and also treat the symplectic line variety
\cite[Lemma~7.10, Remark~7.11 and Proposition~7.12]{ImaiTsushima}.

For periodic braids, Eteve \cite[Theorems~1.0.7--1.0.9
and~3.5.2]{Eteve} proves disjointness under geometric
hypotheses that apply, in particular, to the separated
signed blocks. B.~Zhang \cite[Theorem~85.1, Corollary~90.2
and \S90.2]{BZhang} proposes broader results for periodic
elements and describes degrees for ordinary flags by a
complex of bimodules. For the words used here,
\cite[Theorem~1.1 and Corollary~12.7]{ZConcentration}
determines the support, multiplicities and weights for
arbitrary inner rank and shows that each pair of labels
has at most one cohomological degree. We use these
statements as inputs. The problem addressed below is to
find that degree. Even in the unitary case the geometry
depends on the residue of the size modulo eight. The
four calculations give a single formula involving the
positions of the occupied integers in a partition display.

In the signed types we also apply the answer to elliptic
classes. Their minimal representatives and the criterion
for disjointness in distinct degrees are given in
\cite[Theorem~1.1 and Lemma~4.1]{ZDisjoint}. The
classification of positive classes \cite{ZClass} and the
criteria for positive partitions \cite{ZPart} select
families of such classes. Our chain rule calculates every
multiplicity even when the same constituent occurs in
several degrees.

Here are the conventions for the main result. Coefficients are
\(K=\overline{\mathbb Q}_\ell\), with \(\ell\nmid q\).
If a common power \(F^e\) fixes the data, weight \(j\)
means absolute value \(q^{ej/2}\) for its eigenvalues.
A bidegree \((i,j)\) means compact cohomological degree \(i\)
and weight \(j\). A relative step is the cohomology of a
parabolic Deligne--Lusztig variety with coefficient given by
a unipotent representation of the Levi, trivial on the
auxiliary torus. Unipotent representations are the irreducible
constituents detected by at least one ordinary Deligne--Lusztig
virtual character with trivial torus character. By a cycle
of size \(b\) we mean an increase from inner size \(m\) to
\(m+b\) using the following words. Products in the Weyl group
act on vectors from the rightmost factor first, and \(s_i\)
interchanges coordinates \(i,i+1\). The inner Levi has
its roots on the first \(m\) coordinates in the signed
types. In unitary type it has the adjacent simple roots
within the interval from \(\lceil b/2\rceil+1\) to
\(\lceil b/2\rceil+m\). We retain the torus on the
remaining coordinates.
\begin{itemize}
\item In split \(B,C\) use
\(v=s_{m+b-1}\cdots s_1\,t\,s_1\cdots s_m\), with \(t\) the
first sign change. In \(D,{}^2D\) use \(tv\) for \(m>0\)
and \(vt\) for \(m=0\), cancelling the final two sign changes at \(m=0\)
and using \(ts_1t\) at \(m>0\). In type \(D\) the source may have either form in positive
rank. Each step interchanges the split and twisted forms,
with the split convention at rank zero.
\item In the unitary group use \(s_1\cdots s_{m+(b-1)/2}\)
for odd \(b\). For \(b=2r\) set
\(v=(s_1\cdots s_{m+r-1})(s_{m+2r-1}\cdots s_r)\).
Use \(v\) for \(r\) even and \(v^2\) for \(r\) odd and
greater than one. At \(b=2\) allow the empty word and
the additional word \(v^2\).
\end{itemize}
The words specify positive galleries, so that a square retains
both copies. Products with an empty range are empty.

In unitary type the inner label is a partition
\(\mu\) of \(m\). Its beta-set of size \(k\) is
\(S=\{\mu_i+k-i:1\le i\le k\}\), with zero padding,
where \(k\) is at least the number of parts. Taking
\(k\ge m+b\) displays every move.
A symbol is an unordered pair of finite sets \(A,B\) of
nonnegative integers, taken up to increasing all entries by
one and adjoining zero in both rows. Call this operation a
shift. A symbol is reduced when the two rows do not both
contain zero. If \(l=|A|+|B|\),
its rank and defect are
\[
   \sum_{x\in A}x+\sum_{x\in B}x-\lfloor(l-1)^2/4\rfloor,
      \qquad \big||A|-|B|\big|.
\]
At rank \(m\) the source has odd defect in \(B,C\), defect
\(0\bmod4\) in split \(D\) and \(2\bmod4\) in twisted \(D\).
We use the trivial group at rank zero, tori at orthogonal
rank one and the even orthogonal groups at ranks two and
three as in Section~\ref{b:cycles}. To display every move apply \(b\) shifts to a reduced
representative. Put
\(S_{>a}=\{s\in S:s>a\}\), with the same convention for rows.

\begin{theorem}\label{mainB}
For every inner size \(m\ge0\), cycle size \(b\ge1\) and
prime power \(q\), the following rules give all constituents
of the indicated relative inductions. In the single steps
\textup{(i)} and \textup{(ii)} each resulting individual label
occurs once, in the specified bidegree.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In \(B,C,D,{}^2D\) put \(k=\lfloor(|A|+|B|)/2\rfloor\).
Move \(x\in A\) to \(y=x+b\notin B\) in the opposite row.
Use both row orders and discard duplicate targets. Equal rows
in split \(D\) at positive rank carry two separate labels.
For either choice at an end the rule is
\[
             j=2(m+y-k),\qquad i=j+|A_{>x}|+|B_{>y}|.
\]
\item In unitary type move \(x\in S\) to \(y=x+b\notin S\).
For the empty word at \(b=2\) take \((i,j)=(0,0)\).
Otherwise put \(c=1\) for odd \(b\), \(c=2\) for \(4\mid b\)
and \(c=4\) for \(b\equiv2\pmod4\). Then
\[
 \begin{aligned}
 j&=c(m+y-k),\\
 i&=j+c|S_{>y}|+
      \sum_{\substack{0<h<b\\x+h\in S}}
       \left(2\left\lfloor\left(\tfrac12+\tfrac{c}{2b}\right)h
                         \right\rfloor+1-h\right).
 \end{aligned}
\]

\item For a sequence of steps form a matrix at each step,
with target labels indexing rows and source labels indexing
columns. A nonzero entry is \(z^it^j\) from
\textup{(i)} or \textup{(ii)}. Their product, with the last
step on the left, records the multiplicities in every
bidegree. For fixed size and the same choice of word
throughout, all paths with the same endpoints have the same
bidegree.
\item In the signed types let \(g=w\) in split type and
\(g=wt\) in \({}^2D\). Here the diagram action \(\theta\)
is the identity in split type and conjugation by \(t\) in
\({}^2D\). The twisted class consists of the elements
\(xw\theta(x)^{-1}\). It is elliptic when the sign product
on every cycle of \(g\) is negative. For any representative
of minimum Coxeter length in such a class, start at rank
zero and use \textup{(i)} in weakly increasing order of
cycle sizes. The coefficient of \(z^it^j\) at each final
label is its multiplicity in bidegree \((i,j)\) on the
ordinary Deligne--Lusztig variety of that representative.
\end{enumerate}
\end{theorem}

Section~\ref{prelim} fixes the geometric and combinatorial
conventions and states the concentration and comparison
results used in the proofs. Section~\ref{bd:section}
obtains bounds from complementary braids and from the
longest unitary word. Section~\ref{coh:section} proves the
formula in types \(B,C\), including a table of eigenvalues
for two cycles of sizes \(b,1\). Section~\ref{dcoh:section}
treats the two even orthogonal forms. Section~\ref{godd:section}
states the common unitary formula and proves the odd case.
Section~\ref{gfour:section} handles multiples of four.
Sections~\ref{gsq:section} and~\ref{gtail:section} treat
sizes congruent to six and two modulo eight, respectively,
and complete the proof of Theorem~\ref{mainB}.

\medskip
\section*{Use of AI}

During the preparation of this work, OpenAI ChatGPT and Codex were
used to assist with literature searches, proof drafting and
revision, the development of computational checks, and manuscript
preparation.
The computational methods and their verification records are
identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.

\noindent{\small\emph{Accompanying archive.} \texttt{Degrees\_checks.zip}.\par}
\begingroup
\setcounter{tocdepth}{1}
\tableofcontents
\endgroup

\section{Preliminary}\label{prelim}

\subsection{Flag galleries and coefficients}\label{p3:section}

Choose an \(F\)-stable Borel pair \(T\subset B\), with \(T\)
a maximal torus. Write \(\mathcal B=G/B\),
\(\Gamma=G^F\), \(W=N_G(T)/T\), \(S\) for the simple
reflections, \(\theta\) for the action of \(F\) on \(W\)
and \(N=\dim\mathcal B\) for the number of positive roots.
We use \(S\) also for a partition display when the group
is understood. Write \(\ell(w)\) for length, \(\dot w\)
for a chosen lift of \(w\), and \(w_0\) for the longest
element. For \(I\subseteq S\) let \(P_I=L_I U_I\) be the
standard parabolic with Levi containing \(T\) and unipotent
radical \(U_I\). Its Weyl group is \(W_I=\langle I\rangle\).
For a coordinate interval in type \(A\) we take just the
adjacent interchanges within it.

The position of \(gB,g'B\) is \(w\) if
\(g^{-1}g'\in B\dot w B\). Over a fixed initial flag this
cell is affine of dimension \(\ell(w)\). For partial flags
one takes the shortest representative of the corresponding
parabolic double coset. A positive braid is a word of simple
generators modulo braid relations. Its length is the
number of letters and \(\beta\) denotes its projection to
\(W\) by the indicated simple reflections. The positive lift
\(\mathbf w\) of \(w\) uses a reduced expression. We put
\(\Delta=\mathbf w_0\) and \(\pi=\Delta^2\), and use
\(\mathbf b^*\) for reversal of a word without inverting the
letters. The braid monoid embeds in the braid group
\cite[Theorem~1.1]{Paris}. A gallery for
\(\mathbf b=\mathbf s_1\cdots\mathbf s_L\) has successive
positions \(s_i\), and its final flag is the \(F\)-image
of the first. Write \(X_F(\mathbf b)\) for this variety
and \(X(w)=X_F(\mathbf w)\). All steps are strict unless
equality is explicitly allowed. A length-additive string
has a unique algebraic subdivision by the Bruhat cell
coordinates, so a change of reduced expression preserves
the variety \cite{Springer,GP,DMR}.

A relative position \(c\) returning the types carries
\(\theta(I)\) to \(I\) on simple roots. Its lift is
\[
 Y(\dot c,P_I)=
 \{gU_I:g^{-1}F(g)\in U_I\dot c F(U_I)\},\qquad
 F_c=\operatorname{Ad}(\dot c)F\big|_{L_I}.
\]
The right group \(L_I^{F_c}\) acts freely over the parabolic
gallery. For a relative word use the lift
\(\widetilde X_I(\mathbf c)\) with the intermediate
parabolics retained and the product of the lifts defining
\(F_c\). We use the compatible pinned lifts and the torsor
and rotation results of \cite[Proposition~7.14,
Lemma~7.18 and Lemmas~7.22--7.23]{PDM}. Rotation moves
an initial segment to the end with \(F\) applied to it,
transporting the Levi action by the corresponding based
isomorphism. A full turn induces Frobenius. In particular
such maps give isomorphisms on cohomology after transporting
the local label. All lifts and group actions are considered
over a common splitting power \(F^e\), chosen to agree on
the Levi with \(F_c^e\) and to fix all finite right groups
pointwise. We write \(Q=q^e\) and \(\Phi=(F^e)^*\).

The coefficient space of an irreducible module has trivial
Weil action. For a cover with a left and a right action the
actions on cohomology use inverse pullback, giving a
bimodule. Relative induction from the label \(\mu\) means
\[
 \mathsf R_{\mathbf c}(\mu)=
 R\Gamma_c(\widetilde X_I(\mathbf c),K)
           \otimes_{K L_I^{F_c}}\mu ,
\]
with the auxiliary torus factors understood. In the ordinary
case use \(R\Gamma_c(X_F(\mathbf b),K)\). Write \(H^i\)
for the cohomology of such a complex, with
\(H^i(C[a])=H^{i+a}(C)\). Summing the generalized
\(\Phi\)-eigenspaces of absolute value \(Q^{j/2}\) under
a fixed complex embedding gives the exact weight functor
\(\operatorname{Gr}^W_j\). A Tate twist \((-1)\) increases
weight by two. The multiplicity polynomial of a target
\(\rho\) is
\[
 P_\rho(C;z,t)=
  \sum_{i,j}z^it^j\dim_K\operatorname{Hom}_\Gamma
      (\rho,\operatorname{Gr}^W_j H^i(C)).
\]
We write \(P^G_{\rho,\mathbf b}\) for an ordinary gallery,
\(P^{\rm rel}_{\rho\mu,\mathbf c}\) for a relative one,
and \(a^{\rm rel}_{\rho\mu}=P^{\rm rel}_{\rho\mu,\mathbf c}(-1,1)\)
when the relative word is fixed. We often suppress the
variables \(z,t\). The ordinary Euler character is denoted
by \(R_w\) for the word \(\mathbf w\).

Let an inner gallery, called a probe, have positive word
\(\mathbf h\) on \(W_I\) with Frobenius \(F_c\). The
contracted product of \cite[Proposition~7.19 and
Corollary~7.20]{PDM} gives
\begin{equation}\label{b:trans}
 P^G_{\rho,\mathbf h\mathbf c}
    =\sum_\mu P^{\rm rel}_{\rho\mu,\mathbf c}P^I_{\mu,\mathbf h}.
\end{equation}
Here \(P^I\) is the ordinary polynomial on the inner group.
Indeed, tensoring over a finite group in characteristic zero
is exact. The K\"unneth isomorphism then adds the degrees
and multiplies the eigenvalues, also for nonreduced words.
The same argument works for nested relative words. For a
strict relative word of length \(L\) with unipotent
coefficient all constituents are unipotent, \(L\le i\le2L\)
and \(j\le i\). The trivial target occurs only from the
trivial source, once at \((2L,2L)\), and the Steinberg
target occurs only from the Steinberg source, once at
\((L,0)\) \cite[Corollary~7.35]{PDM}.

\subsection{Geometric operations and line restriction}

We use compact base change, proper base change, the projection
formula, invariance under universal homeomorphisms and the
localization triangle \(j_!j^*C\to C\to i_*i^*C\to\)
for an open immersion \(j\) and its closed complement \(i\)
\cite{Milne,DeligneWeilII,BBDperverse}. In particular an
affine bundle of rank \(u\) contributes \(z^{2u}t^{2u}\).
The multiplicative group contributes \(z+z^2t^2\).
For a punctured line bundle the Gysin map is cup product
with its first Chern class \cite{DeligneCycles,Milne}.
When the class vanishes the two contributions add in the
graded character, by the long exact sequence. This issue
arises when two equal simple steps have fixed endpoints.
The intermediate flag varies over an affine line for equal
endpoints and a projective line minus two points otherwise
\cite[Proposition~3.2.10]{DMR}. For a smooth variety of pure
dimension \(L\) the dualizing complex is \(K[2L](L)\).
Weights in ordinary degree \(i\) are at least \(i\), and
in compact degree \(i\) they are at most \(i\).

For a connected algebraic group with Frobenius \(\varphi\),
the map \(h\mapsto h^{-1}\varphi(h)\) is a finite \'etale
torsor under left translation by the fixed group
\cite{Lang}. The map \(h\mapsto h\varphi(h)^{-1}\) has
the analogous right action. Compact cohomology of a finite
torsor downstairs is the invariant part upstairs by
averaging, also with pulled-back coefficients. We use
\(X\times^H Y\) for the quotient by
\((x,y)\mapsto(xh,h^{-1}y)\) when the first factor is a
right torsor.

For an \(F\)-stable parabolic the ordinary Harish--Chandra
induction of a representation of \(L_I^F\) is inflation to
\(P_I^F\) followed by group induction. Its adjoint is
\(U_I^F\)-invariants. Both are exact in our coefficients.

Write \(R^H_T(\xi)\) for ordinary Deligne--Lusztig induction
of a character \(\xi\) of a rational maximal torus of \(H\).
For the trivial character these are the characters \(R_w\).
Harish--Chandra restriction of a unipotent irreducible
\(\chi\) to an \(F\)-stable standard Levi \(L_I\) has only
unipotent constituents. In fact, if \(\xi\ne1\), then
\[
 \langle\chi^{U_I^F},R^{L_I}_T(\xi)\rangle
     =\langle\chi,R^G_T(\xi)\rangle=0
\]
by \cite[\S7.8 and Proposition~8.2]{DL}. Remove all
unipotent constituents from \(\chi^{U_I^F}\). The remaining
genuine character is orthogonal to every \(R^{L_I}_T(\xi)\),
now including \(\xi=1\), so it has dimension zero by
\cite[(7.6.3)]{DL}. In particular any separate line torus
acts trivially on the invariants. We call an irreducible
cuspidal when every restriction to a proper rational
parabolic vanishes. A Harish--Chandra series consists of the
constituents induced from a given cuspidal pair, up to rational
conjugacy. For the principal series the pair is a maximally
split torus with its trivial character.

\subsection{Ordinary flags and the full twist}\label{b:ordinary}

For each unipotent label \(\rho\), let \(m_\rho\) be
the least length of an ordinary strict gallery containing
\(\rho\). All such shortest words are reduced and support
\(\rho\) in bidegree \((m_\rho,m_\rho)\) only. The same
minimum works for the dual label
\cite[Proposition~3.3.21 and Corollary~3.3.22]{DMR},
\cite[Lemma~6.2]{ZConcentration}. On a strict word of
length \(L\) each occurrence satisfies
\[
 \max(L,j)\le i\le L+(j-m_\rho)/2 .
\]
On the weight-\(j\) multiplicity space, \(\Phi\) acts by
\(\zeta_\rho Q^{j/2}\), with one root of unity
\(\zeta_\rho\) for the given label and field power,
independent of word and degree
\cite[Theorems~5.1 and~6.3]{ZConcentration}.
For the finite phase see also \cite[Corollary~3.3.4]{DMR}.

For a unipotent label \(\chi\) write \(P_\chi(X)\) for
its generic degree, the polynomial giving its dimension
as a function of the field size. Let \(a_\chi\) and
\(A_\chi\) be the lowest and highest exponents and set
\[
 d_\chi=2N-A_\chi,\qquad C_\chi=k_\chi=d_\chi-a_\chi ,
\]
using \(N\) in the group of \(\chi\).
For positive braids \(\mathbf b,\mathbf c\) with
\(\mathbf b\mathbf c=\pi^h\), the full-twist and complement
identities are
\begin{align}
 P^G_{\rho,\pi\mathbf b}(z,t)
   &= z^{2d_\rho}t^{2C_\rho}P^G_{\rho,\mathbf b}(z,t),
       \label{b:ft}\\
 P^G_{\rho,\mathbf c}(z,t)
   &= z^{2h d_\rho}t^{2h C_\rho}
          P^G_{\rho^\vee,\mathbf b^*}(z^{-1},t^{-1}).
          \label{b:comp}
\end{align}
Twisted braid conjugacy preserves the multiplicities with
their Frobenius action. These are the results of
\cite[Theorems~4.1--4.2]{BDR} with the Weil comparison
of \cite[Theorem~7.1]{ZConcentration}. In particular
one may pass between minima in a twisted class by
\cite[Theorems~3.1--3.2]{HN}. Indeed the connecting
length-preserving conjugations \(y=ax\theta(a)^{-1}\)
have \(ax\) or \(x\theta(a)^{-1}\) length additive. They
give respectively
\(\mathbf a\mathbf x=\mathbf y\theta(\mathbf a)\) or
\(\mathbf x\theta(\mathbf{a^{-1}})=\mathbf{a^{-1}}\mathbf y\)
on positive lifts. On any ordinary positive word the
weight-graded Euler character is the Hecke character trace
of \cite[Corollary~3.3.8(i)]{DMR}, in particular the same
for conjugate lifts.

For later use we also recall the effect of a central quotient
of connected reductive groups compatible with \(F\).
Restriction identifies their unipotent categories, including
the corresponding relative inductions, right adjoints and
the action of a common field power. One may therefore pass
to the adjoint ambient group, keeping its full torus in
each Levi. The comparison respects diagram automorphisms
and nested induction \cite[Proposition~3.1 and
Corollary~3.2]{ZConcentration}.

\subsection{Partitions, character signs and inner probes}\label{b:linear}

Write \(U_n=\mathrm{GU}_n(q)\) for the group of isometries
of a nonsingular Hermitian form and \(U_0=1\). The
unipotent characters of \(U_n\) and \(\mathrm{GL}_n(q)\)
are indexed by partitions \(\lambda\vdash n\) with
\((n)\) trivial and \((1^n)\) Steinberg. Write
\(\lambda'_j=\#\{i:\lambda_i\ge j\}\) and
\(n(\lambda)=\sum_i(i-1)\lambda_i\).
A box \((i,j)\) has content \(j-i\) and hook length
\(\lambda_i-j+\lambda'_j-i+1\). The degree product for
a partition gives \(a_\lambda=n(\lambda)\),
\(A_\lambda=\binom n2-n(\lambda')\)
\cite{Carter,GeckMalle}. In particular
\(C_\lambda=\binom n2+\sum_{(i,j)\in\lambda}(j-i)\).

The integers of a beta-set are called beads. Moving \(x\)
to a vacancy \(y=x+d\) adds a rim hook of size \(d\), a
connected skew shape with no \(2\)-by-\(2\) square. Its
contents run from \(x-k+1\) to \(y-k\) and its height
(number of rows minus one) is the number of beads strictly
between \(x\) and \(y\), by reordering the beta-set.
The residue classes modulo \(d\) are runners. Reading
the levels of the occupied positions of each runner as
a beta-set gives the \(d\)-quotient. Sliding all beads
as far down as possible toward zero gives the \(d\)-core.

We use the ordinary symmetric function conventions of
\cite{JamesKerber,Macdonald}. Schur functions \(s_\lambda\)
are orthonormal, and
\(p_\xi=\prod_j p_{\xi_j}=\sum_\lambda\chi_\lambda(\xi)s_\lambda\)
for power sums and symmetric-group characters.
Multiplication by \(p_d\) adds a rim hook of size \(d\)
with sign \((-1)^{\rm height}\) by the Murnaghan--Nakayama
rule. We use the skew Schur function \(s_{\lambda/\mu}\),
adjoint to multiplication by \(s_\mu\), and the Pieri
rule that multiplication by \(h_i=s_{(i)}\) adds \(i\)
boxes in distinct columns. For a ribbon (a rim hook),
the skew Schur function is the alternating sum of the
products of \(h_i\) for its row lengths with any subset
of consecutive row boundaries removed. The sign is
\((-1)\) to the number removed, by expansion of the
Jacobi--Trudi determinant.

For \(w\in S_n\) the split and unitary expansions are
\begin{equation}\label{half:LS}
 R_w^+=\sum_\lambda\chi_\lambda(w)\rho_\lambda^+,\qquad
 R_w^-=\sum_\lambda(-1)^{d_\lambda}
                 \chi_\lambda(ww_0)\rho_\lambda^- .
\end{equation}
See \cite{LSunitary,DVV} and \cite[Lemma~8.2]{ZConcentration}
for the sign. All these labels are self-dual. If
\(\psi_l\) is the algebra map \(p_j\mapsto p_{lj}\), an
outer cycle of \(l\) blocks with return label \(\nu\)
and stationary inner label \(\mu\) contributes the
coefficient of \(s_H\) in \(s_\mu\psi_l(s_\nu)\) to the
Euler multiplicity of \(H\), multiplied by the three
label signs in \eqref{half:LS}. In fact a torus parameter
\(\xi\) on the inner factor and \(\zeta\) on the return
factor give \(p_\xi\psi_l(p_\zeta)\). Each return cycle
of length \(j\) runs through \(lj\) positions in the
ambient permutation. Inverting the two character tables
proves the assertion.

The empty split gallery and the unitary gallery of
\(\Delta\) contain each label \(\lambda\) with
multiplicity \(\chi_\lambda(1)\) in bidegree \((0,0)\)
and \((d_\lambda,C_\lambda)\), respectively. For the
unitary word \(\mathbf b\Delta\) every occurrence satisfies
\(i\ge d_\lambda+\ell(\mathbf b)\) and
\(i-j\ge a_\lambda\)
\cite[Lemma~8.2 and Corollary~8.3]{ZConcentration}.
Finally choose inner probes with torus parameters running
through all cycle types. At \((z,t)=(-1,1)\) the matrix
\(P^I\) of ordinary multiplicities is invertible by
\eqref{half:LS}. Consequently
\begin{equation}\label{rwt:calibrate}
                  P^{\rm rel}=P^G(P^I)^{-1}
\end{equation}
over the rational function field, by \eqref{b:trans}.

\subsection{Signed degrees, branching and Coxeter varieties}

A symbol has the rank and defect in Section~\ref{intro}.
The labels with equal rows in split even orthogonal type
are called degenerate. A hook of size \(b\) moves an entry
to a vacancy \(b\) positions higher in the same row, and a
cohook moves it to the other row. Reading the rows as
beta-sets gives two partitions, an ordered pair of which
is called a bipartition \cite{LusChars,MalleAsai}.

For a symbol \(Z\) of rank \(m\) with \(l\) entries, list the entries
as \(x_1,\ldots,x_l\), retaining their rows. Put
\[
 Q_h=\prod_{j=1}^h(X^{2j}-1),\qquad
 c_l=\sum_{\substack{0<i<l\\i\equiv l\bmod 2}}\binom i2 .
\]
Set \(H_m=1\) in \(B,C\) and at rank zero, and
\(H_m=X^m+1\) or \(X^m-1\) in positive rank in split or
twisted \(D\), respectively. For entries \(i,j\) set
\(\eta_{ij}=1\) in the same row and \(-1\) in different rows.
Put \(h_Z=\lfloor(l-1)/2\rfloor\) for unequal rows and
\(h_Z=l/2\) for equal rows. Each individual label has degree
\[
 2^{-h_Z}X^{-c_l}\frac{Q_m}{H_m\prod_i Q_{x_i}}
 \prod_{i<j}\bigl(X^{\max(x_i,x_j)}
                  -\eta_{ij}X^{\min(x_i,x_j)}\bigr).
\]
These are the classical degree products
\cite[\S4.4]{GeckMalle}, \cite[pp.~467, 471, 476]{Carter},
\cite[(10.2)--(10.4)]{CravenII}.
Both labels of an equal-row symbol of positive rank have the same exponents.

\smallskip
\noindent\emph{Branching and the Coxeter cases.}
In a unipotent Harish--Chandra series of signed type
with nondegenerate cuspidal symbol
(unequal rows), read each member's bipartition by treating
the two rows as beta-sets, longer row first.
If the bipartition has size \(j\),
Harish--Chandra induction with a unipotent
\(\mathrm{GL}_d(q)\) factor has the multiplicities for
\(W(B_j)\times S_d\subset W(B_{j+d})\). In the split even
orthogonal principal series use
\(W(D_j)\times S_d\subset W(D_{j+d})\), with
\(W(D_0)=W(D_1)=1\). The two constituents of an equal
bipartition in positive rank stay distinct. For \(j=0\)
take the embedding associated to the chosen maximal isotropic
parabolic. The other choice is graph conjugate. This is the Howlett--Lehrer comparison in the labeling
of \cite[Proposition~4.4.29]{GeckMalle} and \cite[\S3]{MalleAsai}.
In \(\mathrm{GU}_n(q)\) for \(n\ge2\), restriction along an isotropic line to
\(\mathrm{GL}_1(q^2)\times\mathrm{GU}_{n-2}(q)\) removes a
two-hook in all possible ways with multiplicity one. The labels
with no such removal are the staircases
\cite[Lemma~4.10 and Corollary~4.11]{DVVU}.
Over an algebraically closed field of any characteristic, in a
nonsingular quadratic space of dimension \(2n\), maximal totally
isotropic spaces \(M,M'\) lie in the same special orthogonal
orbit exactly when \(n-\dim(M\cap M')\) is even
\cite[Propositions~4.2, 4.4 and 4.5]{BKLPR}.

In split \(B_d,C_d\) a Coxeter word uses each simple reflection
once. The quotient of its variety by the
rational unipotent radical of the line parabolic is a Levi
Coxeter variety times \(\mathbb G_m\)
\cite[Theorem~2.6 and Corollary~2.10]{LusCox},
\cite[Proposition~1.2]{MullerCox}. The rank-two eigenvalues
are \(1,q,q^2,-q\), with distinct simple eigenspaces
\cite[Table~7.3]{LusCox}, \cite[Theorem~2.7]{DudasCox}.
For odd \(q\), the symplectic Coxeter calculation gives the
principal-series bipartitions \(((a),1^{d-a})\) in degree
\(d+a\) with eigenvalue \(q^a\), \(0\le a\le d\), and the
rank-two cuspidal series \(((a-1),1^{d-a-1})\) in degree
\(d+a-1\) with eigenvalue \(-q^a\), \(1\le a<d\)
\cite[Theorem~5.1, Proposition~5.3 and Remark~5.4]{MullerSym}
(Theorem~21, Proposition~23 and Remark~24 in the arXiv version).
Here a zero part is omitted. Also for odd \(q\), on the
unitary Coxeter variety of size \(2r+1\) (one simple reflection
per diagram orbit) the hooks \((a+1,1^{2r-a})\) have
degree \(r+\lfloor a/2\rfloor\) and \((F^2)^*\)-eigenvalue
\((-q)^a\), \(0\le a\le2r\)
\cite[\S\S4.2--4.3]{MullerUni}. For a related relative
calculation in \(B_n\), with \(s_0\) the sign change and
\(s_i\) the adjacent interchanges, Dudas treats the word
\(s_{n-1}\cdots s_1s_0s_1\) with inner simple set
\(\{s_0\}\). For \(n\ge2\), with trivial inner coefficient
there is one principal-series constituent in each degree \(n+k\),
\(1\le k<n\), and in \(2n+2\). With Steinberg coefficient
there is one in each degree \(n+k\), \(1\le k\le n\)
\cite[Proposition~3.13 and Remark~3.14]{DudasQuotient}.

For sizes two and one in \(B_3\), the principal series in
\cite[Proposition~5.6]{Barinaga} has multiplicities
\(1,2,2,1\) at \((5,0),(6,4),(7,6),(10,10)\).
For two negative two-cycles in split \(D_4\) the exponent in
\cite[Theorem~12.4]{DMEnd} is half our weight. For nonisotropic unitary
lines, the parabolic quotient is the complement of
\(\sum_i x_i^{q+1}=0\) in projective space. For its
cohomology with trivial coefficient see
\cite[proof of Theorem~1]{HottaMatsui} and
\cite[(4.5) and \S6.1]{ImaiTsushima}.

\subsection{Signed cycles and unitary words}\label{b:cycles}

For \(e_i\mapsto\eta_i e_{\sigma(i)}\) with
\(\eta_i=\pm1\), use all signs in \(B,C\) and require
\(\prod\eta_i=1\) in \(D\). Multiply on the right by
\(t^\epsilon\) for the Weyl coset, with \(\epsilon=1\)
in \({}^2D\) and zero otherwise. The positive root
directions are \(e_j\pm e_i\) for \(j>i\), together
with \(e_i\) in \(B,C\). Thus \(N=n(n-1+\delta)\)
with \(\delta=1\) in \(B,C\) and zero otherwise.
In even orthogonal ranks zero through three take the trivial
group, a torus, \(A_1\times A_1\) and \(A_3\), respectively.
The graph interchanges the rank-two factors. At positive
split rank its only nontrivial label orbits are the pairs
at equal rows \cite[Proposition~3.7]{MalleHeight},
\cite[\S10]{ZConcentration}.

A negative cycle has sign product \(-1\).
For a step from \(m\) to \(m+b\) put
\begin{equation}\label{sga:cycle}
  v=(s_{m+b-1}\cdots s_1)t(s_1\cdots s_m).
\end{equation}
Take \(c=v\) for \(B,C\), and \(c=tv\) at \(m>0\) or
\(c=vt\) at \(m=0\) in even orthogonal type. Each such
step interchanges the two orthogonal forms. These
representatives have length \(2m+b-1+\delta\).

For \(r\) cycles of size \(b\), one may instead order the
\(br\) outer coordinates \((j,h)\), \(0\le j<b\),
\(1\le h\le r\), by increasing
\(\sin(\phi_h+j\pi/b)\) for
\(0<\phi_1<\cdots<\phi_r<\pi/(2b)\). In this angular order
advance \(j\) by one on each cycle and negate on return.
Write \(g_E\) for this action. For inner graph exponent
\(\eta\), put \(c=(t_I^\eta\oplus g_E)t^\epsilon\), where
\(t_I\) changes the first inner sign. In \(B,C\) both
exponents vanish. Otherwise \(\epsilon\equiv\eta+r\bmod 2\),
with \(\eta=0\) for empty inner interval \(I\).
The length is \(br^2-(1-\delta)r+2mr\). Concatenating
the successive blocks of a negative cycle list in increasing
order gives a reduced minimum, in either ordering
\cite[Lemma~4.1]{ZDisjoint},
\cite[Lemma~4.1 and Theorem~11.3]{ZConcentration}.
For the two orderings the relative graded multiplicities
agree, including the weights
\cite[Theorem~12.6]{ZConcentration}.

In unitary type now write \(d\) for the cycle size, put
\(n=m+d,\ p=\lceil d/2\rceil,\ r=\lfloor d/2\rfloor\)
and take \(I=[p+1,p+m]\). Let \(\omega\) be reversal of
all coordinates. The outer positions are \(L_i=i\)
for \(1\le i\le p\) and \(H_i=n+1-i\) for \(1\le i\le r\).
In the conventions of \cite[\S10]{PDM} the words are
\begin{equation}\label{gum:words}
\begin{aligned}
 d=2r+1:\quad&c=s_1\cdots s_{m+r},\\
 d=2r:\quad&v=(s_1\cdots s_{n-r-1})(s_{n-1}\cdots s_r),\qquad
 c=v^k,\qquad
 k=\begin{cases}
  1&r\text{ even},\\
  2&r\text{ odd},\ r>1,\\
  0\text{ or }2&r=1 .
 \end{cases}
\end{aligned}
\end{equation}
The positive lift of the displayed square retains both
factors. Except for that square at \(d=2\) these words
are reduced. On \(I\) the permutation \(c\omega\) acts
by reversal. Its outer action is a \(d\)-cycle. For odd
\(d\) it is \((L_1,H_1,\ldots,L_r,H_r,L_p)\). For even
\(d\) it is \(v^{r+k}\), where \(v\) has outer cycle
\((L_1,\ldots,L_r,H_1,\ldots,H_r)\).

\subsection{Concentration, support and weights}\label{b:input}

By \cite[Theorem~1.1, \S12 and Corollary~12.7]{ZConcentration}
the moves of Section~\ref{intro} give exactly the one-step
constituents, each once. For equal sizes with fixed word
choice, the multiplicity counts paths and each pair of
endpoints has a unique bidegree if it occurs. For a signed block
or unitary step as above put \(L_c=\ell(\mathbf c)\) and
use the following parameters.
\[
\begin{array}{l|ccc}
  & D & K_0 & L_c\\ \hline
 \text{signed } b^r &2b&1&br^2-(1-\delta)r+2mr\\
 \text{unitary odd }d &2d&1&m+(d-1)/2\\
 \text{unitary even }d&d&k&k(2m+d-1)
\end{array}
\]
With the inner and ambient full twists \(\pi_I,\pi_G\),
one has \cite[(12.1), (12.4) and Theorem~12.6]{ZConcentration}
\begin{align}
 (\mathbf c\theta)^D&=(\pi_G\pi_I^{-1})^{K_0},
   &L_c&=\tfrac{2K_0}D(N_G-N_I),\label{rwt:power}\\
 j/2&=(K_0/D)(C_\rho-C_\mu)
    =L_c-\tfrac{K_0}D(a_\rho-a_\mu+A_\rho-A_\mu).
       \label{rwt:shift}
\end{align}
For \(d=2\), \(k=0\) is ordinary induction and \(k=2\)
adds the relative full twist. In the remainder \(k\) usually
denotes the size of a beta-set, not the word exponent.

Here are four more precise signed inputs.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For a negative cycle remove \(y\) from row \(V\) of
the target, placing \(x=y-b\ge0\) in the other row \(U\).
The corresponding Euler coefficient is
\begin{equation}\label{rwt:asai-sign}
 (-1)^{1-\delta+\#\{u\in U:u<x\}+\#\{v\in V:v<y\}}.
\end{equation}
For an ordinary line restriction lower one entry by one
in its own row, with sign \(+1\). Discard duplicates,
keeping each individual label. These are the negative
and positive cases of \cite[Proposition~12.4]{ZConcentration},
using \cite{MalleAsai,LTT}. An ordinary line step from
orthogonal rank zero goes to the split torus.
\item All signed labels are self-dual. For a fixed target
of a single negative cycle, the rows of the ordinary inner
probe matrix indexed by the possible sources are independent
at \((-1,1)\). One can invert a square minor on those rows
\cite[Lemmas~12.3 and~12.5]{ZConcentration}.
\item In \(B,C\) a block with \(b>m\) is called separated.
Distinct source labels then have disjoint target supports
and the absolute Euler coefficients are the multiplicities
\cite[Theorem~10.1]{ZConcentration}. The twist relation
and weight formula above hold even without this restriction.
\item In even orthogonal type let \(U_{m,\eta}\) be the
one-step functor, \(D_{m,\eta}\) its right adjoint and
\(\tau_m\) the graph action. After forgetting the Weil
structure, applying the graph at either end leaves
\(U_{m,\eta}\) unchanged up to isomorphism. The composite
\(D_{m,\eta}U_{m,\eta}\) has a filtration with \(b\)
identity terms, \(b\) graph terms when \(m>0\), and
the additional terms
\[
 \begin{cases}
 U_{m-b,1-\eta}D_{m-b,1-\eta} &m>b,\\
 2U_{0,0}D_{0,0} &m=b,\ \eta=1,\\
 0 &\text{otherwise}.
 \end{cases}
\]
See \cite[Theorem~11.1 and proof of Theorem~11.3]{ZConcentration}.
The graph preserves \(a,A\), so the weight is also unchanged.
\end{enumerate}

\subsection{The double coset calculation for an odd unitary cycle}
\label{b:exchange}

One auxiliary word will be the twisted cube of an odd-cycle
word. To specify exactly which facts about relative induction
will be used for it, we recall the double coset calculation
of \cite[\S\S9.2--9.5]{ZConcentration}. Work here without
Weil structures. In the unipotent free monodromic Hecke
category of the general linear group, \(\Delta_w,\nabla_w\)
are the standard and costandard objects for the position
\(w\), the extensions by zero and by direct image of the
shifted free torus local system. Products are convolution.
In particular \(\nabla_{w^{-1}}\) is inverse to \(\Delta_w\).
The free local system retains the completed group algebra of
cocharacters as monodromy. We use only the following
consequences of the trace identification
\cite[Theorem~6.1.1]{EteveFM},
\cite[Theorems~5.1.1 and~5.1.3]{EteveJordan}.

For \(c\) carrying \(\theta(I)\) to \(I\) as based systems,
write \(\gamma_c=\operatorname{Ad}(\Delta_c)\mathcal F\),
where \(\mathcal F\) is Frobenius pushforward.
The composite of induction and its right adjoint on the
source has a filtration indexed by \(W_I\)-double cosets.
For a coset \(D\) let \(x\) be its shortest element,
\(j_D\) the stratum inclusion and \(e_x\) the object on
its closed cell corresponding to the free torus local
system. The term uses the restriction
\(j_D^!\gamma_c(\nabla_x)\), with both Levi actions
\cite[Lemmas~9.2--9.3 and (9.8)]{ZConcentration}.
A costandard with index outside \(D\) has zero such
restriction, by standard--costandard orthogonality.
Multiplying a costandard of index \(z\) on the right by
\(\nabla_{s_i}\) gives the term of index \(zs_i\) once
without shift. Terms retaining \(z\), called omissions,
are possible only at \(z(i)>z(i+1)\).
For multiplication on the left by \(\Delta_{s_i}\) use
\(s_i z\), and omissions require
\(z^{-1}(i)<z^{-1}(i+1)\). These follow from the two
rank-one triangles \cite[Lemma~2.4.19]{EteveGeneric},
\cite[proof of Lemma~9.6]{ZConcentration}.

Suppose the outer permutation \(c\omega\) is a single
\(d\)-cycle. In applying the coset test one may sort the
outer coordinates by a permutation \(p_0\) within the two
outer intervals, provided \(c'=p_0c\theta(p_0^{-1})\)
satisfies the analogous positive braid identity.
The criterion in \cite[(9.10)--(9.11) and Lemma~9.4]{ZConcentration}
uses \(g'=-c'\omega\) and a real vector \(z\) satisfying
\begin{equation}\label{gum:angular}
 (g'+g'^{-1})z=\lambda z,\qquad
 z|_I=0,\qquad z_{L_1}<\cdots<z_{L_p}<0<z_{H_r}<\cdots<z_{H_1}.
\end{equation}
For the odd cycle sort the values
\((-1)^{j+1}\sin((j+\xi)\pi/d)\), \(0\le j<d\),
\(0<\xi<1/2\), along the cycle starting at \(L_1\).
Subtracting a common angle inside the sines gives a path.
The successive intervals of angle \(\pi/d\) have the
same number of crossings of coordinate walls. The sorting
identity and the formula \(\lambda=2\cos(\pi/d)\)
are proved in \cite[\S9.4]{ZConcentration}.

Under these hypotheses the only possible contributions are
\(d\) rotations, each giving the identity, and, if \(m\ge d\),
the coset \(D_*\) mapping every outer coordinate into \(I\).
Indeed the two Bruhat comparisons in
\cite[(9.10)]{ZConcentration} force the outer submatrix to
commute with the cycle. Its zero columns form an invariant
set, hence are either all or none. The coset \(D_*\) is
unchanged by the sorting, so its calculation can use the
original coordinates. Its shortest element \(x\) swaps
\(L_i\) with \(B_i=p+i\) and \(H_i\) with
\(D_i=n-r+1-i\), fixing \(J=[2p+1,n-2r]\).
Let \(a\) be the corresponding word on the inner interval
adjoining \(d\) to \(m-d\). Suppose \(h=ac\) has additive
length, gives the same cycle on the exchanged sets and
reversal on \(J\) after multiplication by \(\omega\), and
satisfies \(xh=h\theta(x)\). The sufficient test is
\begin{equation}\label{gum:exchange}
                   j_{D_*}^!\gamma_h(\nabla_x)\simeq e_x.
\end{equation}
In this case the exchange gives induction at size \(m-d\)
after its right adjoint. More precisely, if \(R_{m-d}\)
denotes that induction, the term is \(R_{m-d}R_{m-d}^R\).
The relabeling of the auxiliary tori fixes the coefficient
and the two shifts cancel. This is the identification of
the term and the removal of the inner correction in
\cite[(9.7)--(9.9), (9.12) and \S9.6]{ZConcentration}.
We will check the hypotheses directly for the cube.

\section{Consequences for relative degrees}\label{bd:section}

\subsection{Relative complements}
For a strict relative gallery of length \(L\ge0\) denote an
actual occurrence by \((\rho,\mu;i,j)\), using the source
\(\mu\), the target \(\rho\), the degree \(i\) and weight \(j\).
With a common field power we have
\begin{equation}\label{bd:general}
       \max(L,j)\le i\le L+j/2,\qquad
       i\le L+(j+m_\mu-m_\rho)/2 .
\end{equation}
The lower bound is \cite[Corollary~7.35(ii)--(iii)]{PDM}.
It and the last upper bound also follow
after tensoring with the first occurrence of \(\mu\), by
Theorem~6.3 of \cite{ZConcentration} and actual transitivity. To see the
other upper bound, the parabolic gallery is smooth of dimension
\(L\). Before imposing Frobenius each successive partial flag
varies in the orbit of the specified relative position. The
two parabolic types are carried to one another by an element
preserving their positive subsystems. Thus the orbit over a
fixed endpoint is an affine space of dimension the length,
by the unipotent root coordinates outside that subsystem.
Reversal gives smoothness over either endpoint, and imposing
the graph is transverse since the differential of Frobenius
is zero and the final projection is smooth. The
covering version is a finite torsor by \cite[Lemma 7.18]{PDM}.
On any such smooth variety the weights of \(H_c^i\) are between
\(2i-2L\) and \(i\), by duality and the bounds for ordinary
cohomology. The relative multiplicity space is a direct
summand. This proves \eqref{bd:general}.

In split \(B,C\), take a separated block \(b^r\), so \(r\ge1\)
and \(b>m\), with relative positive lift \(\mathbf c\) as in
Section~\ref{b:cycles}. At most one source label contributes
to a fixed target by Section~\ref{b:input}\textup{(c)}.
Write \(d=2b\), \(L=\ell(\mathbf c)\), and
\[
 \Delta N=N_G-N_I,\quad
 \Delta a=a_\rho-a_\mu,\quad
 \Delta A=A_\rho-A_\mu,\quad \Delta m=m_\rho-m_\mu .
\]
Write \(\pi_G,\pi_I\) for the full twists. The braid
\(\mathbf c\) commutes with all inner generators, by the
length-additive relations on positive inner simple roots.
By \eqref{rwt:power},
\(\mathbf c^d=\pi_G\pi_I^{-1}\) and \(dL=2\Delta N\).

\begin{proposition}\label{bd:bounds}
Let \(e=j/2,\ x=i-L\), and set \(T=2(\Delta N-\Delta A)\).
For every nonzero summand one has
\begin{align}
 de&=2\Delta N-\Delta a-\Delta A, \nonumber\\
 \max(0,2e-L)&\le x\le e,\label{bd:first}\\
 \max(0,(d-1)(2e-L))&\le T-x\le(d-1)e,\label{bd:complement}\\
 L+e+\Delta a-\Delta A+\tfrac12\Delta m
       &\le i\le L+e-\tfrac12\Delta m.\label{bd:probes}
\end{align}
Only integers with sign \((-1)^i=\operatorname{sgn}
a_{\rho\mu}^{\rm rel}\) are allowed. Thus \(\Delta a=0\)
forces \(i=2e\), \(\Delta A=\Delta N\) forces \(i=L\), and
\(\Delta m=\Delta A-\Delta a\) gives
\(i=L+e-\Delta m/2\).
\end{proposition}

\begin{proof}
The weight and the sign follow from \eqref{rwt:shift} and
\cite[Theorems~10.1 and~12.2]{ZConcentration}.
Equation \eqref{bd:general} proves \eqref{bd:first} and the
upper bound of \eqref{bd:probes}. We justify carefully the
use of the positive complement. Put
\[
 \mathbf v=(\mathbf c^*)^{d-1},\quad
   L'=(d-1)L,\quad
   i'=4\Delta N-2\Delta A-i,\quad
   j'=2(2\Delta N-\Delta a-\Delta A)-j=(d-1)j .
\]
Here star reverses a positive word. We show that
\((i',j')\) actually occurs on the relative word \(\mathbf v\)
from a label of first length \(m_\mu\) to \(\rho^\vee\).
This is enough for all the stated inequalities, even if local
labels cannot be distinguished by a single torus character.

The equality \(\beta(\mathbf v)=c^{-(d-1)}=c\) shows that
the product lifts of \(\mathbf v\) and \(\mathbf c\) in the
normalizer differ by a torus element. Lang's theorem on that
torus for \(F_c=\operatorname{Ad}(\dot c)F\) identifies the
two Levi Frobenii by conjugation by an element of the torus.
This preserves the standard Borel of the Levi and every probe
type. After taking a common field power it preserves the Weil
action as well.

Take any positive lift \(\mathbf h\) of an element of \(W_I\)
and set \(\mathbf h'=\pi_I\mathbf h^{-1}\), a positive braid.
The two positive products
\[
       (\mathbf h'\mathbf c^*)(\mathbf h\mathbf v)=\pi_G,
                 \qquad \mathbf h'\mathbf h=\pi_I
\]
follow from centralization and reversal. For a polynomial \(P\)
put \(P^\iota=P(z^{-1},t^{-1})\).
The full-twist complement formula of Theorem~7.1 of \cite{ZConcentration}
applied first in \(G\) and then in the Levi gives
\begin{align*}
 P^G_{\rho^\vee,\mathbf h\mathbf v}
 &=z^{4N_G-2A_\rho}t^{2C_\rho}
                  (P^G_{\rho,\mathbf c(\mathbf h')^*})^\iota\\
 &= |a_{\rho\mu}^{\rm rel}|\,z^{i'}t^{j'}
                         P^I_{\mu^\vee,\mathbf h}.
\end{align*}
For the second equality use the single supporting local label
in split \(B,C\), commute the inner braid past \(\mathbf c\),
and use actual transitivity. This applies also to the possibly
nonreduced inner braid. All the signed labels here are
self-dual by \cite[Lemma~12.3 and the paragraph following it]{ZConcentration}.

The left side is a sum
\(\sum_\nu P^{\rm rel}_{\rho^\vee\nu,\mathbf v}P^I_{\nu,\mathbf h}\)
of polynomials with nonnegative coefficients. For each
\(\nu\) with \(P^{\rm rel}_{\rho^\vee\nu,\mathbf v}\ne0\)
take a shortest probe for \(\nu\) as
\(\mathbf h\). The equation forces \(m_\nu\ge m_\mu\).
Now take a shortest probe for \(\mu^\vee\). At least one
\(\nu\) contributes and every contributing local term has
degree and weight \(m_\mu\), by Lemma~6.2 of \cite{ZConcentration}.
Hence the relative bidegree on this probe is precisely
\((i',j')\). In particular \(i+i'=4\Delta N-2\Delta A\).

Apply \eqref{bd:general} to this occurrence with
\(i'-L'=T-x\). The result is \eqref{bd:complement} and
the lower bound in \eqref{bd:probes}. If \(\Delta a=0\), then
\(T=d(2e-L)\), so the two lower bounds add to \(T\) and are
equalities. If \(\Delta A=\Delta N\), then \(T=0\) and
\(x=0\). The remaining assertion follows by comparing the
endpoints of \eqref{bd:probes}.
\end{proof}

\subsection{A sharper wall in unitary type}
For the unitary labels use \(d_\lambda=2N-A_\lambda\) and
\(k_\lambda=d_\lambda-a_\lambda\) as in
Section~\ref{b:linear}. In particular
\(d_\lambda=N+n(\lambda')\).

\begin{proposition}\label{bd:unitary}
If \(w\in S_n\) and \(\lambda\) occurs in degree \(i\) and
weight \(j\) on the ordinary unitary gallery \(X(w)\), then
\begin{equation}\label{bd:wall}
       0\le i-j\le a_\lambda,\qquad
       0\le i-\ell(w)\le n(\lambda').
\end{equation}
Consequently, for every reduced relative word \(\mathbf c\)
of \eqref{gum:words}, every local \(\mu\) and every target
\(\lambda\) in its relative spectrum,
\begin{equation}\label{bd:uwall}
 0\le i-j\le a_\lambda-a_\mu,\qquad
 0\le i-L_c\le n(\lambda')-n(\mu').
\end{equation}
Here \(i,j\) in \eqref{bd:uwall} refer to the relative
factor only, and \(n(\nu)=\sum_i(i-1)\nu_i\).
\end{proposition}
\begin{proof}
For the upper bounds let \(b=(\mathbf w^*)^{-1}\Delta\),
a positive lift of length \(N-\ell(w)\). By the complement
formula, the corresponding occurrence on \(b\Delta\) has
degree \(2d_\lambda-i\) and weight \(2k_\lambda-j\).
By Corollary~8.3 of \cite{ZConcentration} this degree is at least
\(d_\lambda+N-\ell(w)\) and its excess over the weight
is at least \(d_\lambda-k_\lambda=a_\lambda\).
Rearrangement gives the upper bounds, and
Theorem~6.3 of \cite{ZConcentration} gives the lower ones.

Insert the positive longest inner lift \(\Delta_I\) before
\(\mathbf c\). The product is reduced since \(c\) is minimal
on the left modulo \(W_I\). Each local \(\mu\) is present
on \(\Delta_I\) in degree \(d_\mu\) and weight \(k_\mu\)
by Lemma~8.2 of \cite{ZConcentration}. Thus the ordinary gallery has a
summand in degree \(i+d_\mu\), weight \(j+k_\mu\), and its
length is \(N_I+L_c\). Subtract the inner contributions from
\eqref{bd:wall} and apply \eqref{bd:general}. This proves
\eqref{bd:uwall}. The extra relative full twist when \(d=2\)
is not a reduced word and is governed by its own shift.
\end{proof}

\begin{example}[Selecting the degree by parity]
Take the unitary step of size three from \((3)\) to
\((3,2,1)\). Here \(L_c=4\), \(C_\mu=6\) and
\(C_\lambda=15\), so \(j=(15-6)/3=3\).
The first two bounds in \eqref{bd:general}
leave \(i=4,5\). In the beta-set
\(\{0,1,2,3,4,8\}\) the move is \(3\mapsto6\), of
height one. The hook sign is negative and the ratio
of the signs in \eqref{half:LS} is
\((-1)^{19-6}=-1\). Thus the Euler coefficient is
positive, and concentration forces \(i=4\).
\end{example}

\section{A degree formula for all negative cycles in split types
\texorpdfstring{\(B,C\)}{B,C}}\label{coh:section}

We give a formula without intersection matrices for the entire
relative spectrum in split types \(B,C\).  There is no inequality
between the cycle size and the inner rank.  Write \(m\) for the
inner rank, \(b\ge1\) for the cycle size and \(n=m+b\).  Denote
the sign change at the first coordinate by \(s_0\), and put
\[
   v_{b,m}=s_{n-1}\cdots s_1s_0s_1\cdots s_m .
\]
For a local unipotent label \(\chi\), let \(Y_{b,m}^\chi\)
denote the compact relative cohomology of this word with
coefficient \(\chi\), as in Section~\ref{b:cycles}.
An extra torus has the trivial unipotent label throughout.

\begin{theorem}\label{coh:formula}
Represent \(\chi\) by a symbol \(S=(A,B)\) with \(2k+1\)
entries in its two rows.  For each choice
\[
       x\in A,\qquad y=x+b\notin B ,
\]
take the label \(\rho\) of the symbol
\[
       T=(A\setminus\{x\},B\cup\{y\}).
\]
Allow both orders of the rows, and take sufficiently shifted
symbols to display every move.  Each resulting label occurs
once in \(Y_{b,m}^{\chi}\), and there are no other labels.
Its actual degree and weight are
\begin{equation}\label{coh:degree}
\begin{split}
 i&=2m+2y-\#\{a\in A:a<x\}-\#\{a\in B:a<y\},\\
 j&=2(m+y-k).
\end{split}
\end{equation}
Equivalently \(i-j=\#\{a\in A:a>x\}+\#\{a\in B:a>y\}\).
The same formula holds in angular order, and the matrices
for any repeated block are obtained by multiplying these
one-cycle matrices.
\end{theorem}

The equality of the two formulas for \(i\) uses \(y\notin B\).
The expressions are unchanged by adding one to every entry
and inserting zero in both rows.  To display all additions
one may apply \(b\) shifts to a reduced symbol.  After that
each possible destination of a newly inserted zero is already
occupied on the other row.

\subsection{Weights and the case of one outer coordinate}

Proposition~12.4 of \cite{ZConcentration} gives exactly these
labels in the Euler character.  Indeed for a given target the
changed multiset specifies \(y\).  The two possible directions
of a move change a nonzero signed row difference \(d\) to
\(d+2\) or \(d-2\), of distinct absolute values, since the
number of entries is odd.  There is thus no duplication, and
all coefficients have absolute value one.  At \(n=1\) the
complement of the rational points in the projective line has
the Steinberg character in degree one and the trivial
character in degree two, by localization.  By
Theorem~11.3 of \cite{ZConcentration} these are also the actual
multiplicities.  The self-duality of the labels follows from
Lemma~12.3 of \cite{ZConcentration} as observed there.

We record two consequences of the symbol degree product in
\cite[\S4.4]{GeckMalle} and \cite[p.~467]{Carter}.
For fixed \(2k+1\), up to a factor
independent of the symbol and rank, the generic degree in rank
\(m\) is the product of
\[
 \frac{\prod_{r=1}^m(q^{2r}-1)}
      {\prod_{a\in A\sqcup B}\prod_{r=1}^a(q^{2r}-1)}
\]
and one binomial \(q^{\max(a,a')}\pm q^{\min(a,a')}\) for each
unordered pair of different entry positions.  The plus sign
is used across the two rows.  This description applies to
shifted symbols as well.  In a shift of \(l\) entries the
pairs with the two new zeros cancel the new denominator
factors, leaving \(2q^{\binom l2}\) from the pair of zeros
and the old pairs.  This factor depends only on \(l\).
Hence, writing \(\Delta\) on
an invariant for its target value minus its source value,
\begin{align}
 \Delta(a+A)
  &=n(n+1)-m(m+1)-y(y+1)+x(x+1)+2kb
    =2b(m+k-x),\label{coh:degreeproduct}\\
 \Delta A\big|_{b=1}
  &=2m-2x+\#\{a\in A:a<x\}+\#\{a\in B:a<y\}.
 \label{coh:oneA}
\end{align}
In the second formula a pair contributes one to the increment
of its highest exponent precisely when the other entry is
at most \(x\).  Here \(A\) in \(\Delta A\) is the degree
invariant.  Equations~\eqref{rwt:shift} and~\eqref{coh:degreeproduct}
give the asserted \(j\) for all \(b\).

For \(b=1\) write \(\mathbf v\) for the positive lift of
\(v_{1,m}\).  Then \(\mathbf v^*=\mathbf v\), and
\(\mathbf v^2=\pi_G\pi_I^{-1}\) by \eqref{rwt:power}, where
the \(\pi\)'s denote full twists.  Moreover \(\mathbf v\)
commutes with all inner generators.  For \(h\in W_I\) take its
positive lift \(\mathbf h\) and the positive complement
\(\mathbf h'=\pi_I\mathbf h^{-1}\).  Thus
\((\mathbf h'\mathbf v)(\mathbf h\mathbf v)=\pi_G\).
Writing \(R_{\rho\chi}=P_{\rho\chi}^{\rm rel}(z,t)\) and
\(\iota:(z,t)\mapsto(z^{-1},t^{-1})\), the two complement
identities of Theorem~7.1 of \cite{ZConcentration} and actual transitivity
give
\[
 \sum_\chi R_{\rho\chi}P^I_{\chi,h}
   =\sum_\chi
       z^{4\Delta N-2\Delta A}t^{2(C_\rho-C_\chi)}
                  R_{\rho\chi}^{\iota} P^I_{\chi,h}.
\]
Indeed the reversed first factor is
\(\mathbf v(\mathbf h')^*=(\mathbf h')^*\mathbf v\), and the
inner complement removes the latter probe after inversion.
Only the rows of Lemma~12.5 of \cite{ZConcentration} occur.  A maximal
minor on these rows is nonzero at \((-1,1)\), hence invertible
over \(\mathbb Q(z,t)\).  The coefficients therefore agree
separately.  Since \(R_{\rho\chi}\)
is a monomial when nonzero, \(i=2\Delta N-\Delta A\).
Now \(\Delta N=2m+1\) and \eqref{coh:oneA} prove
\eqref{coh:degree} for \(b=1\).

\subsection{A two-stratum restriction with local coefficients}

We prove the needed quotient calculation explicitly.  This
also verifies the shifts for arbitrary, possibly nonuniform,
local characters.  It is the signed-cycle instance of the
two types of quotients in \cite[\S\S3.1--3.2]{DudasQuotient}.
Write \(\operatorname{res}_n\) for ordinary Harish--Chandra
restriction along the stabilizer of a rational isotropic line
to rank \(n-1\), with trivial coefficient on the split
one-dimensional general linear factor.  Write \(P\) for the
polynomial with terms \(z^i t^j\), retaining the lower labels,
and set \(p=z^2t^2\).

At inner rank zero the open term below is the Coxeter
quotient of \cite[Theorem~2.6 and Corollary~2.10]{LusCox}.
See also \cite[Proposition~1.2]{MullerCox}. In corank one
the extra factor in cohomology is that of \(\mathbb G_m\).
We will need the corresponding calculation with the inner
coefficient for every \(m\).

\begin{lemma}\label{coh:quotient}
Suppose \(b\ge2\).  The complex \(\operatorname{res}_n
Y_{b,m}^\chi\) has an open and closed localization triangle
whose two pieces have polynomials
\begin{equation}\label{coh:pieces}
\begin{array}{ll}
 \text{open}&(z+p)P(Y_{b-1,m}^\chi),\\
 \text{closed}&pP(Y_{b,m-1}^{\operatorname{res}_m\chi})
                 \quad (m\ge1).
\end{array}
\end{equation}
For \(m=0\) the closed term is zero.  The statement uses a
common sufficiently divisible field power for the weights.
\end{lemma}

\begin{proof}
We give the proof for the symplectic and odd special
orthogonal matrix groups.  The reduction to these groups
for the degree theorem is given below.  Write \(V\) for the
natural space over the algebraic closure, \(F\) for the
split semilinear Frobenius, and \((\ ,\ )\) for the alternating
form, or the polar form of the quadratic form \(Q_0\).
We impose the quadratic equation for isotropy throughout the
orthogonal case.  In odd dimension in characteristic two the
polar radical is an anisotropic line.  Thus for a totally
isotropic space \(H\) the map \(V\to H^\vee\) induced by
the polar form is still surjective.  Each nonzero \(a\in H\)
has a dual vector \(a'\) with \((a,a')=1\), which can be
made isotropic by subtracting \(Q_0(a')a\).  Splitting off
this hyperbolic plane leaves the same anisotropic radical.
The construction works locally in families.  Extend a local
flag basis to hyperbolic pairs, then split the remaining
space \'etale locally by successive choices of nonzero isotropic
vectors.  In the quadratic case the cone is smooth at these
vectors since none belongs to the polar radical.  In odd
dimension in characteristic two the last line is the fixed
radical.  Thus the description by isotropic flags and the
bundle splittings below apply also in this characteristic.

\smallskip
\noindent\emph{The base and its local system.}
The parabolic variety has as its points isotropic lines \(D\)
such that
\begin{equation}\label{coh:orbit}
 (D,F^iD)=0\quad(1\le i<b),\qquad (D,F^bD)\ne0.
\end{equation}
The partial flag consists of the successive spans of
\(D,FD,\ldots,F^{b-1}D\), with final space \(R\).
Indeed, in the order \(n,n-1,\ldots,m+1\), the permutation
\(v_{b,m}\) carries the first \(b-1\) coordinate lines of
the standard isotropic flag to the next ones, and the last
to the line dual to the first.  Thus a
pair in this orbit has each successive space equal to the
sum of its predecessor with its Frobenius transform.
Conversely \eqref{coh:orbit} gives precisely that orbit by
extending a hyperbolic basis.  The first \(b\) lines are
independent, since the matrix pairing them with the next
\(b\) iterates is triangular with nonzero diagonal.  The
identifications are morphisms by the constant ranks of these
spans.

Put \(S=FD+\cdots+F^{b-1}D\).  In \(S^\perp/S\) the lines
\(D,F^bD\) give a hyperbolic plane.  Its orthogonal complement
identifies isometrically with each of \(R^\perp/R\) and
\((FR)^\perp/FR\) by taking the corresponding quotient.
Write \(\tau_R:(FR)^\perp/FR\to R^\perp/R\) for this
identification.  On \(R^\perp/R\) use the semilinear map
\[
            \Phi_R=\epsilon\,\tau_R F ,
 \qquad \epsilon=
 \begin{cases}1&\text{symplectic},\\-1&\text{odd orthogonal}.\end{cases}
\]
The coefficient system is the one associated to \(\chi\)
on the torsor of rational isometric frames for \(\Phi_R\)
from the standard rank \(m\) space.  Frames in odd orthogonal
type have the prescribed orientation, induced from the
ambient determinant by the mutually dual isotropic factors.
In characteristic two the latter condition is automatic on
geometric points.  An isometry fixes the unique vector of
quadratic value one on the polar radical and acts symplectically
on the quotient by that radical.  In particular every isometry
has determinant one.  We use the smooth special orthogonal
group, or equivalently the reduced isometry group in this case.

Here is a verification from the defining cover
\(gU_I\) with \(g^{-1}F(g)\in U_I\dot v_{b,m}U_I\).
Choose a representative which acts by \(\epsilon\) on
the inner space.  In odd orthogonal type this compensates
the determinant of the exchange of a hyperbolic pair.
Write \(F_m\) for the standard Frobenius on the inner space
and \(\gamma_g\) for the frame it acquires in \(R^\perp/R\)
by applying \(g\).  If \(F(g)=g u_1\dot v_{b,m}u_2\), the
standard pair of flags is carried to the pair in question by
\(g u_1\).  Its common complement is the inner coordinate
space.  Since \(u_1,u_2\in U_I\) act trivially on the standard
inner quotient, we obtain
\[
       \tau_R F\gamma_g=\gamma_g\,\epsilon F_m,\qquad
       \Phi_R\gamma_g=\gamma_g F_m .
\]
The map \(gU_I\mapsto\gamma_g\) is invariant under the outer
torus of the finite Levi and equivariant for its inner factor.
After an \'etale local choice of a lift \(gU_I\) on the base,
every other rational frame of the prescribed orientation is
uniquely \(\gamma_g h\) with \(F_m(h)=h\) in the inner group.
Thus quotienting the cover by the finite outer torus gives
precisely the rational frame torsor.  In odd orthogonal type
in odd characteristic one can reverse a choice of orientation
by multiplying a frame by the central isometry \(-1\), which
does not change the action on its frame group.

\smallskip
\noindent\emph{Coordinates for restriction.}
Fix rational isotropic vectors \(e,f\) with \((e,f)=1\),
and let \(V_0=\langle e,f\rangle^\perp\).
The unipotent radical \(U\) of the stabilizer of the line
of \(e\) has elements \(u(v,c)\), with \(v\in V_0\), acting by
\[
  e\longmapsto e,\qquad f\longmapsto f+v+ce,\qquad
  z_0\longmapsto z_0-(z_0,v)e\quad(z_0\in V_0).
\]
The scalar \(c\) is free in symplectic type and
\(c=-Q_0(v)\) in orthogonal type.  These formulas follow by
preserving the form and the graded spaces of the line flag.
In both cases \(\dim U=2n-1\).  We take \(U^F\)-invariants
of the localization triangle for \((e,D)\ne0\) and its
complement.  On a free \(U^F\)-space this amounts to taking
compact cohomology downstairs with the descended system,
by finite \'etale descent and exactness of invariants.  On
the closed part we first adjoin auxiliary affine coordinates
to make the action free.

\smallskip
\noindent\emph{The open part.}
For \((e,D)\ne0\) there is a unique \(u\in U\) with
\(D=u\langle f\rangle\).  On quotienting by \(U^F\) the
coordinate is \(x_0=u^{-1}F(u)=u(v,c)\), by Lang's theorem.
The first equation of \eqref{coh:orbit} gives \(c=0\).
The remaining equations say that \(v\) is a nonzero lift
of a line satisfying \eqref{coh:orbit} for \(b-1\) in \(V_0\).
In detail, the normalized \(i\)-th iterate of \(f\) is the
product \(x_0 F(x_0)\cdots F^{i-1}(x_0)\) applied to \(f\).
When \(c=0\) the \(e\)-coefficient is
\(-\sum_{0\le r<s<i}(F^s v,F^r v)\).  After the preceding
vanishings the only possible term is the one at \(r=0,s=i-1\).
This proves the claim, including the final nonvanishing.

In this normalization \(R\) is the span of \(f\) and
\(R_0=\langle v,\ldots,F^{b-2}v\rangle\).  The inner space
is \(R_0^\perp/R_0\) in \(V_0\).  Its transport is exactly
the smaller transport.  Indeed for a representative \(w\)
in \(R_0^\perp\), the vector \(x_0 Fw\) has \(e\)-coefficient
\(-(Fw,v)\).  Correct it to lie in \(R^\perp\) by subtracting
a multiple of \(x_0 F^{b-1}v\) in the transformed final
space.  The resulting class is represented by
\[
               Fw-\frac{(Fw,v)}{(F^{b-1}v,v)}F^{b-1}v ,
\]
precisely the formula for \(\tau_{R_0}F\).  The same factor
\(\epsilon\) enters on both sides.  Thus the coefficient is
pulled back from the smaller variety.
The lifts \(v\) constitute the complement of zero in the
tautological line bundle \(\mathcal L\) on the smaller base
\(X_0\).  The pairing \((v,F^{b-1}v)\) trivializes
\(\mathcal L^{\otimes(1+q^{b-1})}\), so
\(c_1(\mathcal L)=0\) over \(K\).  For the system \(\mathcal M\)
on \(X_0\) the zero-section map in compact cohomology
\[
 H_c^{i-2}(X_0,\mathcal M)(-1)\longrightarrow H_c^i(X_0,\mathcal M)
\]
is cup product with this class.  The exact sequence therefore
gives the two contributions in degrees shifted by one and two,
with a Tate twist \((-1)\) only in the latter, proving the
factor \(z+p\).  Conjugation by the split line torus sends
\((v,c)\) to \((\lambda v,\lambda^2c)\) and acts trivially on
the inner quotient in this normalization.  It acts trivially
on both contributions and hence on cohomology by semisimplicity.

\smallskip
\noindent\emph{The closed part.}
If \((e,D)=0\), all iterates of \(D\) are perpendicular to
\(e\).  The nondegenerate pairing of the two sets of \(b\)
iterates shows that \(R\) projects injectively into \(V_0\)
from \(e^\perp\).  The projected line \(D_0\) satisfies
\eqref{coh:orbit} with the same \(b\).  This is impossible
if \(m=0\).  Otherwise denote the corresponding final
isotropic space by \(R_0\) and put
\(S_0=F D_0+\cdots+F^{b-1}D_0\).

Adjoin a choice of \(u\in U\) with \(uR_0=R\).  Write \(R\)
as the graph of \(r\mapsto\lambda_R(r)e\) on \(R_0\).
For \(u=u(w,c')\) this imposes the \(b\) independent linear
conditions \(-(r,w)=\lambda_R(r)\) for \(r\in R_0\), by
surjectivity of \(V_0\to R_0^\vee\).  Thus the extra choices
form an affine fibration of dimension \(2n-1-b\).
The group \(U^F\) acts on \(u\) by left multiplication.
After quotienting by \(U^F\) we have \(D_0\) and
\(x_0=u^{-1}F(u)=u(v,c)\) with
\[
                       v\in S_0^\perp\subset V_0 .
\]
Indeed consistency of the lifts of \(F^iD_0\), \(1\le i<b\),
means exactly that \(x_0\) fixes \(S_0\) pointwise.
Conversely this condition makes \(uD_0\) and its first
\(b-1\) iterates the prescribed lifts.  The last pairing
is unaffected since the extra coordinates are along \(e\).
The quotient description again uses the finite \'etale Lang
cover on \(U\).

Choose \(a\) spanning \(D_0\) and put \(a'=F^b a\).
Modulo \(S_0\) decompose
\[
   v=v_1+v_2+v_0,\qquad
   v_1\in\langle a\rangle,\quad v_2\in\langle a'\rangle,\quad
   v_0\in W_0=\langle a,a'\rangle^\perp
                            \text{ in } S_0^\perp/S_0.
\]
The space \(W_0\) is canonically the smaller inner quotient.
In the normalization by \(u\), the full inner space is
\(\langle e,f\rangle\perp W_0\).  Its semilinear operator is
\begin{equation}\label{coh:lang}
     \bar x\,\Phi_0,\qquad
     \bar x=u\bigl(v_0,c+(v_2,v_1)\bigr),\qquad
     \Phi_0=(\epsilon F)|_{\langle e,f\rangle}
                            \oplus\Phi_{R_0}.
\end{equation}
Here the symbol \(u(\ ,\ )\) in the inner space denotes its
own line radical \(U_m\).  To check the formula, identify the
source inner quotient for \(FR_0\) by the common complement
\(W_0\).  On that complement \(x_0\) adds the \(e\)-coordinate
\(-(w,v_0)\).  On \(f\) subtract from \(x_0 f\) the multiple
of \(x_0 a'\) with \(a'\)-component \(v_2\), to obtain a
vector perpendicular to \(a\), then discard the \(a\)-component.
The added \(e\)-coordinate is \(c+(v_2,v_1)\), giving
\eqref{coh:lang}.  In the quadratic case this equals
\(-Q_0(v_0)\).  Consequently the parameters \((v,c)\)
map onto all of \(U_m\) with affine fibres of dimension
\((b-1)+2=b+1\).  The free parameters are the lift modulo
\(S_0\) and the two line components.  All these descriptions
are algebraic locally over the projected base, by choosing
local vector bundle splittings.

Finally integrate the coefficient system of \eqref{coh:lang}
over \(\bar x\in U_m\).  The covering
\(a_0\mapsto a_0\Phi_0(a_0)^{-1}\) on this radical identifies
the varying frame system with the one for \(\Phi_0\), by
transport with \(a_0\).  Here \(\Phi_0\) acts on the radical
by conjugation.  This is the Lang cover with right group
\(U_m^{\Phi_0}\).  After choosing a rational frame for
\(\Phi_{R_0}\) and rational dual vectors on the two lines
for \(\epsilon F\) it is the ordinary split Lang cover.
Such frames exist \'etale locally on the projected base.
On \(e,f\) one can take \(\lambda e,\lambda^{-1}f\) with
\(\lambda^{q-1}=\epsilon\).  Write \(\gamma_0\) for the
combined frame.  The frame \(a_0\gamma_0\) for
\(\bar x\Phi_0\) changes under \(a_0\mapsto a_0 h\) by right
multiplication by \(\gamma_0^{-1}h\gamma_0\).  These elements
run through the entire standard rational line radical.
Translations act trivially on the compact cohomology of the
covering affine space by the trace isomorphism.  Its invariant
part with coefficients is consequently the radical invariants
of \(\chi\), shifted by \([-2\dim U_m](-\dim U_m)\).
Changes of rational frame act by the line Levi on these
invariants.  This descends the calculation to the local system
of \(\operatorname{res}_m\chi\), since the split line torus
acts trivially on unipotent Harish--Chandra restriction.
Here \(\dim U_m=2m-1\).

All affine direct images used here are compact trace
isomorphisms, equivariant for the actions on their bases.
The initial extra affine factor cancels on comparing the two
descriptions of the Lang pullback.  The net affine dimension is
\[
              (b+1)+(2m-1)-(2n-1-b)=1 ,
\]
giving \(p\).  This proves the closed formula and the lemma.
\end{proof}

\subsection{Reduction by a corner and the cuspidal case}

\begin{proof}[Proof of Theorem~\ref{coh:formula}]
Induct first on \(b\), and for fixed \(b\) on \(m\).
The case \(b=1\) was proved above.  We know the occurrence
is unique and of half-weight \(e=m+y-k\).  Harish--Chandra
restriction along a line lowers one entry of a symbol by
one within its row, provided the resulting position is
nonnegative and vacant.  This is the \(1\)-hook case of
Proposition~12.4 of \cite{ZConcentration} by adjunction.  At rank one
the line induction of the trivial torus label is the sum of
the trivial and Steinberg characters, in agreement with the
two corners down to rank zero.  Call such
a move a corner.  If \(T\) has a corner, choose one, and
write \(H\) for the resulting lower label.  The coefficient
of \(H\) in the restriction of \(Y_{b,m}^{\chi}\) contains
the desired occurrence in its original degree and weight.
We show that only one of the terms in \eqref{coh:pieces}
can contribute to \(H\) at this weight.

Keep the ordering of the rows throughout, even when they
switch relative lengths.  A corner preserves row lengths,
and the direction of a cohook in any competing description
is forced by the absolute row difference as above.  All
symbols have the same total number of entries, so rowwise
comparisons require no further shifts.  There are three cases.

\smallskip
\noindent\emph{An unchanged corner.}
Suppose the corner neither lowers \(y\) in the second row
nor lowers \(x+1\) to \(x\) in the first.  It is then
available on \(S\), giving a symbol \(S'\).  From \(S\) to
\(H\) there are two distinct losses and two distinct gains
of row positions, without cancellation.  Hence no single
shorter cohook can give \(H\).  The closed route is unique.
If the corner is in the first row, the only gain in the
second row is \(y\), specifying the cohook.  If it is in
the second row, the only loss in the first row is \(x\),
with the same conclusion.  Thus the degree is that for
the same cohook from \(S'\), plus two, as required since
the two counts in \eqref{coh:degree} do not change.

\smallskip
\noindent\emph{The corner at \(x+1\).}
Now \(H\) is obtained from \(S\) by the shorter cohook
\(x+1\mapsto y\), of half-weight \(e\).  The only possible
closed route first lowers \(y+1\) to \(y\) and then moves
\(x+1\) to \(y+1\).  Indeed a first-row corner would have
to lower \(x+1\) to the occupied \(x\) in \(S\), and for
a second-row corner the first-row loss forces the cohook.
The proposed closed route, when possible, has half-weight
\((m-1)+(y+1)-k+1=e+1\).  Hence only the \(z\) factor of
the open route contributes at \(e\).  The degree increases
by one, just as in \eqref{coh:degree} since the shorter
move counts the extra entry \(x\) below its source.

\smallskip
\noindent\emph{The corner at \(y\).}
Now \(H\) comes from \(x\mapsto y-1\), of half-weight
\(e-1\).  A second-row corner in \(S\) would have to
lower the missing \(y\).  A first-row one must lower
\(x\) to \(x-1\) and use \(x-1\mapsto y-1\).
This closed route has half-weight
\((m-1)+(y-1)-k+1=e-1\).  Only the \(p\) factor of the
open route contributes at \(e\).  The degree increases by
two, as required since \(y-1\) was vacant.

In all three cases the other stratum is absent at the
specified label and weight, so the localization sequence
indeed gives the degrees just computed.

\smallskip
\noindent\emph{No corner.}
Each row of \(T\) is then an initial interval.  Removing
common shifts and exchanging rows if needed gives
\[
 T=(\varnothing,[0,2h]),\qquad
 S=(\{x\},[0,2h]\setminus\{y\}),\qquad b\le y\le2h.
\]
Here \([0,2h]\) is the set of integers in this interval.
Indeed, before removing shifts, let \(s\) be the length of
the row of \(T\) from which the move departed.  Its source
position, now vacant, was at least \(s\).  The destination
was larger, so the other initial interval has length
strictly greater than \(s\).  Both symbols therefore admit
the same \(s\) reverse shifts, giving the displayed form.
Set \(z_0=y-1\), \(u_0=z_0+b\).  The opposite
cohook \(f:z_0\mapsto u_0\) is available on both \(S\)
and \(T\), and commutes with \(a_0:x\mapsto y\).
Write \(i(a,S_1)\) for the degree of the step \(a\) out
of a symbol \(S_1\).  Theorem~11.3 of \cite{ZConcentration} gives
\[
 i(a_0,S)=i(f,S)+i(a_0,fS)-i(f,T).
\]
Each term on the right is known using only the induction
on \(b\).  For \(f\) from \(S\) lower \(u_0\) in \(fS\),
since \(u_0-x=2b-1>1\).  For \(a_0\) from \(fS\) lower
\(y\) into the vacancy \(z_0\).  For \(f\) from \(T\) use
the same lowering in \(fT\), now the corner at the entry
just above the source of \(f\).  These use the last two
corner cases, where closed terms were excluded by weight
alone.  Thus only degrees for size \(b-1\) are used even
at the increased ranks.  Going from \(S\) to \(fS\) removes
\(z_0<y\) and inserts \(u_0>x\), decreasing the sum of the
two counts for \(a_0\) by one.  Going from \(S\) to \(T\)
removes \(x<u_0\) and inserts \(y>z_0\), with the same
effect on the counts for \(f\).  The rank increases by \(b\)
in each case, so both proposed degrees increase by \(2b+1\).
Thus the identity of degrees gives \eqref{coh:degree} also
in this case.

For any other isogeny type compare it and the corresponding
matrix group with their common adjoint group. By
\cite[Proposition~3.1 and Corollary~3.2]{ZConcentration}
the two comparisons identify the relative functors on
unipotent labels and preserve a common power of Frobenius,
with the full torus retained in the Levi.  Hence they
preserve both degrees and weights.

The change to angular order preserves actual degree by
Theorem~11.3 of \cite{ZConcentration} and the weights agree by
\eqref{rwt:shift}.  The last assertion follows from
Theorem~12.6 of \cite{ZConcentration}.
\end{proof}

\begin{corollary}\label{coh:all}
For a minimum of any elliptic class in split type \(B,C\),
write its negative cycle sizes in increasing order, including
repetitions.  Start at the rank-zero symbol and add the
indicated cohooks in this order.  For each chain ending at
\(\rho\), add the monomial \(z^{\sum i}t^{\sum j}\), with
the sums taken over the steps of \eqref{coh:degree}.
The result is the full polynomial \(P_\rho\) of actual compact
cohomology.  It is independent of \(q\).  In particular this
computes every series for \((b,1^l)\), without any restriction
on \(b\) or \(l\).
\end{corollary}
\begin{proof}
The product of the indicated words \(v_{b,m}\), innermost
on the left, is reduced and of minimum length by
Lemma~4.1 of \cite{ZConcentration}.  Actual transitivity multiplies the
relative matrices.  Twisted braid conjugacy of the positive
lifts of all minima, as in Section~\ref{b:ordinary}, preserves
the answer by Theorem~7.1 of \cite{ZConcentration}.
\end{proof}

\subsection{The two negative cycles \texorpdfstring{\((b,1)\)}{(b,1)}}\label{bone:section}

In split types \(B,C\) put \(n=b+1\), with \(b\ge2\). In the convention of
Section~\ref{b:cycles} write \(s_0\) for the first sign change and put
\[
       v_b=s_b\cdots s_1s_0s_1,\qquad
       w=s_0v_b,\qquad L=\ell(w)=b+3.
\]
These are reduced, and \(w\) is minimal for the indicated
two negative cycles.  Use \(I=\{s_0\}\) and denote the relative
cohomology for \(v_b\) with inner coefficient \(\chi\) by
\(Y_b^\chi\), where \(\chi=1,\mathrm{St}\) in rank one.
In the factorization of \(X(w)\)
the rank-one cohomology has eigenvalue \(D=q\) in degree two
for \(\chi=1\), and \(D=1\) in degree one for \(\chi=\mathrm{St}\).

The principal series of these two relative inductions was
computed in \cite[Proposition~3.13]{DudasQuotient} for
\(B_n\). We include the series discussed in
\cite[Remark~3.14]{DudasQuotient}. For \(F^*\) we work
in the split adjoint form by Proposition~3.1 of \cite{ZConcentration}.
On ordinary flags the central quotient is an isomorphism
commuting with \(F\) itself.

\begin{theorem}\label{bone:answer}
Exactly \(4b\) labels occur in \(X(w)\), each once.
Write the eigenvalue of \(F^*\) as \(\varepsilon q^a\),
where \(\varepsilon=\pm1\).  The degree is
\[
 \begin{cases}
 L+a-1,&\varepsilon=1,\\
 L+a-2,&\varepsilon=-1
 \end{cases}
 \quad+\quad
 {\bf1}_{(D,\varepsilon q^a)\in
    \{(1,1),(q,q^{b+3}),(q,-q^2),(1,-q^{b+1})\}} .
\]
The labels are listed in \eqref{bone:table}.  The same spectra
hold for every minimum in the class.
\end{theorem}

For a bipartition \((\lambda,\mu)\) use \(P[\lambda,\mu]\)
for the principal series and \(C[\lambda,\mu]\) for the
series of the rank-two cuspidal unipotent character.
The sums of the sizes in rank \(d\) are \(d\) and \(d-2\)
respectively.  The symbol convention is to read the longer
row first, with difference of row lengths one for \(P\)
and three for \(C\).  A row of length \(l\) is
\(\{\lambda_i+l-i:1\le i\le l\}\), using zero parts if needed.
For the notation see \cite[\S6.3]{DVV}.  In formulas a single nonnegative integer
denotes a one-row partition, zero denotes the empty partition,
and \(1^j\) denotes a column of length \(j\).
Restriction to the preceding rank by radical invariants
removes a corner of either partition with multiplicity one.
Indeed this is the \(1\)-hook rule in
Proposition~12.4 of \cite{ZConcentration}, by adjunction for the split
Levi. For every \(q\) this identifies the series by removing
corners until the two rows are initial intervals. In defects
one and three this ends at rank zero and rank two respectively.
The rank-two endpoint has no line restriction and is cuspidal.
Indeed the other maximal parabolic has a split general linear
factor of size two, whose unipotent labels both have nonzero
line restriction. Transitivity excludes it as well. The two series are distinguished also by the scalars
\(\zeta_\rho\) of Theorem~5.1 of \cite{ZConcentration}.

For odd \(q\) the symplectic case of the following table
is also given by \cite[Theorem~5.1, Proposition~5.3 and
Remark~5.4]{MullerSym}. We derive the
labels and degrees from the single-cycle rule for both
types and every \(q\).

\begin{lemma}\label{bone:cox}
For \(c_d=s_{d-1}\cdots s_1s_0\) the labels in \(X(c_d)\)
all have multiplicity one and are as follows.
\[
\begin{array}{c|c|c|c}
 \text{label}&\text{range}&i&F^*\\ \hline
 P[r,1^{d-r}]&0\le r\le d&d+r&q^r\\
 C[r-1,1^{d-r-1}]&1\le r\le d-1&d+r-1&-q^r
\end{array}
\]
The phases \(+1,-1\) hold throughout the two respective
Harish--Chandra series on ordinary galleries.
\end{lemma}

\begin{proof}
Use Theorem~\ref{coh:formula} with \(m=0\). For the vacuum
take rows \([0,k]\), \([0,k-1]\) with \(k>d+1\), using
intervals of integers. Moving \(k-d+r\) to \(k+r\) from
the longer row is possible for \(0\le r\le d\), and from
the shorter row for \(1\le r\le d-1\). Sorting the rows
gives the two labels displayed. The half-weight is \(r\).
The number of entries strictly above the source in its row
is \(d-r\) or \(d-r-1\), respectively. There is no entry
strictly above the destination in the opposite row.
This gives the stated degrees.

Principal series have phase one by the rational flags.
For the rank-two Coxeter variety the four eigenvalues
are \(1,q,q^2,-q\) by \cite[Table~7.3]{LusCox}, see also
\cite[\S2.2.2 and Theorem~2.7]{DudasCox}. The three principal
labels account for \(1,q,q^2\), so the remaining label has
phase \(-1\).

All members of its series occur by
ordinary split parabolic induction from this label, realized
by the same strict rank-two word in the larger group.  Indeed
the ambient parabolic is then rational and the gallery lies
inside it.  The phase therefore propagates by
Theorem~5.1 of \cite{ZConcentration}.
\end{proof}

Here is the full relative table.  The last column gives half
the relative weight.  To pass to \(X(w)\) add \((2,1)\)
to the last two columns for \(\chi=1\), and \((1,0)\) for
\(\chi=\mathrm{St}\).
\begin{equation}\label{bone:table}
\begin{array}{c|c|c|c|c}
 \chi&\text{label}&\text{range}&i_{\rm rel}&j_{\rm rel}/2\\ \hline
 1&P[r,(2,1^{b-r-1})]&0\le r\le b-1&b+2+r&r+1\\
 1&P[b+1,0]&&2b+4&b+2\\
 1&C[(r-1,1),1^{b-r-1}]&2\le r\le b-1&b+1+r&r+1\\
 1&C[0,1^{b-1}]&&b+2&1\\ \hline
 \mathrm{St}&P[(r,1),1^{b-r}]&1\le r\le b&b+2+r&r+1\\
 \mathrm{St}&P[0,1^{b+1}]&&b+2&0\\
 \mathrm{St}&C[r-1,(2,1^{b-r-2})]&1\le r\le b-2&b+1+r&r+1\\
 \mathrm{St}&C[b-1,0]&&2b+2&b+1
\end{array}
\end{equation}

\begin{proof}[Proof of Theorem~\ref{bone:answer}]
First determine support.  The symbols of \(1,\mathrm{St}\)
in rank one may be taken to be
\[
  ([0,k-1]\cup\{k+1\},[0,k-1]),\qquad
  ([0,k],[0,k-2]\cup\{k\}),\qquad k>b+1 .
\]
Move \(y=k-b+r\) to \(k+r\) across the rows.  From the first
row one gets the principal lines in \eqref{bone:table},
the separate lines corresponding to \(r=b+1,-1\) respectively.
From the second one gets the cuspidal-series lines,
with \(r=0,b\) respectively for the two separate lines.
The ranges follow by testing vacancies in the displayed rows.

In the first two principal lines the source is \(k-b+r\)
in the longer row of the first symbol. In the range shown
there are \(b-r\) entries above it, and the destination
row has none above \(k+r\). Hence the relative half-weight
is \(1+r\) and the degree is \(b+2+r\). The isolated case
\(r=b+1\) has no entries above either position. For the
cuspidal-series range of the same symbol the sum of the
two counts is \(b-r-1\), and at the isolated \(r=0\)
the destination row contributes one more. For the second
symbol the corresponding counts in the two ranges are
\(b-r\) and \(b-r-1\). The isolated position \(r=-1\)
in the longer row has \(b+1\) entries above it and the
destination row one, whereas the isolated position
\(r=b\) in the shorter row has neither contribution.
These are the eight applications of \eqref{coh:degree}.

For \(b\ge2\) the two support lists are disjoint and each
has \(2b\) entries.  Adding the rank-one factors and using
the phases of Lemma~\ref{bone:cox} gives the formula in the
theorem. For another minimum the twisted braid comparison
of Section~\ref{b:ordinary} preserves the multiplicities
with the action of Frobenius. Here the group is split and
we can take the defining Frobenius itself.
\end{proof}

\begin{example}[A negative two-cycle over rank one]
Take \(m=1,\ b=2\) and the symbol with rows
\(A=\{0,1,2,4\}\), \(B=\{0,1,2\}\). Here \(k=3\).
For each moving bead the weight is \(2(y-2)\).
Substitution into \eqref{coh:degree} gives all four
moves, with the two counts above the source and
destination shown separately.
\[
\begin{array}{c|c|cc|c}
\toprule
\text{Departing row}&x\mapsto y&
\text{Source count}&\text{Destination count}&(i,j)\\
\midrule
 A&1\mapsto3&2&0&(4,2)\\
 A&2\mapsto4&1&0&(5,4)\\
 A&4\mapsto6&0&0&(8,8)\\
 B&1\mapsto3&1&1&(4,2)\\
\bottomrule
\end{array}
\]
The two occurrences of \((4,2)\) belong to different
symbols. In the two displays below a filled circle is an
occupied site before the move. The arrows start at the
two different copies of \(1\).
\begin{center}
\begin{tikzpicture}[x=.71cm,y=.63cm,font=\small]
\foreach \a in {0,8.6}{
 \begin{scope}[xshift=\a cm]
 \foreach \r/\name in {1/A,0/B}{
  \draw[black!45,thin] (-.22,\r)--(6.22,\r);
  \node[left] at (-.35,\r) {\(\name\)};
  \foreach \h in {0,...,6}
      \draw[black!65,fill=white] (\h,\r) circle (2.15pt);
  \foreach \h in {0,1,2}
      \fill[ink] (\h,\r) circle (2.45pt);
 }
 \fill[ink] (4,1) circle (2.45pt);
 \foreach \h in {0,...,6}
      \node[below,font=\scriptsize] at (\h,-.12) {\(\h\)};
 \end{scope}
}
\draw[->,line width=.85pt,ink,shorten <=3pt,shorten >=3pt]
     (1,1)--(3,0);
\begin{scope}[xshift=8.6cm]
\draw[->,line width=.85pt,ink,shorten <=3pt,shorten >=3pt]
     (1,0)--(3,1);
\end{scope}
\end{tikzpicture}
\end{center}
The left move leaves the row-length difference equal to
one. The right move increases it to three.
\end{example}
\begin{example}[Two negative cycles in \(B_3\)]
Set \(b=2\) in Theorem~\ref{bone:answer}. Group the labels
by the difference of the row lengths. Keeping just their
multiplicities gives the following table.
\[
 \begin{array}{l|cccc}
 \toprule
 (i,j)&(5,0)&(6,4)&(7,6)&(10,10)\\\midrule
 \text{Defect one}&1&2&2&1\\
 \text{Defect three}&0&1&1&0\\
 \bottomrule
 \end{array}
\]
The first row is \cite[Proposition~5.6]{Barinaga}. With
the sign change numbered last, the word in that proof
is the cyclic shift \(v_2s_0\) in our notation. The second
row gives the two other labels, with reduced symbols
\((\{0,1,2,3\},\{1\})\) and
\((\varnothing,\{0,1,3\})\), respectively.
\end{example}

\section{The cohook formula in both even orthogonal types}
\label{dcoh:section}

Use the conventions of Section~\ref{b:cycles} for type
\(D\), including its lower ranks.  We write \(Y_{b,m}^\chi\)
for the compact relative cohomology of \(U_{m,\eta}\) with
coefficient \(\chi\).  Its source and target have graph
exponents \(\eta\) and \(1-\eta\), respectively.  In a symbol
with \(2k\) entries the defect is the absolute difference of
the row lengths.  It is \(0\) modulo four in the split case
and \(2\) modulo four in the twisted case.  Equal rows give two
labels at positive rank, interchanged by the graph action.
At rank zero there is just the empty label.

\begin{theorem}\label{dcoh:formula}
Let \(S=(A,B)\) be a sufficiently shifted symbol of the source
label \(\chi\).  For each
\[
                x\in A,\qquad y=x+b\notin B
\]
take every label \(\rho\) of
\(T=(A\setminus\{x\},B\cup\{y\})\).
Use both orderings of the two rows, discarding duplicates.
These are exactly the labels in \(Y_{b,m}^{\chi}\), each
with multiplicity one.  Its degree and weight are
\begin{equation}\label{dcoh:degree}
\begin{split}
 i&=2m+2y-1-\#\{a\in A:a<x\}-\#\{a\in B:a<y\},\\
 j&=2(m+y-k).
\end{split}
\end{equation}
Thus \(i-j=\#\{a\in A:a>x\}+\#\{a\in B:a>y\}\).
Both the angular version and the rule for arbitrary repeated
blocks of Theorem~\ref{coh:formula} hold.
\end{theorem}

\subsection{Support, signs and multiplicities}

Write \(d_{b,m}(S,x)\) for the proposed \(i\) in
\eqref{dcoh:degree}, with the order of the rows chosen so
that the source position is in \(A\).  As in type \(B,C\),
the formulas are invariant under shifts, and \(b\) shifts
of a reduced symbol suffice.  The changed multiset specifies
the two positions \(x,y\).  If the row lengths are different,
the absolute defect after the change specifies its direction.
At equal lengths two directions can give the same unordered
target only if the two original rows are equal, by comparing
the shorter resulting rows after deleting \(x\).  In that case
they give the same degrees and signs.

Proposition~12.4 of \cite{ZConcentration} gives these moves and the
Euler sign \((-1)^{d_{b,m}(S,x)}\), by the two strict
counts and the additional minus sign for type \(D\) in
\eqref{rwt:asai-sign}. It also gives the one-step corners
for ordinary line restriction. Both statements apply
to each label separately when there are equal rows at
either end. Here and below the split torus at rank one
has the formal corner to rank zero, and the nonsplit one
has none.

\smallskip
\noindent\emph{Ranks at most three.}
We include direct checks of these uses of the rules in the
small root systems.  Write \(a\) for the lowest exponent of
the generic degree.  In the following tables we index a label
by \(a\), with \(1_+,1_-\) in split rank two.  Both signs are
included when \(1\) appears in a target of split rank two.
The degree polynomials in increasing order of \(a\) are
\[
\begin{array}{c|l}
 \text{rank and type}&\text{degrees}\\ \hline
 0,\ 1&1\\
 2,+&1,\ q,\ q,\ q^2\\
 2,-&1,\ q^2\\
 3,\sigma&1,\ q+\sigma q^2+q^3,\ q^2+q^4,\
                  q^3+\sigma q^4+q^5,\ q^6
\end{array}
\]
where \(\sigma=1\) for split and \(-1\) for twisted.  These
follow from the degree product of \cite[\S4.4]{GeckMalle}
or the identifications with the two \(A_1\) factors and
type \(A_3\).  To check the symbols against this indexing,
for entries \(c_1\le\cdots\le c_{2k}\) the valuation is
\(\sum_i(2k-i)c_i-\sum_{r=1}^{k-1}\binom{2r}{2}\).
Denote by \(E_a\) the target character or the indicated pair
sum.  For a negative cycle the signed expansions given by the
moves are as follows, with the two types of the source
understood when no restriction is specified.  The row at
source \(1_\pm\) is for either individual character.
\[
\begin{array}{cccl}
 n& b&\text{source}&\text{expansion}\\ \hline
 1&1&0&E_0\\
 2&1&0\ \text{split}&E_0+E_2\\
 2&1&0\ \text{twisted}&E_0-E_1+E_2\\
 2&2&0&E_0-E_2\\
 3&1&0&E_0-E_1+E_2\\
 3&1&1_\pm&E_1+E_3\\
 3&1&2&E_2-E_3+E_6\\
 3&2&0\ \text{split}&E_0+E_1-E_3-E_6\\
 3&2&0\ \text{twisted}&E_0-E_1+E_3-E_6\\
 3&3&0&E_0-E_2+E_6
\end{array}
\]
For ordinary line induction at \(n=2\) take the sum of all
labels of the same type as the source.  At \(n=3\) take the
corresponding \(b=1\) rows with all signs positive and the
target of the same type as the source.

Here is an independent verification of the tables.  All
these labels are uniform.  Ordinary torus coefficients are the
type \(A\) character table coefficients, with the unitary signs
in twisted rank three, and with the interchanged factors giving
one \(A_1\) over the quadratic extension.  Thus the coefficients
in both inductions are independent of \(q\) by transitivity
from torus probes.  We can therefore compare degree polynomials.
Put
\[
 P_{r,\sigma}=(q^r-\sigma)\prod_{h=1}^{r-1}(q^{2h}-1)
          \quad(r>0),\qquad P_{0,+}=1 .
\]
By the ordinary torus degree formula and transitivity the
degree of the negative-cycle induction is
\[
  (-1)^{b-1}\frac{P_{n,\sigma}}{(q^b+1)P_{m,-\sigma}}
                         \chi(1).
\]
For line induction the corresponding factor is
\(P_{n,\sigma}/((q-1)P_{n-1,\sigma})\).
Substitution of the displayed degrees gives exactly the
indicated expansions.  They are unique by the distinct
valuations after grouping the graph pair, whose two
coefficients agree.  This proves the small-rank checks.

\smallskip
\noindent\emph{The norm calculation.}
For clarity, multiplicities can be determined without any
normalization convention for a paired symbol.  For a fixed
ordered source let \(u,d\) count its upward and downward
cohook moves of size \(b\), on the two rows with their
positions distinguished.  Then
\[
                             u-d=2b .
\]
In fact the positions form \(2b\) chains, starting in the
first \(b\) columns and alternating rows as the column increases
by \(b\).  Each starts occupied after sufficient shifts and is
eventually empty.  The number of occupied-to-empty edges
minus the number of empty-to-occupied edges is one on each.

For equal source rows, including the vacuum, the counts of
actual target labels above and below are \(u/2,d/2\).
For unequal source rows each direction counts labels correctly
except that a move to equal rows counts for two.  In this
count give even the vacuum weight two below an unequal-row
source.  The number of such exceptions above and below is
the same.  Indeed an upward move to equal rows occurs just
when the longer row has precisely two additional entries
\(x,y\) beyond the shorter, with \(y=x+b\).  The downward
move using \(y\) instead of \(x\) also gives equal rows,
and conversely.

By Theorem~11.1 of \cite{ZConcentration} the sum of squares of the upward
multiplicities equals the normalizing contribution plus the
sum of squares of the downward ones, with the latter doubled
at \(m=b,\eta=1\).  This follows by taking the Euler
characteristic on the source simple and its adjunction
complex, using Theorem~11.3 of \cite{ZConcentration}.  The normalizing
contribution is \(b\) for equal source rows and \(2b\)
otherwise.  The doubling is precisely the vacuum convention
above.  At \(m=b,\eta=0\) there is no downward move to rank
zero of the required type.  Induction on \(m\) now gives the
number of upward labels as the sum of squares.  All nonzero
multiplicities are therefore one.

\subsection{Weights and the case of one outer coordinate}

The symbol product used for \eqref{coh:degreeproduct} now
has numerator \(P_{m,(-1)^\eta}\) and \(2k-1\) pair factors
involving the changed entry \cite[pp.~471, 476]{Carter}.
The normalizing power of \(q\) in the denominator is
\(\sum_{r=1}^{k-1}\binom{2r}{2}\), as is also seen by
successive shifts.  The extra factor of two for equal rows
affects neither exponent.  This includes the vacuum by
substitution of its two identical initial rows.
Consequently
\begin{align*}
 \Delta(a+A)&=n^2-m^2-y(y+1)+x(x+1)+(2k-1)b\\
             &=2b(m+k-x-1),\\
 \Delta A\big|_{b=1}
       &=2m-1-2x+\#\{a\in A:a<x\}+\#\{a\in B:a<y\}.
\end{align*}
Equation~\eqref{rwt:shift} and \(L_c=2m+b-1\) give the
claimed weight.

At \(b=1\) and \(m>0\) the lift \(\mathbf c\) of \(c=tv\)
in \eqref{sga:cycle} is fixed by reversal and by the graph
action.  It has square \(\pi_G\pi_I^{-1}\) and conjugates
the inner generators by the graph involution \(\alpha\).
For the complement calculation of Section~\ref{coh:section}
take \(\mathbf h'=\pi_I\alpha(\mathbf h)^{-1}\).
Then
\[
 (\mathbf h'\mathbf c)(\mathbf h\mathbf c)=\pi_G,\qquad
 \mathbf c(\mathbf h')^*
                  =(\pi_I\mathbf h^{-1})^*\mathbf c .
\]
Thus the two complement identities give exactly the same
coefficient comparison as there, using
Lemma~12.5 of \cite{ZConcentration}.  Self-duality was established
after Lemma~12.3 of \cite{ZConcentration}.
We obtain \(i=2\Delta N-\Delta A\), with \(\Delta N=2m\),
as required.  At \(m=0,b=1\) the torus gives \(i=j=0\).

\subsection{The line restriction in even dimension}

\begin{lemma}\label{dcoh:quotient}
For \(b\ge2\) the two pieces of Lemma~\ref{coh:quotient}
are again given by \eqref{coh:pieces} when \(m\ge2\).
The open formula holds for every \(m\).  The closed piece
is zero at \(m=0\) and at \(m=1,\eta=1\).  At
\(m=1,\eta=0\) it has polynomial \(2pP(Y_{b,0})\).
\end{lemma}

\begin{proof}
Use the even-dimensional special orthogonal group. We recall
the component criterion also in characteristic two. Over the
algebraic closure, maximal totally isotropic spaces \(M,N\)
in a nonsingular quadratic space of dimension \(2n\) lie in
the same component precisely when \(\operatorname{codim}_M(M\cap N)\)
is even \cite[Propositions~4.4 and~4.5]{BKLPR}. These two
components are the special orthogonal orbits. Indeed the
orthogonal group acts transitively, and the stabilizer of
\(M\) is connected, an extension of \(\mathrm{GL}(M)\)
by the space of alternating forms
\cite[Proposition~4.2(a) and proof of Lemma~4.3]{BKLPR}.

We detail the changes in the proof of Lemma~\ref{coh:quotient}.
On a split hyperbolic basis over the algebraic closure write
\(F=t^{1-\eta}F_{\rm sp}\), where \(F_{\rm sp}\) is split
Frobenius and \(t\) exchanges the first pair.  The ordered
standard isotropic flag starts with coordinate \(n\) and
proceeds downwards.

The maximal extensions of an isotropic
\((n-1)\)-space are the two isotropic lines in its
nonsingular quadratic plane quotient.  They form a finite
\'etale cover of degree two, with one section for each
component.  Thus stopping at dimension \(n-1\) already gives
the full flag at \(m=1\).  At \(m=0\) we represent the
first flag using the maximal extension \(R\) in the
prescribed component, and the second using \(FR\) in
the opposite component, since \(F\) is then twisted.
In these conventions the standard pair is obtained by
applying \(cF\) to the standard flag for its second member.
On the outer lines this acts as before, sending the last
to the dual of the first, also when \(c=vt\) at \(m=0\).
Hence \eqref{coh:orbit} again describes the base, with the
stated component condition at \(m=0\).  Indeed for \(m>0\)
an extension of an isometry of the flag pair can be adjusted
on the remaining \(2m\)-space to preserve components.  For
\(m=0\) the choice of \(R\) ensures this already.

For \(m>0\) a frame of \(R^\perp/R\) has a prescribed
orientation, specified by the component of maximal isotropic
extensions of \(R\).  Use \(\Phi_R=\tau_R F\).  For a
maximal isotropic subspace of the common complement in
\(S^\perp/S\), its extensions by \(D\) and \(F^bD\) there
meet in codimension one.  Hence \(\tau_R\) reverses the
component conventions induced by \(FR\) and \(R\), and
the graph exponent of \(\Phi_R\) is \(\eta\).  Explicitly,
choose the lift of \(c=tv\) acting by \(t\) on the inner
space.  In the frame calculation of Lemma~\ref{coh:quotient}
we now obtain
\[
 \tau_R F\gamma_g=\gamma_g\,t\,t^{1-\eta}F_{\rm sp}
                  =\gamma_g\,t^\eta F_{\rm sp}.
\]
The same torsor argument gives the coefficient system
with this orientation.  To reverse the orientation convention
on a standard inner space one may
compose frames with the exchange of its first hyperbolic
pair.  This commutes with either standard semilinear operator
and induces the graph action on labels.

Take \(e,f\) to be the rational hyperbolic pair at coordinate
\(n\).  The line radical has dimension \(2n-2\) and the
same coordinates as in the quadratic case of that lemma.
On the open part the Lang calculation and the formula
for the transported vector \(Fw\) are unchanged.  For
\(m>0\), the comparison of orientations with the smaller
space is constant, since the normalized \(R\) is
\(\langle f\rangle\oplus R_0\) and changing the fixed line
\(f\) to \(e\) exchanges the two components.  A resulting
graph action on the coefficient has no effect by
Theorem~11.3 of \cite{ZConcentration} and \eqref{rwt:shift}.  For \(m=0\)
the component condition just specifies one component for
\(R_0\).  Using the other convention would apply the graph
automorphism to the smaller twisted ambient group, which
fixes its unipotent labels.  The punctured line calculation
thus gives the same open formula.

On the closed part \(R_0\) has dimension \(b\) in rank
\(n-1\), so \(m=0\) is impossible.  For \(m\ge2\) the
inner comparison \eqref{coh:lang} now uses \(F\) on the
pair \(e,f\) and \(\Phi_{R_0}\) on the remaining space.
The orientations can be matched by extending the projected
maximal isotropic spaces by \(e\).  Indeed the normalization
by the line radical preserves components and the same
choice of \(e\) defines the orientation on the smaller inner
quotient.  The Lang calculation on \(U_m\) works for either
type, taking a frame of the appropriate rational type on
that quotient.  The net affine dimension becomes
\[
                  (b+1)+(2m-2)-(2n-2-b)=1.
\]
At \(m=1\), \(R_0\) is maximal and intersects \(FR_0\)
in codimension one.  These two spaces must be in opposite
components, forcing twisted ambient type, that is \(\eta=0\).
In that case the local torus label is trivial, and each
choice of component gives one copy of the smaller variety
at \(m=0\).  The two copies are exchanged by the
rational isometry \(t\) of \(V_0\), which acts by the graph
involution on the residual group.  This fixes its twisted
unipotent labels.  A common even power of Frobenius preserves
both components.  With \(\dim U_m=0\) the affine count
still gives one for each component, proving the factor \(2p\).
\end{proof}

\subsection{The ambiguity of the two row orders}

\begin{proof}[Proof of Theorem~\ref{dcoh:formula}]
Induct on \(b\) and then on \(m\) as in
Theorem~\ref{coh:formula}.  For \(b\ge2\), put
\[
            e=m+y-k,\qquad i_0=d_{b,m}(S,x).
\]
We know the occurrence has half-weight \(e\) and degree
congruent to \(i_0\) modulo two.  Suppose first that the
target has a corner at \(z\), lowering it to \(z-1\).
Let \(r=1\) for the first row and \(r=-1\) for the second,
and denote the lower symbol by \(H\).  For the prescribed
label of \(H\), an occurrence in the restricted complex
must occur in the same degree and weight in at least one
piece of Lemma~\ref{dcoh:quotient}.  We check that every
possible such degree of parity \(i_0\) is \(i_0\).  This
argument needs no splitting of the localization triangle.

Use formal basis vectors \([a]\) for the nonnegative integers
and let \(D\) be the first-row indicator minus the second-row
indicator of \(S\).  Put
\[
               E=[x]+[y],\qquad J=[z-1]-[z].
\]
The difference vector of \(H\) is \(D-E+rJ\), determined
up to overall sign.  Together with the multiset it determines
the unordered symbol.

\smallskip
\noindent\emph{Closed routes.}
The shift \(p\) and the half-weight force the cohook in this
route to use the same \(x,y\).  Comparison of the multisets
then forces the corner on \(S\) to use the same \(z\).
If its row is \(r'\) and the direction of the cohook is
\(d=1\) for the original direction or \(-1\) for the opposite,
then
\[
              D-dE+r'J=\pm(D-E+rJ).
\]
Since \(E\) and \(J\) have coordinate sums two and zero
respectively, the plus sign forces \(d=1,r'=r\).
For the minus sign,
\(2D=(1+d)E-(r+r')J\).  If \(d=-1\) and \(r'=r\),
the intermediate symbol has equal rows.  If \(d=-1\)
and \(r'=-r\), the source has equal rows.  In either case
we may realize the same route with \(d=1\), since exchanging
equal rows does not affect the degree.  Thus it suffices
to use \(d=1\).  A prior first-row corner cannot lower
\(x\), needed for the move, and cannot lower \(x+1\)
to the occupied \(x\).  A second-row corner cannot lower
the missing \(y\) or fill \(y\).  In particular neither
count in \eqref{dcoh:degree} changes.  The closed degree
is \(i_0\) by induction and the shift by two.

We record also that if the corner is at \(x+1\) in the first
row or \(y\) in the second row, and \(T\) is nondegenerate,
there is no closed route.  Indeed after the reduction to
\(d=1\) the same-row corner is impossible as just seen.
For \(r'=-r\) the minus equation would give \(D=E\), making
\(T\) degenerate.

\smallskip
\noindent\emph{Open routes.}
The two possible half-weight shifts \(0,1\) require respectively
the shorter moves \(x+1\mapsto y\) and \(x\mapsto y-1\).
The multiset forces \(z=x+1\) and \(z=y\), respectively.
Let \(s=1\) in the former case and \(s=-1\) in the latter.
Then the shorter move uses the sum vector \(E-sJ\), and
\[
                 D-d(E-sJ)=\pm(D-E+rJ).
\]
For the plus sign \(d=1,r=s\).  For the minus sign we have
\[
                      2D=(1+d)E-(r+ds)J.
\]
When \(d=1\) and \(r=-s\), this makes \(T\) degenerate,
so we may take its corner in the other row.  When \(d=-1\)
and \(r=s\) the source is degenerate and we may use the other
direction.  Thus all cases except \(d=-1,r=-s\) reduce to
\(d=1,r=s\).  In that situation the corner at \(x+1\)
increases the count below the shorter source by one, and
the shift by one degree compensates.  At \(y\) the lower
position was vacant, and the shift by two compensates for
the lower destination.  Both give \(i_0\).

In the exceptional case \(D=sJ\).  For \(s=1\) the first
row has \(x\) where the second has \(x+1\), and the rows
otherwise agree.  Hence
\[
 \#B_{<x+1}=\#A_{<x},\qquad \#A_{<y}=\#B_{<y}.
\]
Here \(B_{<a}\) denotes the entries of \(B\) below \(a\).
For \(s=-1\) the first row has \(y\) where the second has
\(y-1\), and the rows otherwise agree.  Thus
\[
 \#B_{<x}=\#A_{<x},\qquad \#A_{<y-1}=\#B_{<y}-1.
\]
In both cases substitution for the opposite shorter move
with its open shift gives degree \(i_0+1\), excluded by
Euler parity.  This proves the formula whenever \(T\) has
a corner.  In particular if a nondegenerate \(T\) has one
of the two specified corners, the argument requires only
the induction for smaller \(b\), irrespective of \(m\).

\smallskip
\noindent\emph{No corner.}
Removing the common shifts as in Section~\ref{coh:section}
gives
\[
 T=(\varnothing,[0,2h-1]),\qquad
 S=(\{x\},[0,2h-1]\setminus\{y\}),\qquad
                     b\le y\le2h-1 .
\]
In particular \(h\ge2\).  Use again the commuting cohooks
\(a_0:x\mapsto y\) and \(f:y-1\mapsto y-1+b\)
in opposite directions.  The step from \(S\) to \(fS\) has
a corner at the new destination, so its formula is proved
above at the current ranks, even if \(fS\) is degenerate.
Indeed the inserted entry exceeds \(x\) by \(2b-1>1\),
so the position just below it is vacant even in this case.
The two remaining steps to \(fT\) both have a corner at
\(y\).  This is the destination for the step from \(fS\)
and the entry just above the source for that from \(T\).
The rows of \(fT\) have lengths \(1,2h-1\), so only
induction on \(b\) is needed for those steps.  When \(fS\)
has two labels either one can be used by graph absorption.
These two chains from \(S\) to \(fT\) have equal sums of
degrees by Theorem~11.3 of \cite{ZConcentration}.  In the proposed
formula the change for \(a_0\) from \(S\) to \(fS\) and
the change for \(f\) from \(S\) to \(T\) are both \(2b+1\).
Thus the fourth degree is also the claimed one.

Apply \cite[Proposition~3.1 and Corollary~3.2]{ZConcentration}
to the even special orthogonal group and to the given group
over their common adjoint quotient.  The comparisons preserve
the rational structures on source and target, the action on
unipotent labels and a common power of Frobenius.  Either ordering of
a graph pair gives the same answer by graph absorption and
\eqref{rwt:shift}. The angular and repeated versions
follow from \cite[Theorems~11.3 and~12.6]{ZConcentration}.
\end{proof}

\begin{example}
Take \(b=2\) twice from \(S=(\{0\},\{0,1,3\})\) in twisted
rank two to \(T'=(\{3\},\{0,2,3\})\) in twisted rank six.
We suppress common shifts in the two symbols.
The multiset must lose \(0,1\) and gain \(2,3\), so the
two moves use \(0\mapsto2\) and \(1\mapsto3\) in either
order.  Moving \(0\) first allows either source row.  Moving
\(1\) first gives equal rows and hence two intermediate
labels.  Formula~\eqref{dcoh:degree} gives the following
bidegrees for the two steps.
\[
\begin{array}{c|cc}
  \text{intermediate symbol}&\text{first step}&\text{second step}\\ \hline
  (\varnothing,\{0,1,2,3\}) &(5,4)&(12,10)\\
  (\{0,2\},\{1,3\})         &(6,4)&(11,10)\\
  (\{0,3\},\{0,3\})_\pm     &(7,6)&(10,8)
\end{array}
\]
The first intermediate symbol has no corner.  The two
labels in the last row each contribute once, so the entry
of the composite is \(4z^{17}t^{14}\).
\end{example}

\begin{corollary}\label{dcoh:all}
The chain rule of Corollary~\ref{coh:all} holds for every
elliptic minimum of type \(D\) or \({}^2D\), using
\eqref{dcoh:degree} and both labels of equal rows at
positive rank.  In particular these polynomials, including
all cases \((b,1^l)\) of the prescribed parity, are
independent of \(q\).
\end{corollary}
\begin{proof}
For a sequence of \(r\) cycles in increasing order of size,
the product of the successive \(c\)'s of \eqref{sga:cycle}
followed by \(t^r\) is the product of the \(r\) signed
cycles on their consecutive intervals.  Indeed the first
factor uses \(vt\) and all subsequent ones \(tv\), with
the latter \(v\)'s commuting with \(t\).  Thus
Lemma~4.1 of \cite{ZConcentration} gives a reduced word of minimum
length.  The same transitivity and twisted braid conjugacy
argument as for Corollary~\ref{coh:all} applies.
\end{proof}

\begin{example}[The fourth root in split \(D_4\)]
Take two negative cycles of size two, starting in rank
zero. Write \(012\) for the row \(\{0,1,2\}\), and so on.
The intermediate symbols in twisted rank two are
\(S_1=(012,1)\) and \(S_2=(\varnothing,02)\), in bidegrees
\((1,0)\) and \((2,2)\), respectively. Apply the row moves
again, reducing the rows after the move. The last two
columns give the number of paths through each intermediate
symbol \emph{per individual label}. A superscript \(\pm\)
denotes the two labels of an equal-row symbol.
\[
\begin{array}{l|c|cc}
\toprule
\text{Symbol}&(i,j)&S_1&S_2\\
\midrule
 (0123,1234)&(6,0)&1&0\\
 (12,12)^\pm&(7,4)&1&0\\
 (012,124)&(7,4)&0&1\\
 (\varnothing,0123)&(7,6)&1&1\\
 (02,13)&(8,6)&1&1\\
 (01,14)&(9,8)&1&0\\
 (2,2)^\pm&(9,8)&0&1\\
 (0,4)&(12,12)&0&1\\
\bottomrule
\end{array}
\]
For example the target \((02,13)\) arises from \(S_1\)
by moving \(1\) from \(012\) to \(3\), and from
\(S_2\) by first shifting and then moving \(0\) from
\(013\) to \(2\). The ungraded endomorphism dimension is
\(8+2\cdot2^2=16\). This is the cohomology computed in
\cite[Theorem~12.4]{DMEnd}, where the exponent of the
field parameter is \(j/2\).
\end{example}

\section{The unitary degree formula and the odd-cycle case}
\label{godd:section}

Use Section~\ref{b:cycles} with \(n=m+d\).  Denote the
actual relative cohomology for a local unipotent label
\(\mu\vdash m\) by \(Y_{d,m}^{\mu}\), with the auxiliary
torus character trivial.  Write \(\mu\) as the beta-set
\[
          S=\{\mu_h+k-h:1\le h\le k\},
\]
where \(k\) is large enough for all the moves in use.  Write
\(S_{>y}=S\cap(y,\infty)\) and \(S_{(x,y)}=S\cap(x,y)\).
A shift adds one to every position and inserts zero.  We
can start with \(k\ge m+d\).

\begin{theorem}\label{godd:summary}
Let \(m\ge0,\ d\ge1\) and take the unitary relative word
of \eqref{gum:words}, allowing also the additional square
when \(d=2\).  For every prime power \(q\), each move
\[
             x\in S,\qquad y=x+d\notin S
\]
gives one occurrence of the label with beta-set
\((S\setminus\{x\})\cup\{y\}\), and there are no other
constituents.  For \(d=2\) with the empty word
use \((i,j)=(0,0)\).  In all other cases put
\[
 \kappa=
 \begin{cases}
  1/2 & d\text{ odd},\\
  1 & 4\mid d,\\
  2 & d\equiv2\pmod4 .
 \end{cases}
\]
The actual compact degree \(i\) and weight \(j\), on
the scale of Section~\ref{b:input}, are
\begin{equation}\label{godd:unified}
\begin{aligned}
 j&=2\kappa(m+y-k),\\
 i-j&=2\kappa\,\#S_{>y}
   +\sum_{\substack{1\le b<d\\x+b\in S}}
       \left(2\left\lfloor\left(\frac12+\frac{\kappa}{d}\right)b
                                     \right\rfloor+1-b\right).
\end{aligned}
\end{equation}
There is no bound on the size of the inner partition.
The expressions are invariant under simultaneous shifts
of the beta-sets.
\end{theorem}
\begin{proof}
The multiplicities are Theorem~9.1 of \cite{ZConcentration} and its
additional full-twist calculation.  The proof of the
degrees and weights occupies the next four cases.
For odd \(d\) the summand in \eqref{godd:unified} is one
for even \(b\) and zero for odd \(b\), giving
Theorem~\ref{godd:formula}.  For \(4\mid d\) it is one
for even \(b\), and for odd \(b\) it is zero below
\(d/2\) and two above, giving Theorem~\ref{gfour:formula}.
For the square it is exactly the summand of
\eqref{gsq:degree}, proved in Theorems~\ref{gsq:formula}
and~\ref{gtail:formula}, including the two-hook boundary.
Under a shift the changes in \(y\) and \(k\) agree and
all counted differences stay fixed.
\end{proof}

\begin{example}[One source and four cycle lengths]
Take \(\mu=(2,1)\), \(m=3\), and \(d\ge3\). At \(k=d+3\)
the beta-set is \(\{0,1,\ldots,d\}\cup\{d+2,d+4\}\).
Move \(x=3\) to \(y=d+3\). Exactly one bead lies above the
destination. The offsets strictly inside the move are
\(1,\ldots,d-3\) and \(d-1\). The table separates their
total contribution \(H\) from the contribution \(2\kappa\)
of the bead above \(y\).
\[
\begin{array}{c|ccccc}
\toprule
 d&\lambda&2\kappa&H&L&(i,j)\\
\midrule
 3 &(2,2,2)     &1&1&4 &(5,3)\\
 4 &(2,2,2,1)   &2&2&9 &(10,6)\\
 6 &(2,2,2,1^3) &4&7&22&(23,12)\\
10 &(2,2,2,1^7) &4&15&30&(31,12)\\
\bottomrule
\end{array}
\]
For example, the offsets \(1,2,3,5\) for \(d=6\)
contribute \(0,1,2,4\). For \(d=10\) the eight contributions
are \(0,1,2,1,2,3,2,4\). The two square words have the
same weight here, but distinct degrees.
\end{example}

\subsection{The odd-cycle formula}
Take \(d=2r+1\), \(p=r+1\) and \(c=s_1\cdots s_{m+r}\).

\begin{theorem}\label{godd:formula}
For \(x\in S,\ y=x+d\notin S\), let \(\lambda\) be the
partition of \(T=S\setminus\{x\}\cup\{y\}\).
Its unique occurrence in \(Y_{d,m}^{\mu}\) has
\begin{equation}\label{godd:degree}
\begin{split}
 j&=m+y-k,\\
 i&=j+\#\{a\in S:a>y\}
       +\#\{a\in S:x<a<y,\ a\equiv x\pmod 2\}.
\end{split}
\end{equation}
These moves exhaust the spectrum.  For repeated inductions of
this size the actual polynomials multiply as matrices.
\end{theorem}

\begin{example}[The complement of a Hermitian hypersurface]
Let \(d=1,\ m\ge1,\ \mu=(m)\), and \(n=m+1\).
For \(k\ge m+1\) the beta-set is
\(\{0,\ldots,k-2,m+k-1\}\). Only \(k-2\) and \(m+k-1\)
can move. The resulting pairs are
\[
 \begin{array}{c|cc}
 \text{Target}&i&j\\\midrule
 (m,1)&m&m-1\\
 (m+1)&2m&2m
 \end{array}
\]
The line and its Frobenius hyperplane are in open
relative position. In Hermitian coordinates the condition
is \(\sum_{a=1}^n x_a^{q+1}\ne0\) in \(\mathbb P^{n-1}\).
Thus the two degrees and labels recover the calculation
in \cite[proof of Theorem~1, pp.~257--259]{HottaMatsui}.
For the partition label and the identification of this
variety with the parabolic quotient see
\cite[proof of Lemma~4.7, (4.5) in the published version, proof of Proposition~4.8
and \S6.1]{ImaiTsushima}.
\end{example}

For \(m=0\) this agrees with Lusztig's Coxeter spectrum
\cite{LusCox}. More explicitly the hooks \((a+1,1^{2r-a})\)
for \(0\le a\le 2r\) have
\((i,j)=(r+\lfloor a/2\rfloor,a)\). Indeed one moves
\(x=k+a-d\) to \(k+a\) from the initial interval
\([0,k-1]\). There are \(2r-a\) entries above \(x\),
of which \(\lfloor(2r-a)/2\rfloor\) have its parity.
For odd \(q\) compare the eigenvalue \((-q)^a\) for
\((F^2)^*\) in \cite[\S\S4.2--4.3]{MullerUni}.

The multiplicity and support assertions follow from
Theorem~9.1 of \cite{ZConcentration}.  For a type \(A\) label \(\nu\) of
size \(l\) we use
\[
 d_\nu=\binom l2+n(\nu'),\qquad
 k_\nu=C_\nu=\binom l2+n(\nu')-n(\nu).
\]
The last difference is the sum of the contents of the boxes of
\(\nu\), with content the column index minus the row index.
The added hook has consecutive contents from \(x-k+1\) to
\(y-k\), as follows by tracing its rim, or by reading
\(\nu_h-h\) at the row ends.  Therefore
\[
 C_\lambda-C_\mu=d(m+r)+d(y-k-r)=d(m+y-k).
\]
This gives \(j\) by \eqref{rwt:shift}.  At \(d=1\) the
longest positive lift on the middle block followed by
\(\mathbf c\) is the ambient longest lift.  The local
longest lift contains every unipotent label, including
\(\mu\), by Lemma~8.2 of \cite{ZConcentration}.  Actual transitivity
therefore puts the tensor product with the local
\(\mu\)-multiplicity space inside the ambient
\(\lambda\)-multiplicity space.  Both longest-lift spaces
are concentrated, so every nonzero relative degree is
\[
        d_\lambda-d_\mu
          =m+n(\lambda')-n(\mu').
\]
The added box has row \(1+\#S_{>y}\) and content \(y-k\),
giving \eqref{godd:degree} in this case.

\subsection{Restriction by an isotropic line}

For \(n\ge2\) write \(\operatorname{res}_n\) for ordinary
Harish--Chandra restriction to
\(\mathrm{GL}_1(q^2)\times U_{n-2}\), retaining the trivial
label of the first factor.  Use \(P\) for the polynomial of
actual degrees and weights, with labels retained, and put
\(v_0=z^2t^2\).

We spell out the conventions for the geometric computations
in this and the next three sections.  The exponent of \(t\)
is the weight \(j\) for which a common field power \(q^e\)
gives absolute value \(q^{ej/2}\).  For a factor defined
over \(q^l\) we use the power \(e/l\) there, with \(e\)
sufficiently divisible.  Thus \(K(-1)\) contributes \(t^2\)
also on that factor.  An identification using finitely many
inverse field Frobenius maps may be made after perfection.
Raising the coordinates to a sufficiently high common
Frobenius power clears these inverses, and finite universal
homeomorphisms preserve compact cohomology.

For a pulled-back coefficient an affine bundle of rank
\(b\) gives \(v_0^b\) by compact trace.  This trace is
natural for automorphisms over the base.  A line bundle with
its zero section removed gives \(z+v_0\) whenever some
positive tensor power is trivial.  Indeed the map from the
compact cohomology of the bundle to that of the zero section
is cup product with its first Chern class, which then
vanishes over \(K\).  It suffices that the power be trivial
on a finite \'etale cover, by the trace back to the base.
These calculations give the polynomials equivariantly by
the localization sequence, without choices of splittings.
Finite group invariants, projection to a label, and taking
one weight are exact.  In particular, even when a finite
group has stabilizers on a stratum, we can adjoin affine
coordinates equivariantly and remove their trace shift
after taking invariants.

\begin{lemma}\label{godd:restriction}
For \(d=2r+1\ge3\) there is a localization triangle for
\(\operatorname{res}_n Y_{d,m}^{\mu}\), with
polynomials of the two terms
\begin{equation}\label{godd:pieces}
\begin{array}{ll}
 \text{open}&(z+v_0)P(Y_{d-2,m}^{\mu}),\\
 \text{closed}&v_0 P(Y_{d,m-2}^{\operatorname{res}_m\mu})
                       \quad(m\ge2).
\end{array}
\end{equation}
At \(m<2\) the closed piece is zero.
\end{lemma}

\begin{proof}
We use the following coordinates on the natural space over
the algebraic closure.  Let \(J_n\) be the anti-diagonal
identity matrix and put
\[
 (a,b)=a^{\mathsf T}J_n b^{(q)},\qquad
 F(g)=J_n(g^{(q)})^{-\mathsf T}J_n,\qquad
 \sigma a=a^{(q^2)} .
\]
On subspaces write \(F(A)=\{a:(a,A)=0\}\).  Then
\[
 F^2(A)=\sigma A,\qquad (\sigma b,a)=(a,b)^q,\qquad
                       (F(g)a,gb)=(a,b).
\]

\smallskip
\noindent\emph{The base and the coefficient.}
The parabolic flag is determined by a line \(D\) satisfying
\begin{equation}\label{godd:orbit}
   (D,\sigma^i D)=0\quad(0\le i<r),\qquad
   (D,\sigma^r D)\ne0.
\end{equation}
Write \(E_j=\sum_{i=0}^{j-1}\sigma^i D\),
\(E_0=0\), \(R=E_{r+1}\).  The lower spaces of the flag
are \(E_1,\ldots,E_{r+1}\) and the upper ones are
\(F(E_r),\ldots,F(E_1)\), identifying coincident steps.
To see this, \(c\) is the cycle on \(1,\ldots,m+r+1\)
in increasing order.  It stabilizes the terminal standard
subspaces of codimensions \(1,\ldots,r\), and takes the
first \(j\) lines to positions \(2,\ldots,j+1\) for \(j\le r\).
This forces the given upper spaces and then the successive
spans, with \(R\subset F(E_r)\) and \(D\not\subset F(R)\).
Conversely the conditions give these inclusions and
noninclusion.  They force independence of the \(r+1\)
lines, since the matrix pairing them with the lines
\(\sigma^rD,\ldots,\sigma^{2r}D\) is triangular with
nonzero diagonal.  Moreover
\[
   R\cap F(R)=\sigma E_r,\qquad F(E_r)=D\oplus F(R).
\]
Indeed \((\sigma^iD,D)=(D,\sigma^{i-1}D)^q\) for \(i>0\),
and all pairings needed for the first inclusion vanish by
\eqref{godd:orbit}.  These relations give exactly the specified
orbit.  In a basis adapted to the flag start with \(D\) and
the successive \(\sigma^i D\), extend inside \(F(R)\) for the
middle block, then use the remaining common upper spaces.
All spans give morphisms by constant rank.

Put
\[
                     W=F(R)/\sigma E_r .
\]
The form descends nondegenerately to this \(m\)-space.
The right radical on \(F(R)\) is \(F(R)\cap R\) and
the left radical is \(F(R)\cap\sigma R\), both equal to
\(\sigma E_r\).  For the second equality use also
\((\sigma^{r+1}D,D)\ne0\).
In particular this works for the smaller case \(r=0\).
The local system comes from the torsor of isometric frames
for this form from the standard \(m\)-space.

For verification take a point \(gV\) of the defining cover
of Section~\ref{b:cycles} with
\(g^{-1}F(g)=a c F(b_0)\), \(a,b_0\in V\), using the
permutation matrix lift.  Projection identifies \(W\)
with \(F(E_r)/R\).  The frame of this quotient given by
\(g\) on the standard middle block is represented in \(W\)
by \(ga\).  Indeed \(F(R)\) is the image under \(ga\) of
the span of positions \(2,\ldots,m+p\).
Since \(ga=F(gb_0^{-1})c^{-1}\) and
\((F(h)u,hv)=(u,v)\), for middle vectors \(u,w\) we have
\[
 (ga u,ga w)
     =(c^{-1}u,b_0 a w)
     =(c^{-1}u,w)=u^{\mathsf T}J_m w^{(q)}
\]
in middle coordinates.  The extra first \(p\) positions in
\(b_0aw\) pair to zero with \(c^{-1}u\).
This gives the asserted torsor identification after dividing
out the finite outer torus.  It is equivariant for \(U_m\)
and is an isomorphism since the frame fibres are principal
homogeneous spaces for \(U_m\).  In fact on any vector
bundle with a nonsingular form \(b^{\mathsf T}D c^{(Q)}\),
\(Q\) a power of \(q\), the isometric frames form a finite
\'etale torsor.  In a trivialization the inverse frame matrix
\(h\) satisfies \(D=h^{\mathsf T}J h^{(Q)}\).  Equivalently
\(J D^{\mathsf T}=F_Q(h)^{-1}h\) for the standard unitary
Frobenius \(F_Q\), so this is the pullback of a Lang
covering.  We use the same description for the auxiliary
forms below.

\smallskip
\noindent\emph{The open piece.}
Fix the first and last basis vectors \(e,f\), write \(V_0\)
for the intervening space, and use the radical \(U\) of
the parabolic fixing the line of \(e\) and its perpendicular
hyperplane.  Its elements \(u(w,\xi,c_0)\) act by
\[
 e\mapsto e,\qquad f\mapsto f+w+c_0 e,\qquad
 a\mapsto a+\xi(a)e\quad(a\in V_0).
\]
Here \(w\in V_0,\ \xi\in V_0^*\), and \(c_0\) is free.
Under \(F\) their parameters become
\[
   -J_{n-2}(\xi^{(q)})^{\mathsf T},\qquad
   -(\,\cdot\,,w),\qquad (\xi(w)-c_0)^q.
\]

When \((e,D)\ne0\), write its normalized generator as
\(f+v+c_1 e\).  By the first equation of \eqref{godd:orbit},
\(c_1+c_1^q=-(v,v)\).  Put
\[
  u=u(v,-(\,\cdot\,,v),c_1),\qquad
  x_0=u^{-1}F(u)=u(w,0,0),\qquad w=\sigma v-v .
\]
These equalities follow from the formula for \(F\), using
\(c_1^{q^2}-c_1=-(\sigma v-v,v)\).
Conversely \(F(u)=u\,u(w,0,0)\) prescribes
\(\xi=-(\,\cdot\,,v)\) and \(\sigma v=v+w\).  Its
last entry gives \(c_1^q+c_1=-(v,v)\) using
\((v,v)^q=(\sigma v,v)\).  Thus the full inverse image
is exactly as above, and the Lang covering identifies
the quotient by \(U^F\) with the \(w\)-locus.
The normalization of the remaining flag and frame
coordinates by \(u^{-1}\) is invariant under this group.
In these coordinates the pairing is \((x_0^{-1}a,b)\),
since \(u=F(u)x_0^{-1}\).  The operator for \(\sigma\)
is \(x_0 F(x_0)\sigma\), acting by
\begin{equation}\label{godd:advance}
 A+c e+\alpha f\longmapsto
 \sigma A+\alpha^{q^2}w+
 \bigl(c^{q^2}-(\sigma A,w)\bigr)e+\alpha^{q^2}f
                 \qquad(A\in V_0).
\end{equation}

For \(j>0\), the normalized vector \(u^{-1}\sigma^j(uf)\)
is \(x_0 F(x_0)\cdots F^{2j-1}(x_0)f\), namely
\[
 f+\sum_{a=0}^{j-1}\sigma^a w
      -\sum_{0\le a<b<j}(\sigma^b w,\sigma^a w)e .
\]
Thus the pairing \((uf,\sigma^j(uf))\) equals
\[
             -\sum_{0\le a\le b<j}(\sigma^a w,\sigma^b w).
\]
The successive equations thus say precisely that \(w\)
spans a line satisfying \eqref{godd:orbit} in \(V_0\)
with \(r\) replaced by \(r-1\).
In the normalization by \(u\), \(R\) is the span of \(f\)
and \(R_0=\langle w,\ldots,\sigma^{r-1} w\rangle\), since
the indicated \(e\)-coordinates vanish for \(j\le r\).
The normalized \(F(R)\) is the sum of \(\langle f+w\rangle\)
and \(F_0(R_0)\), where \(F_0\) uses \(V_0\).  The normalized
\(\sigma E_r\) is the span of \(f+w\) together with
\(\sigma w,\ldots,\sigma^{r-1}w\).  Thus the inner space with
its form is precisely the smaller inner space, because
\(x_0^{-1}\) fixes \(V_0\) pointwise.

We have a punctured line over the smaller base with its
coefficient pulled back.  The pairing
\((w,\sigma^{r-1}w)\) trivializes the
\((1+q^{2r-1})\)-st power of the dual tautological line.
Hence its rational first Chern class vanishes, giving the
factor \(z+v_0\) by compact Gysin.  The first Levi factor
\(\operatorname{diag}(t_1,1,t_1^{-q})\), \(t_1\in
\mathbb F_{q^2}^{\times}\), sends \(w\) to \(t_1^q w\)
and acts trivially on the identified inner space.  It
acts trivially on the two graded pieces.

\smallskip
\noindent\emph{The closed piece.}
If \((e,D)=0\), project to \(V_0\).  The projected line
is nonzero by the last condition of \eqref{godd:orbit}.
All the pairings there are unchanged, so the projected
line satisfies the same conditions.

We give the closed-piece calculation in a form that also
applies to the two- and four-line models below.  Suppose
the defining lines \(D_i\) satisfy
\(D_{i+\tau}=\sigma D_i\) for a step \(\tau\), and put
\[
  R_*=\sum_{i=0}^{b+\tau-1}D_i,\qquad
  S_*=\sum_{i=\tau}^{b+\tau-1}D_i,\qquad
  M_*=F(R_*),\qquad n=m+2b+\tau .
\]
Here \(\tau=1,\ b=r,\ D_i=\sigma^iD\), so that
\(R_*=R,\ S_*=\sigma E_r\).  The properties used in
the calculation are the following.  The lines spanning
\(R_*\) are independent, \(S_*\subset M_*\), and the
coefficient uses the frames on \(M_*/S_*\).
The equations on the lines involve only pairings, which
are preserved when all lines lie in \(e^\perp\) and are
projected to \(V_0\).  The same independence and inclusion
hold after projection.  Write bars for projected data,
in particular \(\bar M=F_0(\bar R)\) and
\(\bar W=\bar M/\bar S\), of dimension \(m-2\).
This rules out \(m<2\).

Adjoin a choice of \(u\in U\) with
\[
         u\bar R=R_*,\qquad
         u\bigl(\langle e,f\rangle\oplus\bar M\bigr)=M_*.
\]
Since \(R_*\) is a graph over \(\bar R\), the first
condition prescribes the functional on \(\bar R\).
The second prescribes the vector modulo \(\bar M\)
by the condition \(uf\in M_*\).  The scalar is free.
The choices thus form an affine bundle of dimension
\(2(n-2-b-\tau)+1\).  The diagonal \(U^F\)-action on
this enlarged space is free.  Its quotient has the
projected lines as parameters together with
\begin{equation}\label{godd:closedlang}
   x_0=u^{-1}F(u)=u(w,\xi,c_0),\qquad
              w\in\bar M,\qquad \xi|_{\bar S}=0 .
\end{equation}
Indeed the second space equality says that \(x_0\)
preserves \(\langle e,f\rangle\oplus\bar M\), precisely
the condition on \(w\).  The lines inside \(R_*\)
are the images under \(u\) of their projections.
Consistency of their iterates is equivalent to
\(x_0 F(x_0)\) fixing the lines spanning \(\bar S\).
The functional added there by \(F(x_0)\) is zero, since
\((\sigma\bar R,w)=0\).  Thus the condition is exactly
that on \(\xi\).  Conversely take any Lang lift \(u\) in
\eqref{godd:closedlang} and apply it to the first \(\tau\)
projected lines.  All required iterates in \(R_*\)
are consistent, and the pairings are unchanged.  This
reconstructs the enlarged space as the pullback of the
Lang covering.

In these coordinates \(M_*/S_*\) has underlying space
\(\langle e,f\rangle\oplus\bar W\).  Write \((\, ,\,)_0\)
for its direct sum form and \(\Phi_0\) for its unitary
Frobenius in a frame of \(\bar W\).  The induced element
\(\bar x\) of \(x_0\) runs over the entire radical \(U_m^{\rm rad}\)
of the line parabolic there.  The linear projection of \(w\)
modulo \(\bar S\) and the restriction of \(\xi\) to \(\bar M\)
are independent and surjective, with kernels of dimensions
\(b\) and \(b+\tau\), respectively.  The scalar is unchanged.
The varying inner form is
\[
                         (\bar x^{-1}a,c)_0.
\]
Over the Lang covering \(\bar x=h\Phi_0(h)^{-1}\) of
\(U_m^{\rm rad}\), transport by \(h\) identifies its
frames with those of the direct sum form, because
\(\bar x^{-1}h=\Phi_0(h)\).  The deck group acts by right
translations on the covering affine space, hence trivially
on its compact trace.  Integrating the coefficient over
\(\bar x\) therefore takes the invariants of \(\mu\)
under \((U_m^{\rm rad})^{\Phi_0}\), with the affine shift.
Changes of frame of \(\bar W\) act on these invariants
by \(U_{m-2}\).  The restricting line factor acts on
\(\langle e,f\rangle\) by its usual Levi action.  Taking
its trivial label gives exactly the coefficient for
\(\operatorname{res}_m\mu\) on the projected model.

After subtracting the affine dimension of the adjoined
choices the net dimension is
\begin{equation}\label{godd:closedshift}
 (2b+\tau)+2(m-2)+1-\bigl(2(n-2-b-\tau)+1\bigr)=\tau .
\end{equation}
For \(\tau=1\) this gives the closed term of
\eqref{godd:pieces}.  All maps commute with the actions
of the restricting Levi and a common field power, as
required.
\end{proof}

\subsection{Recovering the degree}

\begin{proof}[Proof of Theorem~\ref{godd:formula}]
We have proved the case \(d=1\).  Induct on the odd size \(d\)
and then on \(m\).  By adjunction and the ordinary \(d=2\)
case of Theorem~9.1 of \cite{ZConcentration}, line restriction removes
one two-hook with multiplicity one for each possible removal.
This is the ordinary branching rule of
\cite[Lemma~4.10]{DVVU}, also \cite[Lemma~4.7]{DVV}.
It preserves both degree and weight.  Thus for any removal
from the desired target, its bidegree occurs at the resulting
label on at least one stratum, by exactness.  We will also
use this observation in the even cases.
Suppose \(T\) has such a removal at \(a\), so it lowers
\(a\) to \(a-2\) and gives a beta-set \(H\).  On the
corresponding label of the restriction use the weight
\(j=m+y-k\).

For a closed contribution the shift by two in weight forces
the same move \(x\mapsto y\) from the lower source.  Thus the
two-hook removal in the source must also use \(a\).  For the
open contributions the weights force \(x+2\mapsto y\)
for the \(z\) term and \(x\mapsto y-2\) for \(v_0\).
Comparison of the changed positions requires respectively
\(a=x+2\) and \(a=y\).  In both these cases the closed route
is impossible, because \(x\) is occupied in \(S\) and \(y\)
is missing.  In all other cases the two-hook removal is
available on \(S\) and only the closed route can contribute.

For that closed route lowering \(a\) by two does not change
the sum of counts in \eqref{godd:degree}.  The only possible
crossings of a threshold occur at \(a=x+1,y+1\).  In the
first case the entry is uncounted on both sides.  In the
second case the entry changes from above \(y\) to an interior
position of the parity of \(x\).  For \(a=x+2\) the shorter
move loses the single counted interior entry \(x+2\), so
the degree shift by one gives the desired formula.  For
\(a=y\) the two sums of counts are equal, since \(y-2\)
is vacant and a possible entry at \(y-1\) is counted both
times.  The weight and degree shifts are both two.  In every
case the localization sequence now gives \eqref{godd:degree}
on the desired occurrence.

If \(T\) has no two-hook removal, the partition is a staircase
\cite[Corollary~4.11]{DVVU}. Indeed its even and odd positions
are initial segments in their respective progressions.
After removing shifts it takes the form
\[
                         T=\{1,3,\ldots,2h-1\}.
\]
The move is still displayed, since the missing position \(x\)
of the target cannot be in the removed common initial segment.
Now \(x\) is even and \(y\) is odd.  Write \(a_0\) for the
given move and take the commuting move
\[
                         f:y-2\mapsto y-2+d .
\]
It is available on both \(S\) and \(T\) since the new
position is even and larger than \(x\).  From \(S\) to
\(fS\) use the removal at the new destination, whose
predecessor by two is vacant since \(2d-2>2\).  From
\(fS\) to \(fT\) and from \(T\) to \(fT\) use the removal
at \(y\).  For \(fS\to fT\) this is the destination of
\(a_0\), and for \(T\to fT\) it is two above the source
of \(f\).  In all three cases the open calculation above
only requires smaller \(d\), even though the inner size
can now exceed \(m\).  By
Corollary~9.7 of \cite{ZConcentration} the two chains to \(fT\)
have equal sums of degrees.  In \eqref{godd:degree} the
step \(a_0\) increases by \(d+1\) from \(S\) to \(fS\),
as does the step \(f\) from \(S\) to \(T\).  Indeed \(y-2\)
is uncounted for \(a_0\) and its new position is counted,
while \(x\) is uncounted for \(f\) and \(y\) is counted.
The equality of sums therefore proves the remaining case.
Actual transitivity proves the assertion on repetitions.
\end{proof}

\section{Unitary cycles of length divisible by four}
\label{gfour:section}

Put \(d=2r=4h\), \(n=m+d\), and use \(\mathbf c=\mathbf v\)
of \eqref{gum:words}.  Keep the beta-set notation of
Theorem~\ref{godd:formula}.

\begin{theorem}\label{gfour:formula}
The unique occurrence for the hook \(x\mapsto y=x+d\) from
\(S\) has
\begin{equation}\label{gfour:degree}
\begin{split}
 j&=2(m+y-k),\\
 i-j&=2\#S_{>y}+\sum_{\substack{0<a<d\\x+a\in S}} f_r(a),\\
 f_r(a)&=
  \begin{cases}
      1,&a\text{ even},\\
      0,&a\text{ odd and }a<r,\\
      2,&a\text{ odd and }a>r .
  \end{cases}
\end{split}
\end{equation}
\end{theorem}

As in Section~\ref{godd:section}, the added contents and
\eqref{rwt:shift} give the weight.  We will use the Euler
parity of the proposed degree.  In the unitary character
table the sign on a label \(\lambda\) is
\((-1)^{d_\lambda}=(-1)^{A_\lambda}\), by applying the table
to the longest word and using Lemma~8.2 of \cite{ZConcentration}.
Thus the relative Euler sign is
\((-1)^{\Delta A+\#S_{(x,y)}}\), by the hook rule.  In beta-set
coordinates
\[
 \Delta a=d\#S_{>y}
        +\sum_{\substack{0<a<d\\x+a\in S}}a,\qquad
 \Delta A\equiv\Delta a\pmod2 .
\]
The first equality follows by writing \(n(\mu)\) as the
sum of pairwise minima of the entries minus the same sum
for the empty partition.  For the congruence use the even
increment of \(C=2N-a-A\).  This gives the asserted parity.

\subsection{A flag model with two initial lines}

In this subsection let \(s\ge1\) be arbitrary, in ambient
dimension \(m+2s\), and use the single word \(v\) of
\eqref{gum:words} with \(r\) replaced by \(s\), regardless
of its parity.  Denote its relative cohomology by
\(V_{s,m}^{\mu}\).  Use the form, \(F\), \(\sigma\) and
coordinates of Lemma~\ref{godd:restriction}, with the same
convention on inverse field Frobenius maps.  In particular
\(s=1\) here refers to \(\mathbf v_1\) itself.

Take two lines \(L_0,L_1\) and put \(L_{a+2}=\sigma L_a\)
for all integers \(a\).  Then the base for \(V_{s,m}^{\mu}\)
is given by
\begin{equation}\label{gfour:pair}
 \begin{aligned}
 (L_i,L_{i-1})&=0,\\
 (L_i,L_{i+j})&=0\quad(0\le j<s-1),\\
 (L_i,L_{i+s-1})&\ne0
 \end{aligned}
 \qquad(i\in\mathbb Z).
\end{equation}
Only \(i=0,1\) need be tested.  Since raising a pairing
at offset \(j\) to the \(q\)-th power gives one at
offset \(-2-j\), the full vanishing interval is
\(-s\le j\le s-2\).  Define
\[
 K_0=\sum_{i=-1}^{s-1}L_i,\quad M=F(K_0),\qquad
 S_0=\sum_{i=1}^{s-1} L_i,\quad W=M/S_0 .
\]
The coefficient is obtained from the torsor of isometric
frames of the form induced on \(W\).

To verify the model write \(E_j,U_j\)
for the spaces of dimension \(j\) and codimension \(j\)
of the partial flag, \(1\le j\le s\).  The outer
permutation of \(v\) is
\((1,\ldots,s,m+2s,m+2s-1,\ldots,m+s+1)\).
Taking \(L_0=E_1,\ L_1=F(U_1)\), its orbit gives
\[
 E_j=\sum_{i=0}^{j-1}L_i,\qquad
 F(U_j)=\sum_{i=1}^j L_i.
\]
Indeed \(E_{j+1}=L_0+F(U_j)\) and
\(U_{j+1}=U_1\cap F(E_j)\) for \(j<s\).  Equivalently
\(U_j=F(\sum_{i=-1}^{j-2}L_i)\).  The inclusion
\(E_s\subset U_s\) gives the required zeros with first
index zero, and its Frobenius transform gives those
with first index one.  The two end conditions are
\(L_0\not\subset F(E_s)\) and \(L_s\not\subset U_1\).
The latter is equivalent to \((L_1,L_s)\ne0\) by
raising \((L_s,L_{-1})\) to the \(q\)-th power.
Conversely these equations ensure that all indicated
consecutive sums of up to \(s+1\) lines have full dimension.
For example a relation on consecutive lines starting at
\(i\) is tested by pairing with \(L_{i+s-1}\), which
detects only the first line, and then proceeding successively.
Moreover \(F(E_j)=U_{j+1}+L_s\) for \(j<s\),
\(F(E_s)=M+L_s\), \(U_s=M+L_0\).  This gives the required
orbit by a basis beginning with \(L_0,\ldots,L_{s-1}\),
continuing with a complement of \(S_0\) in \(M\), and ending
with the remaining upper flag and \(L_s\).

For the assertion about frames, a point \(gV\) of the cover
with \(g^{-1}F(g)=a v F(b_0)\), \(a,b_0\in V\), gives the
inner frame by \(g\) on \(U_s/E_s\).  Under its identification
with \(M/S_0\) this frame is represented by \(ga\), since
in the standard pair the intersection giving \(M\) uses
positions \(2,\ldots,m+s\).  The subspace \(S_0\) is in
both radicals on \(M\) by its inclusion in \(K_0\) and
\(\sigma K_0\).  On middle vectors the pairing of their
images under \(ga\) is the standard one, by the calculation
in Lemma~\ref{godd:restriction}, now with \(v\) fixing the
middle block.  This proves nondegeneracy and the asserted
frame description.

\subsection{The smaller odd pair and its two coefficient spaces}

Put \(l=r-1=2h-1\).  In dimension \(m+2l\) consider the
variety of two-planes \(A\) such that
\begin{equation}\label{gfour:plane}
 (A,\sigma^j A)=0\quad(0\le j<h-1),\qquad
        B_A(u,w)=(u,\sigma^{h-1}w)\quad\text{is nonsingular on }A.
\end{equation}
The latter is a \(q^l\)-sesquilinear form.  Use on this
base the inner frame system for
\[
       W_A=F\left(\sum_{i=0}^{h-1}\sigma^i A\right)
                      \biggm/\sum_{i=1}^{h-1}\sigma^i A .
\]
These spaces have the stated meaning by the following
description.  With \(s=l\), \eqref{gfour:pair} is exactly a
plane \(A\) as in \eqref{gfour:plane}, together with a
nonisotropic line \(L_0\) for \(B_A\).  Its left orthogonal
line is \(L_1\).  Indeed \(A=L_0+L_1\) and the pairing
matrix for \(B_A\) is triangular with nonzero diagonal.
Conversely every such plane has nonisotropic lines, since in
an isometric frame the form is the standard one.  In the
basis \(a=L_0,\ b=L_1\) the off-diagonal zero is
\(B_A(b,a)=0\).  The remaining equations with differences
less than \(l-1\) follow from the first condition of
\eqref{gfour:plane} and its \(q\)-th powers.
To identify the inner space, put
\(K_A=\sum_{i=0}^{h-1}\sigma^i A\).  The \(K_0\) of the
line model is obtained by replacing \(\sigma^{h-1}L_1\)
in this sum by \(\sigma^{-1}L_1\).  We make explicit the
identification with \(W_A\) below.

\begin{lemma}\label{gfour:oddpair}
The relative cohomology \(V_{l,m}^{\mu}\) is the product of
two successive odd cycles of size \(l\) on \(\mu\).  Moreover
there exist actual polynomials \(T,Z\) with nonnegative
coefficients such that, writing \(p_0=z^2t^2\),
\begin{equation}\label{gfour:two}
 P(V_{l,m}^{\mu})=p_0T+zZ.
\end{equation}
On the same plane base with the same inner coefficient,
choosing an isotropic line instead has polynomial \(T+Z\).
\end{lemma}

\begin{proof}
First we describe the coefficient with care.  Write
\(a=L_0,\ b=L_1\) for the two lines of the model,
\(A=a+b\).  The inner space from the line model is
\[
 \frac{F(K_0)}{\sum_{i=1}^{h-1}\sigma^i a+
                            \sum_{i=0}^{h-2}\sigma^i b},
 \qquad K_0=\sum_{i=0}^{h-1}\sigma^i a+
                         \sum_{i=-1}^{h-2}\sigma^i b .
\]
Suppose first that \(h\ge2\).  The common subspace
\(F(K_0+K_A)\) surjects onto both this quotient and \(W_A\).
Indeed the extra hyperplane for
the first quotient pairs nontrivially with \(b\), since
\((b,\sigma^{h-1}b)\ne0\), and the extra hyperplane for
the second pairs nontrivially with \(\sigma^{h-1}b\), since
\((\sigma^{h-1}b,\sigma^{-1}b)\ne0\).
For the last assertion raise the latter pairing to the
\(q\)-th power.  The two kernels on the common subspace
are both \(\sum_{i=1}^{h-1}\sigma^i a+
\sum_{i=1}^{h-2}\sigma^i b\).  This gives the isometry.
At \(h=1\) we work in the nondegenerate space \(F(a)\).
The two required spaces are the right and left orthogonal
complements of the nonisotropic line \(b\), respectively.
For the first complement use
\((u,\sigma^{-1} b)^q=(b,u)\).  The intrinsic semilinear
square Frobenius \(\sigma_a\) of \(F(a)\), characterized by
\((\sigma_a u,w)=(w,u)^q\), carries this complement to
the second.  It raises the form to the \(q^2\)-th power.
On frames compose also with the inverse standard square
Frobenius.  This gives an equivariant isomorphism after
perfection because the standard square Frobenius fixes
the finite unitary group elementwise.

For the product assertion use \(a\) as the first line in
the odd-cycle model of Section~\ref{godd:section}.  Its
inner space is \(W_a=F(R_a)/\sum_{i=1}^{h-1}\sigma^i a\),
where \(R_a=\sum_{i=0}^{h-1}\sigma^i a\).
The line \(b\subset F(R_a)\) descends to a line there.
Conversely any such inner line has a unique lift satisfying
\((a,\sigma^i b)=0\) for \(0\le i<h-1\).
Indeed for a chosen vector lift add \(\sum_{j=1}^{h-1}
c_j\sigma^j a\), using a generator also denoted by \(a\).
In the equation indexed by \(i\) the coefficient of
\(c_j^{q^{2i+1}}\) is \((a,\sigma^{i+j}a)\), zero for
\(i+j<h-1\) and nonzero for \(i+j=h-1\).
Taking \(i=0,1,\ldots,h-2\) therefore determines
\(c_{h-1},\ldots,c_1\) uniquely after perfection.
Rescaling the vector lift rescales the solution.

For this lift, \((\sigma^i b,\sigma^j a)=0\) for
\(0\le i,j\le h-1\).  For \(j\ge i\) this is a translate
of the condition on \(b\) in \(F(R_a)\).  For \(j<i\)
use the \(q\)-th power of \((\sigma^j a,\sigma^{i-1} b)\).
The images of the translates of \(b\) are thus the
successive iterates for the inner form, by the identity
defining its square Frobenius and nondegeneracy.
Thus the second odd-cycle condition is
exactly that on \(b\) in \eqref{gfour:plane}.  Its final
inner space is \(W_A\), by taking the two indicated
quotients successively.  In a frame of \(W_a\) the second
line and its coefficient form the constant smaller model.
Changing this frame acts by \(U_{m+l}\) on that model.
K\"unneth followed by invariants for this finite group
therefore gives precisely the tensor product over
\(K[U_{m+l}]\) for successive inductions, including weights.

For the last assertion pull back to the finite torsor of
isometric frames of \(B_A\), with group \(U_2(q^l)\).
There the line choices are constant varieties, and the inner
coefficient is pulled back from the base.  The finite set of
isotropic lines on the standard plane has permutation
representation \(\mathbf1\oplus Z_0\), where \(Z_0\) is
the quotient by constants.  Its complement in the projective
line has compact cohomology \(Z_0\) in degree one and
\(K(-1)\) in degree two by localization.  Take a field
power fixing the finite set of lines.  Descending the two
calculations by finite group invariants gives the asserted
polynomials, where \(T,Z\) use respectively the trivial
and the \(Z_0\) coefficient in addition to the inner label.
\end{proof}

\subsection{The four pieces at an even index}

\begin{lemma}\label{gfour:pieces}
For \(r=2h\), restriction of \(V_{r,m}^{\mu}\) along an
isotropic line admits a stratification whose four compact
cohomology polynomials are
\[
\begin{array}{ll}
 \text{open}&(z+p_0)^2 P(V_{l,m}^{\mu}),\\
 \text{two intermediate pieces, each}&p_0(z+p_0)(T+Z),\\
 \text{closed}&p_0^2 P(V_{r,m-2}^{\operatorname{res}_m\mu})
                                      \quad(m\ge2).
\end{array}
\]
The closed piece is empty when \(m<2\).  The two polynomials
\(T,Z\) are those of \eqref{gfour:two}.
\end{lemma}

\begin{proof}
Use the line model \eqref{gfour:pair}, with \(s=r\), and
the coordinates at \(e,f,V_0\) of Lemma~\ref{godd:restriction}.
Separate according to the vanishing of \((e,L_0),(e,L_1)\).
In the first three pieces at least one of these two lines
can be normalized as \(uf\) using the same element
\(u\) as on the open part of that lemma.  We again write
\(x_0=u^{-1}F(u)=u(w,0,0)\).  In the normalization by \(u\)
the pairing is
\((x_0^{-1}a,b)\), and the semilinear operator advancing
the line index by two is \(x_0F(x_0)\sigma\).

\smallskip
\noindent\emph{Both pairings nonzero.}
Take \(uf\) for \(L_0\) and use normalized vectors \(v_i\)
for the successive lines \(u^{-1}L_i\) with \(f\)-coordinate
one.  We have \(v_0=f,\ v_1=f+a\) for \(a\in V_0\),
since \((L_1,L_0)=0\).  The differences \(v_{i+1}-v_i\)
lie in \(e^\perp\).  Projected to \(V_0\) these give
vectors \(b_i\) with
\[
                b_0=a,\qquad b_1=w-a,\qquad
                b_{i+2}=\sigma b_i .
\]
The equations for these projected vectors are exactly
\eqref{gfour:pair} with \(s=l\).  Indeed put
\(H_{ij}=(u v_i,u v_j)\).  Then
\[
 (b_i,b_j)=H_{i+1,j+1}-H_{i+1,j}-H_{i,j+1}+H_{ij}.
\]
We already have \(H_{00}=H_{10}=0\), so \(H_{20}=H_{21}=0\)
by \(H_{ij}^q=H_{j+2,i}\).  Thus \((b_1,b_0)=-H_{11}\).
Once this vanishes, all pairings of offsets \(-1,0\)
vanish.  At offset \(t\ge0\) the displayed difference
then gives \((b_i,b_{i+t})=-H_{i,i+t+1}\) inductively
whenever the pairings of offsets \(-1,\ldots,t\)
vanish.  This proves the
claim including the endpoint nonvanishing.  Conversely the
two nonzero lifts \(b_0,b_1\) determine \(a,w\) and hence
the data modulo \(U^F\) by the Lang cover.

The smaller inner space agrees with the full one.  To see
this, the normalized \(K_0\) is spanned by \(f\) and
the differences with indices \(-1,\ldots,r-2\).
Thus the smaller \(M\) in \(V_0\) lies in the normalized
full \(M\), since \(x_0^{-1}\) fixes \(V_0\).
Each vector \(v_i\) for \(1\le i\le r-1\) has vanishing
\(e\)-coordinate, by \((L_i,L_0)=0\).
The normalized full \(S_0\) is therefore the smaller
\(S_0\) plus the line of \(v_1\).  Dimension and the
unchanged form on \(V_0\) give the isometry of the quotients.
The coefficients are pulled back from the smaller model.
The two nonzero lifts give the factor \((z+p_0)^2\)
since the nonzero self pairings with the corresponding
\(\sigma^{h-1}\) transforms trivialize positive powers of
both tautological lines.

\smallskip
\noindent\emph{Exactly one pairing nonzero.}
First take \(L_1\) open and \(L_0\) perpendicular to \(e\).
Write normalized generators \(v_1=f,\ v_0=a+c_1e\),
with \(a\in V_0\), and set \(b=\sigma^{-1}w\).
The condition \(H_{10}=0\) gives \(c_1=(a,b)\).
The two families of cross pairings satisfy
\[
 \begin{aligned}
 H_{0,2t+1}&=\sum_{j=0}^t(a,\sigma^j b) \quad(t\ge0),\\
 H_{1,2t}&=-\left(\sum_{j=0}^{t-1}
                  (\sigma^j b,\sigma^{t-1}a)\right)^{q^2}
                                                   \quad(t\ge1).
 \end{aligned}
\]
Indeed the normalized odd vectors are the iterates of
\(f\) as in Lemma~\ref{godd:restriction}.  The even ones
have \(V_0\)-component \(\sigma^t a\) and \(e\)-component
\(c_1^{q^{2t}}-\sum_{j<t}(\sigma^t a,\sigma^j w)\).
Substitution gives the two formulas.  Consequently both
cross pairings of \(a,b\) vanish against the iterates
\(\sigma^j\) for \(0\le j<h-1\), and are nonzero at
\(j=h-1\).  The even-even equations require
\((a,\sigma^j a)=0\) for \(0\le j\le h-1\).
The odd-odd equations give
\((b,\sigma^j b)=0\) for \(0\le j<h-1\), by the
open computation in Lemma~\ref{godd:restriction}.
These conditions are equivalent to a plane \(A=\langle a,b\rangle\)
as in \eqref{gfour:plane}, an isotropic line \(\langle a\rangle\)
for \(B_A\), and a vector \(b\) outside that line.  Indeed
both off-diagonal entries of \(B_A\) are then nonzero
by nonsingularity.  Conversely take \(w=\sigma b\) and
\(c_1=(a,b)\) to recover the normalized data.  Rescaling
\(a\) rescales \(v_0\) by the same factor.  This argument
also applies at \(h=1\), with no preliminary vanishings.

Now the normalized \(K_0\) contains \(f\), and its image
under projection along \(\langle e,f\rangle\) is \(K_A\).
This follows using the even vectors and the differences
between consecutive odd vectors, beginning with
\(v_1-v_{-1}\).  Similarly the normalized \(S_0\) is the
sum of \(\langle f\rangle\) and
\(\sum_{i=1}^{h-1}\sigma^i A\).  Here the vectors with
indices \(1,\ldots,r-1\) have zero \(e\)-coordinate
by pairing them with \(L_1\).
Thus \(F_0(K_A)\) lies in the normalized \(M\) and induces
an isometry on the inner quotient with \(W_A\), just as
on the open piece.  The choice of \(b\) is an affine line
over a nonzero lift in \(A/\langle a\rangle\).  The latter
line bundle has zero rational first Chern class, since it
becomes trivial after the finite frame cover of \(B_A\)
and the choice of one of the finitely many isotropic lines.
This gives \(p_0(z+p_0)(T+Z)\).

The other intermediate piece is carried to this one by
Frobenius on the partial flags, interchanging \(L_0,L_1\)
up to a square Frobenius.  Indeed the word \(v\) commutes
with reversal and its permutation lift is \(F\)-fixed.
The map on the defining cover therefore carries the local
action by \(F\), which on the fixed middle unitary group
is trivial.  This finite universal homeomorphism preserves
the polynomial.  In all three calculations the rational
line factor of the restricting Levi acts by scalar changes
on the indicated lifts and trivially on the inner quotient.
The graded terms have trivial action and so does cohomology.

\smallskip
\noindent\emph{Both pairings zero.}
Projection to \(V_0\) preserves \eqref{gfour:pair},
including both end nonvanishings.  In particular no
projected line is zero.  The independence and inclusion
proved for this model hold after projection.  Apply
\eqref{godd:closedlang}--\eqref{godd:closedshift} with
\(\tau=2,\ b=r-1,\ D_i=L_{i-1}\), so \(R_*=K_0\)
and \(S_*=S_0\).  The projected inner dimension is
\(m-2\), and the net affine dimension is two.
This gives exactly the closed term, including its
vanishing for \(m<2\).
\end{proof}

\subsection{Choosing a two-hook on the same progression}

\begin{proof}[Proof of Theorem~\ref{gfour:formula}]
Induct on \(m\).  In the target beta-set choose the first
occupied position \(a\) in
\[
                    x+2,\ x+4,\ldots,\ y.
\]
Since \(x\) is vacant there, lowering \(a\) by two is
allowed.  Call the resulting set \(H\).  Thus the desired
occurrence survives in the restriction at \(H\), with
its original weight \(j\) and the parity already proved.

The closed term at this weight must use the same move
\(x\mapsto y\), hence the same lowering in \(S\).  This
is possible precisely for \(x+2<a<y\).  In this case the
sum in \eqref{gfour:degree} is unchanged, as the lowering
stays among positions of weight one in that sum.  Thus
the closed shift by four in both degree and weight gives
the formula.  No other piece can contribute.  Indeed
both other calculations in Lemma~\ref{gfour:pieces} require
two odd hooks of size \(l\) from \(S\) to \(H\), by
Lemma~\ref{gfour:oddpair}.  This is impossible for two
distinct losses and two distinct gains all of the same
parity.

For either endpoint \(a=x+2\) or \(a=y\) there is just one
loss \(u\) and one gain \(v\), with \(v=u+2l\).  The two
odd moves must use the intermediate position \(w=u+l\).
Their order is forced by whether \(w\) is occupied.  Let
\(i_1,j_1\) denote the sum of their two degrees and
weights from \eqref{godd:degree}.  Put
\(\delta={\bf1}_{w\in S}\) and let \(i_0\) denote the
proposed degree of \eqref{gfour:degree}.  Then
\[
\begin{array}{c|c|c|c|c}
 a&(u,v)&w&j-j_1&i_0-i_1\\ \hline
 x+2&(x+2,y)&x+r+1&0&1+\delta\\
 y&(x,y-2)&x+r-1&4&4-\delta .
\end{array}
\]
For clarity the two counts in the odd formula, summed
over both steps, count \(S_{>v}\) twice, the positions
strictly between \(u,w\) once for the parity of \(u\),
and those between \(w,v\) once plus once more for the
parity of \(w\).  There is an extra \(\delta\) because
when \(w\) is occupied the move to \(v\) is performed
first.  Comparing with \(f_r\) gives the table.  In
particular for \(a=x+2\) the position \(u\) itself
contributes one to \(i_0-j\), and \(w\) has coefficient
two.  For \(a=y\) the position \(v\) was vacant, and
\(w\) has coefficient zero.

On the prescribed label \(H\), the polynomial
\(p_0 T+zZ\) is a single monomial of bidegree
\((i_1,j_1)\).  Thus by Lemma~\ref{gfour:pieces} the only
possible degrees at weight \(j\) are \(i_1+1,i_1+2\)
in the first row of the table and \(i_1+3,i_1+4\) in
the second.  In each case parity selects precisely \(i_0\).
The desired constituent survives in the restriction by
ordinary two-hook branching.  Every degree of this
restriction must occur on at least one piece at the same
weight, by exactness.  This argument uses only support in the localization
sequences, and does not require their connecting maps
to vanish.  It also starts the induction at \(m=0,1\),
where the closed term is absent.
\end{proof}

\begin{example}[Four beads at rank zero]
With \(d=k=4\) and \(S=\{0,1,2,3\}\), the function
\(f_2\) has values \(0,1,2\) at offsets \(1,2,3\).
For \(x=0,1,2,3\) the hook has shape
\((x+1,1^{3-x})\), the weight is \(2x\), and the
excess \(i-j\) is the sum of the first \(3-x\)
values. The four pairs are
\((3,0),(3,2),(4,4),(6,6)\). Thus degree three
contains two labels of different weights.
\end{example}

\section{Four initial lines for the square of the unitary word}
\label{gsq:section}

Let \(d=2r\) with \(r\ge3\) odd.  Put \(n=m+2r\),
\(g=r-2\), and use \(\mathbf c=\mathbf v^2\) of
\eqref{gum:words}.  Write \(Y_{d,m}^{\mu}\) for its relative
cohomology.  The following degree formula will first be proved
for \(r\equiv3\pmod4\).

\begin{theorem}\label{gsq:formula}
For \(d\equiv6\pmod8\), the unique occurrence for the hook
\(x\mapsto y=x+d\) on the beta-set \(S\) of size \(k\) has
\begin{equation}\label{gsq:degree}
\begin{split}
 j&=4(m+y-k),\\
 i-j&=4\#S_{>y}+\sum_{\substack{0<b<d\\x+b\in S}} f_r(b),\\
 f_r(b)&=2\left\lfloor\frac{(r+2)b}{2r}\right\rfloor+1-b .
\end{split}
\end{equation}
\end{theorem}

For all odd \(r\ge3\) the weight follows as in
Section~\ref{gfour:section}.  The proposed degree has the
correct Euler parity, since \(f_r(b)\) is odd exactly for
even \(b\).  It is convenient that the indicated degrees
have equal sums along commuting squares of the same size.
Indeed the summand associated with a bead at offset \(b\)
from the source is the function
\[
 f(b)=
 \begin{cases}
  0 & b<0,\\
  f_r(b) & 0<b<d,\\
  4 & b>d .
 \end{cases}
\]
For distinct commuting moves with sources at distance \(b>0\)
one needs \(f(b+d)-f(b)=f(d-b)-f(-b)\).
This follows from \(f_r(b)+f_r(d-b)=4\) for \(0<b<d\),
using \(\gcd(r+2,2r)=1\), and is immediate for \(b>d\).
The weights telescope.  Hence by
Corollary~9.7 of \cite{ZConcentration} the difference between the actual
and proposed degrees has equal sums on the two sides of any
such square.

\subsection{Geometry of the four lines}

Use the form and semilinear conventions of
Lemma~\ref{godd:restriction}.  Take lines \(L_i\) with
\(L_{i+4}=\sigma L_i\), allowing inverse Frobenius
substitutions as in Section~\ref{gfour:section}.  The base
of \(Y_{d,m}^{\mu}\) is given by
\begin{equation}\label{gsq:model}
  (L_i,L_j)=0\quad(-g-3\le j-i\le g-1),\qquad
                           (L_i,L_{i+g})\ne0 .
\end{equation}
For any integer \(a\) put
\[
  K_a=\sum_{i=a}^{a+g+3}L_i,\qquad
  M_a=F(K_a),\qquad S_a=\sum_{i=a+4}^{a+g+3}L_i.
\]
The inner coefficient uses the isometric frames of \(M_a/S_a\).

We justify these descriptions.  In the partial flag write
\(E_i,U_i\) for the spaces of dimension and codimension \(i\)
for \(1\le i\le r\).  The permutation \(v^2\) advances by
two on the outer cycle of Section~\ref{gfour:section}.
Set
\[
  L_0=E_1,\quad L_1=E_2\cap F(E_{r-1}),\quad
  L_2=F(U_1),\quad L_3=F(U_2)\cap \sigma U_{r-1}.
\]
The second line is complementary to \(L_0\) in \(E_2\),
since the first \(r-1\) high coordinates go under \(v^2\)
to the next high coordinates and position \(1\), missing
position \(2\).  Applying the same argument to the
Frobenius-transformed flag gives the fourth line, complementary
to \(L_2\).  The orbit conditions give
\[
     E_j=\sum_{i=0}^{j-1} L_i,\qquad
     F(U_j)=\sum_{i=2}^{j+1}L_i .
\]
Indeed \(E_{j+2}=E_2+F(U_j)\) and
\(U_{j+2}=U_2\cap F(E_j)\) through \(j=r-2\).
In particular \(U_j=F(\sum_{i=-2}^{j-3}L_i)\).
The inclusion \(E_r\subset U_r\) gives the zero pairings
of \(L_0,L_1\) with \(L_{-2},\ldots,L_{r-3}\).
The definition of \(L_1\) gives the additional zero
\((L_1,L_{r-2})=0\).  The end conditions are
\(L_0\not\subset F(E_{r-1})\) and
\(L_1\not\subset F(E_r)\).  The transformed flag has
the same relative position, because reversal fixes
\(v^2\), and replaces \(L_i\) by \(L_{i+2}\).
These tests and \((L_i,L_j)^q=(L_{j+4},L_i)\) give
all of \eqref{gsq:model}.

Conversely the same equations give independence of the
consecutive sums of at most \(g+4\) lines by testing a
relation starting at \(L_i\) against \(L_{i+g}\), and then
successively.  They give \(U_r=M_{-2}+E_2\) and
\[
 F(E_j)=U_{j+2}+L_r+L_{r+1}\quad(1\le j\le r-2),
 \qquad F(E_r)=M_{-2}+L_r+L_{r+1},
\]
with \(F(E_{r-1})=F(E_r)+L_1\).
In the last plane \(L_r+L_{r+1}\), the line \(L_r\) is
outside \(U_1\), and the plane meets \(U_2\) in zero.
Choose its other basis line in \(U_1\).  With
\(L_0,\ldots,L_{r-1}\) as the first basis lines and
a complement of \(S_{-2}\) in \(M_{-2}\) as the middle
block, complete along the upper flag.  The transformed
lower flag then uses positions
\(3,\ldots,r,n,n-1\) in order, and the transformed
upper flag omits successively \(n-2,\ldots,n-r+1,1,2\).
This is precisely the orbit of \(v^2\), also for \(r=3\)
or \(m=0\).  The common intersection
\(U_r\cap F(E_r)=M_{-2}\) uses positions
\(3,\ldots,m+r\).  As \(v^2\) fixes the middle block,
the calculation with \(gV\) in Section~\ref{gfour:section}
gives the standard form in the covering frame on
\(M_{-2}/S_{-2}\).  Here \(S_{-2}\) is in both radicals,
since \(S_{-2}\subset K_{-2}\cap\sigma K_{-2}\).

In fact successive quotients \(M_a/S_a\) and \(M_{a+1}/S_{a+1}\)
are canonically isometric.  Their common model is
\[
       F(K_a+K_{a+1})/(S_a\cap S_{a+1}).
\]
Indeed \(L_{a+4}\) pairs nontrivially with \(L_{a+g+4}\)
and the latter pairs nontrivially with \(L_a\).  Hence
each additional hyperplane cuts out precisely one of the
lines of the corresponding radical modulo the common part.
This proves the assertion and allows cyclic reindexing of
the four lines, with the inner coefficient retained.

\smallskip
\noindent\emph{Restriction.}
Use the radical at \(e,f,V_0\) as before.  For the piece
with all four pairings \((e,L_i)\) zero the polynomial of
the restriction is
\begin{equation}\label{gsq:closed}
                  p_0^4 P(Y_{d,m-2}^{\operatorname{res}_m\mu}),
                  \qquad p_0=z^2t^2,
\end{equation}
with zero in place of this expression for \(m<2\).
Indeed projection to \(V_0\) preserves \eqref{gsq:model},
so the projected lines are nonzero and satisfy the same
independence and inclusion conditions.  Take
\(\tau=4,\ b=g,\ D_i=L_i\) in
\eqref{godd:closedlang}--\eqref{godd:closedshift}.
This gives the frame coefficient on the projected
model with inner dimension \(m-2\) and net affine
dimension four.

Separate the remaining pieces by the last nonzero pairing
among the four indices \(0,1,2,3\).  By cyclic reindexing
there is one piece for each \(t_0=0,1,2,3\) with
\begin{equation}\label{gsq:chart}
 (e,L_0)\ne0,\qquad (e,L_i)=0\quad(1\le i\le t_0),
\end{equation}
and the other pairings unrestricted.
Use the open normalization \(L_0=\langle uf\rangle\)
from Lemma~\ref{godd:restriction}, with Lang coordinate
\(x_0=u(w,0,0)\).  In the coordinates obtained by applying
\(u^{-1}\), choose generators
\[
 b_0=f,\qquad b_i=v_i+\alpha_i f\quad(1\le i\le3),
 \qquad b_4=w+f .
\]
There are no \(e\)-components since \((L_i,L_0)=0\)
through \(i=4\).  Put \(v_4=w,\ \alpha_4=1,\ a_0=-w\),
\(a_i=v_i-\alpha_i w\) for \(i=1,2,3\).
Put \(\alpha_0=1\).  The later and earlier \(b_j\)
are the iterates under \eqref{godd:advance}.  After
quotienting by \(U^F\) the data are \(w\) and the three
pairs \((v_i,\alpha_i)\) up to independent nonzero
scalars.  Indeed every Lang lift of \(u(w,0,0)\)
reconstructs the lines from these data.  The chart
requires \(\alpha_i=0\) for \(1\le i\le t_0\).

Here is a formula for the pairings used in both congruence
classes.  For \(t'\ge0\), \(1\le j\le4\), write
\(b_{4t'+j}=A_{t'j}+c_{t'j}e+\alpha_j^{q^{2t'}}f\)
with \(A_{t'j}\in V_0\).  Iterating \eqref{godd:advance}
gives
\begin{equation}\label{gsq:coordinates}
\begin{aligned}
 A_{t'j}&=\sigma^{t'}v_j+\alpha_j^{q^{2t'}}
                            \sum_{c=0}^{t'-1}\sigma^c w,\\
 c_{t'j}&=-\sum_{c=0}^{t'-1}(\sigma^{t'}v_j,\sigma^c w)
       -\alpha_j^{q^{2t'}}\!
            \sum_{0\le c<b<t'}(\sigma^b w,\sigma^c w),\\
 (u b_i,u b_{4t'+j})&=(a_i,A_{t'j})+\alpha_i c_{t'j}^q
                                      \qquad(0\le i\le3).
\end{aligned}
\end{equation}
Let \(D=\langle v_1,v_2,v_3,w\rangle\), also spanned by the
\(a_i\) for \(0\le i\le3\).  Once
\((D,\sigma^cD)=0\) for \(0\le c<t'\), the last expression
reduces to \((a_i,\sigma^{t'}v_j)\).  In fact
\((\sigma^{t'}v_j,\sigma^c w)\) is a field translate
of \((w,\sigma^{t'-c-1}v_j)^q\), and the second sum
vanishes in the same way.  To verify the model it suffices
to test \(0\le i\le3\) against indices \(0,\ldots,i+g\).
Every omitted negative offset is obtained by the rule
\((L_k,L_j)^q=(L_{j+4},L_k)\) and simultaneous
translation of both indices by a multiple of four.

\subsection{A four-dimensional unitary group}

Suppose \(r=4a+3\) and set \(l=2a+1\), so \(d=4l+2\)
and \(g=4a+1\).  We now describe the quotient of
\eqref{gsq:chart} over the base of four-spaces \(A\) in
\(V_0\) satisfying
\begin{equation}\label{gsq:plane}
 (A,\sigma^j A)=0\quad(0\le j<a),\qquad
      B_A(b,c)=(b,\sigma^a c)\quad\text{nonsingular on } A .
\end{equation}
Use the inner form on
\[
           W_A=F_0\left(\sum_{i=0}^a\sigma^i A\right)
                            \biggm/\sum_{i=1}^a\sigma^i A .
\]
The translates of \(A\) in the denominator and in the
argument of \(F_0\) have independent sum.  As for
\eqref{godd:orbit}, the block matrix of pairings against
\(\sigma^a A,\ldots,\sigma^{2a}A\) is triangular with
invertible diagonal blocks.  The right and left radicals
on the numerator are both the denominator, by the same
calculation with the two end blocks.  This includes
\(a=0\), when the denominator is zero.
The frame group of \(B_A\) is
\(\mathrm{GU}_4(q^l)\), with unitary Frobenius denoted by
\(F_A\).  For \(\nu\vdash4\) let \(D_\nu\) be the
cohomology polynomial on this base with coefficient
\(\mu\) on \(W_A\) and \(\nu\) on \(B_A\), retaining the
ambient labels.  Use \(P^-_{\nu,\mathbf w}(z,t)\)
for the absolute multiplicity polynomial of \(\nu\)
in a unitary gallery \(\mathbf w\) for \(F_A\).  The
field power convention of Section~\ref{godd:section}
makes its weight unchanged in the product.

\begin{lemma}\label{gsq:pieces}
Write \(\omega_4\) for reversal on four coordinates.  The
polynomial of \eqref{gsq:chart} after restriction is
\begin{equation}\label{gsq:local}
 p_0^{t_0}(z+p_0)
       \sum_{\nu\vdash4}D_\nu
                  P^-_{\nu,\mathbf b_{t_0}\Delta_4}(z,t),
 \qquad
 \mathbf b_{t_0}=\mathbf s_3\cdots\mathbf s_{t_0+1}\,
                    \mathbf s_{t_0}^{-1}\cdots\mathbf s_1^{-1}.
\end{equation}
The last gallery is positive since the negative suffix
times \(\Delta_4\) is the lift of
\(s_{t_0}\cdots s_1\omega_4\).
\end{lemma}

\begin{proof}
In the normalized coordinates the equations are
\eqref{gsq:plane} with \(A=\langle v_1,\ldots,v_4\rangle\)
and
\begin{equation}\label{gsq:tri}
   B_A(a_i,v_j)=0\quad(1\le j\le i),\qquad
   B_A(a_i,v_{i+1})\ne0 \quad(0\le i\le3).
\end{equation}
Indeed for \(0\le t'<a\) the entire block of four
columns in \eqref{gsq:coordinates} must vanish.  Induction
on \(t'\) thus gives \((D,\sigma^{t'}D)=0\) in this
range.  For \(t'=a\) the zero entries are those with
\(j\le i\), and \(j=i+1\) gives the nonzero entries.
These are exactly \eqref{gsq:tri}.  The resulting
triangular matrix forces independence of the \(v_j\)
and nonsingularity of \(B_A\).  Reading the calculation
backwards verifies all equations in the line model.

In this normalization \(K_0\) is the sum of \(\langle f\rangle\)
and \(\sum_{i=0}^a\sigma^i A\), and \(S_0\) the sum of
\(\langle f+w\rangle\) and \(\sum_{i=1}^a\sigma^i A\).
Thus the inner frame space is the one for \(W_A\), by
restriction to \(V_0\) as in Lemma~\ref{gfour:pieces}.

Write \(B_i=\langle v_1,\ldots,v_i\rangle\) and
\(C_i=\langle w\rangle+B_{i-1}\).  For the two resulting
complete flags \(B,C\) in \(A\) one has
\[
          B\xrightarrow{s_3s_2s_1} C
                           \xrightarrow{\omega_4} F_A(B).
\]
The first arrow follows by moving the last basis line
to the first position.  For the second,
\(a_0,\ldots,a_{i-1}\) span \(C_i\), and their pairings
with \(v_1,\ldots,v_i\) form an invertible matrix by
\eqref{gsq:tri}.  Thus \(C_i\oplus F_A(B_i)=A\) for
\(i=1,2,3\).
Conversely such flags and a nonzero lift \(w\) of \(C_1\)
determine the data.  The line of \(a_i\) is
\(C_{i+1}\cap F_A(B_i)\) and the decomposition along \(w\)
gives \(v_i,\alpha_i\) up to common scalar.  The intersection
is disjoint from \(C_i\), so \(v_i\) extends \(B_{i-1}\)
to \(B_i\).  Its pairing with the next column is nonzero
by transversality at \(i+1\).  This proves the inverse
construction and gives
\[
      \alpha_i=0\quad\Longleftrightarrow\quad
                      B_i\cap F_A(B_i)\ne0 .
\]
The choice of lift contributes \(z+p_0\).  Indeed every
successive quotient line in these flags has torsion first
Chern class.  In two flags of fixed relative position,
taking the two associated gradeds in either order gives
the same one-dimensional subquotients, and hence identifies
the line bundles in the order prescribed by the permutation.
At the end of the gallery \(F_A\) identifies them with
permuted dual \(q^l\)-th powers of the initial ones.  On a
cycle of length \(c\) a quotient line \(\mathcal L\) thus
satisfies \(\mathcal L\simeq\mathcal L^{\otimes(-q^l)^c}\).
This argument applies before forgetting any simple steps
and after imposing the vanishing conditions on the
\(\alpha_i\).  The Gysin calculation is equivariant
for the frame group, and the restricting line factor acts
only by scalar changes of the lifts.

To impose \(\alpha_1=\cdots=\alpha_{t_0}=0\), decompose
the first arrow into its unique reduced gallery and forget
its final simple steps in order \(1,\ldots,t_0\).
At step \(i\) the remaining relative position to \(F_A(B)\)
starts as \(s_{i-1}\cdots s_1\omega_4\).  Its \(i\)-space
is disjoint from \(F_A(B_i)\), while the \((i+1)\)-space
meets \(F_A(B_i)\) in a line.  The preceding \(i\)-space
is \(B_i\).  Requiring it to contain this line is precisely
the condition \(\alpha_i=0\), giving the shorter position
\(s_i\cdots s_1\omega_4\).  Conversely every intermediate
\(i\)-space except that preceding one gives the original
position, an affine line of choices.  These are successive
rank-one affine fibrations, giving \(p_0^{t_0}\).
After passing to the finite frame cover of \(B_A\) the
remaining fibre is the ordinary gallery displayed in
\eqref{gsq:local}.  Descent by finite group invariants gives
the formula, since this fibre has only unipotent
constituents, all self-dual.
\end{proof}

\subsection{The two extreme weights}

\begin{lemma}\label{gsq:extreme}
For the local gallery in \eqref{gsq:local} and a label
\(\nu\vdash4\), all weights \(j'\) satisfy
\[
        k_\nu-2t_0\le j'\le k_\nu+2(3-t_0).
\]
At the lower endpoint only
\(\nu=(t_0+1,1^{3-t_0})\) occurs, in degree
\(d_\nu+3-3t_0\).  At the upper endpoint only
\(\nu=(4-t_0,1^{t_0})\) occurs, in degree
\(d_\nu+6-3t_0\).
\end{lemma}

\begin{proof}
The proof uses the single cycles of sizes three and four already
calculated above. In this proof only, write
\[
  [i,j]_\nu=(i-d_\nu,j-k_\nu)
\]
for the two coordinates relative to the longest element. Thus a
label in the longest element has relative coordinates \((0,0)\).
Put \(A_t=X_{F_A}(\mathbf b_t\Delta_4)\), \(0\le t\le3\).
Within braid expressions abbreviate \(\mathbf s_i\) to \(i\).
We will use two elementary observations about these words.

First, for a braid \(p\) preceding \(\Delta\), twisted conjugacy
of \(p\Delta\) is ordinary conjugacy of \(p\), since the diagram
automorphism is conjugation by \(\Delta\). Only positive
representatives of the twisted classes are used as galleries.
In a product containing each of \(1,2,3\) once, with fixed signs,
all orders are conjugate. Cyclic rotation reduces to the two cyclic
orders, which are interchanged by commuting the outside generators
when they are adjacent. Second, if \(p^*\) reverses the order
without inverting, then
\[
       (p\Delta)^*\bigl((p^*)^{-1}\Delta\bigr)=\pi .
\]
For \(p=\mathbf b_t\) both displayed factors are positive.
Indeed, writing \(\theta(i)=4-i\), the second equals
\[
 \left(3^{-1}\cdots(t+1)^{-1}\Delta_4\right)
                \theta(t\cdots1).
\]
The parenthesis removes the reduced prefix
\((t+1)\cdots3\) from the longest lift, with an empty
product at \(t=3\). Now reversing the simple indices in
\((p^*)^{-1}\) and changing the order as above gives
\(\mathbf b_{3-t}\). Theorem~7.1 of \cite{ZConcentration} and self-duality
therefore identify the relative bidegrees for \(A_t\) and
\(A_{3-t}\) by negation in both coordinates, preserving
multiplicity.

For \(n=3,4\), take \(p\) to be the inverse of a product of
all \(n-1\) distinct generators. In dimension three one may
take \(p=(12)^{-1}\), so \(p\Delta_3=1\), with \(1\) here
denoting the first generator. In dimension four one may take
\(p=(132)^{-1}\), since \((132)^2=\Delta_4\) by the reduced
expression of the reversal. Thus Theorems~\ref{godd:formula}
and~\ref{gfour:formula} at inner rank zero apply directly.
There is one copy of each hook \(\nu=(n-h,1^h)\), with
\(0\le h<n\). Put \(a=n-1\). On the inverse and positive
products preceding \(\Delta_n\), respectively, the relative
coordinates are
\begin{equation}\label{sq:smallcycles}
  (-2a+h,-2(a-h)),\qquad (2a-h,2(a-h)).
\end{equation}
Indeed one can use the beta-set \(\{0,\ldots,n-1\}\) with
source \(a-h\). In dimension three the absolute pairs on the
inverse product, in increasing order of \(h\), are
\((2,2),(1,1),(1,0)\). In dimension four they are
\((6,6),(4,4),(3,2),(3,0)\).
Subtract \(d_\nu=\binom n2+\binom{n-h}2\) and
\(k_\nu=d_\nu-\binom{h+1}2\), then take complements for the
positive product. This proves the assertion for \(A_0,A_3\).

For the mixed case put \(s=\mathbf s_1\) and
\(\mathbf u=\mathbf s_3\mathbf s_2\Delta_4\).
We have \(\mathbf u=s\mathbf v\) with \(\mathbf v\) positive,
since the longest lift can be moved to the front.
Then \(X_{F_A}(s\mathbf u)\) and \(X_{F_A}(\mathbf v)\)
have the spectra of \(A_0\) and \(A_1\), respectively.
Set \(Z=X_{F_A}(\mathbf u)\). To compute it, factor
\(\Delta_4=\Delta_{\{2,3\}}\mathbf s_1\mathbf s_2\mathbf s_3\),
where the parabolic indices here name the last two simple
generators. This is the relative step \(d=1\) on the middle
group of size three in \eqref{gum:words}. By the size-one rule
of Theorem~\ref{godd:formula} the shift from \(\mu\) to a
one-box extension \(\nu\) is precisely
\((d_\nu-d_\mu,k_\nu-k_\mu)\).
Hence the relative coordinates for \(Z\) are those in the
positive column of \eqref{sq:smallcycles} with \(a=2\), once
for each extension. In particular the relative weights run
from zero to four. At zero the labels are \((1^4),(2,1,1)\)
in relative degree two. At four they are \((4),(3,1)\) in
relative degree four.

Let \(B\) and \(B'\) be the galleries of
\(\underline s\,\mathbf u\) and \(\underline s\,\mathbf v\),
respectively, with the underlined step closed. Forgetting the flag
between \(\underline s\) and \(s\) in \(B\) gives an affine-line
bundle over \(B'\). The forgotten flag ranges over the panel
minus its prescribed next flag. The relative top compact
cohomology of this bundle is the constant Tate line by the trace
map. With \(H(Y)=R\Gamma_c(Y,K)\), the two localization
triangles consequently take the form
\[
 \begin{gathered}
 H(X_{F_A}(s\mathbf u))\longrightarrow H(B)
                 \longrightarrow H(Z)\xrightarrow{+1},\\
 H(Z)(-1)[-2]\longrightarrow H(B)
                 \longrightarrow H(X_{F_A}(\mathbf v))(-1)[-2]
                 \xrightarrow{+1}.
 \end{gathered}
\]
Apply the exact projections to a fixed label and weight.
The first triangle bounds the relative weights on \(B\) by
\(0,6\). The second now bounds them on \(A_1\) by \(-2,4\).

At relative weight zero on \(B\), only the Steinberg label
can come from \(A_0\). Thus for \((2,1,1)\) the first
triangle identifies the contribution with that of \(Z\),
and the second shifts its relative degree from two to zero
on \(A_1\). The Steinberg label cannot contribute at weight
\(-2\) on \(A_1\), since its actual weight is zero and
\(k_{(1^4)}=0\).
At relative weight six on \(B\) only the trivial label is
possible. For \((3,1)\) the second triangle therefore identifies
the contribution on \(A_1\) at relative weight four with that
on \(Z\) lowered in degree by one, giving relative degree three.
The trivial label on \(A_1\) has absolute weight
\(2\ell(\mathbf v)=14\), hence relative weight two.
Here we used \cite[Propositions~3.3.14--3.3.15]{DMR}.
No further labels are possible at either endpoint. Negating
the relative coordinates gives the claim for \(A_2\).
\end{proof}

\begin{lemma}\label{gsq:cable}
The polynomial
\begin{equation}\label{gsq:anchor}
     \sum_{\nu\vdash4}\chi_\nu(1)z^{d_\nu}t^{k_\nu}D_\nu
\end{equation}
is the product of four successive odd cycles of size \(l\)
on \(\mu\).  In particular, at any lower target \(H\)
of that product there is a common bidegree \((i_1,j_1)\)
after the indicated shifts.  If \(H\) is obtained from
\(S\) by a single move \(u\mapsto u+4l\), put
\[
              \delta=\#\{1\le b\le3:u+bl\in S\}.
\]
Then among the hook labels \(\nu\) only
\((4-\delta,1^\delta)\) contributes to \eqref{gsq:anchor}
at \(H\), and it does contribute.
\end{lemma}

\begin{proof}
The left side is the polynomial on \eqref{gsq:plane}
with the choice of a complete flag opposite its \(F_A\)
transform, by Lemma~8.2 of \cite{ZConcentration}.  This is the
same as four ordered lines in \(A\) whose pairing
matrix under \(B_A\) is upper triangular with nonzero
diagonal.  For each line after the first take the
intersection of its flag space with the left orthogonal
of the preceding flag space.  The first line gives the
base for an odd cycle of size \(l\).  Project the other
three to its inner space.  As in the product calculation
of Lemma~\ref{gfour:oddpair}, lifting them back imposes
the unique triangular system of vanishings against the
first line.  For each lifted line the iterates with
exponents \(0,\ldots,a\) lie in the defining left
orthogonal for the inner quotient and project to the
iterates for the inner form.  Thus all
conditions on the remaining three lines are the same
conditions in that inner space, with three in place of
four.  Iteration proves the product assertion, including
the final coefficient on \(W_A\).  Its common bidegree
follows from Corollary~9.7 of \cite{ZConcentration} and telescoping
of the weights.

To compute the Euler coefficient, replace each of the
\(l=2a+1\) outer coordinates of the odd cycle by four
parallel coordinates in increasing order.  More precisely
the initial block sizes are \(a+1\) blocks of four, then
\(m\), then \(a\) blocks of four.  In the reversed block
sizes the permutation \(c\) sends the first \(a\) blocks
one place forward, the middle block to the middle block,
and the next four-block to the first position.  It fixes
the last \(a\) blocks.  Omit the middle block if \(m=0\).
The same spans and intersections as in \eqref{godd:orbit},
with dimensions multiplied by four on the moving blocks,
identify the relative variety with \eqref{gsq:plane}.
Indeed the end condition is now that \(A\) be complementary
to \(F_0(\sum_{i=0}^a\sigma^i A)\) in
\(F_0(\sum_{i=0}^{a-1}\sigma^i A)\), exactly nonsingularity
of \(B_A\).  The local groups are \(\mathrm{GU}_4(q^l)\)
and \(U_m\).  The \(l\) moving factors are permuted
cyclically, with the unitary involution on return since
\(l\) is odd.  The calculation in Lemma~\ref{godd:restriction}
gives the middle frame on \(W_A\).

For the outer frame write \(G\) for a covering matrix with
\(G^{-1}F_0(G)=u_1 c F_0(u_2)\) for elements \(u_1,u_2\)
of the block radical.  Let \(G_j\) denote its \(j\)-th
initial four-block, \(R_j\) the span of \(G_1,\ldots,G_j\).
For \(1\le j\le a\) we have
\[
             \sigma G_j\equiv G_{j+1}\pmod {R_j}.
\]
Indeed \(F_0(G)\) and \(G\) agree in the successive
quotients of the last \(a\) four-blocks, which \(c\)
fixes.  Taking the \(q\)-dual shows that \(F_0^2(G)\)
and \(F_0(G)\) agree in the corresponding first \(a\)
quotients.  The first \(j-1\) blocks of \(F_0(G)\) lie
in \(R_j\) and its \(j\)-th block equals \(G_{j+1}\)
modulo \(R_j\) by the covering equation.  Hence
\(R_j=\sum_{i=0}^{j-1}\sigma^i A\) and
\(\sigma^aG_1\equiv G_{a+1}\pmod{R_a}\), with \(R_0=0\).
The block in \(F_0(G)\) dual to \(G_{a+1}\) is the one
sent by \(c\) to the first position.  It agrees with
\(G_1\) modulo \(F_0(R_{a+1})\).  Consequently
\[
              (G_1,\sigma^aG_1)=(G_1,G_{a+1})=J_4
\]
in matrix notation, using \((A,R_a)=0\).  This proves
the outer frame assertion, including \(a=0\).  The two
frame maps intertwine the local actions, hence identify
the covering with the product of the frame torsors.

The torus calculation of Section~\ref{b:linear} now applies
to the two local factors. Up to the three label signs the
Euler coefficient at \(H\) is
\([s_H]s_\mu\psi_l(s_\nu)\), with \(\psi_l(p_j)=p_{lj}\).
For the
stated single move all changes take place on one runner
of the \(l\)-quotient.  The coefficient in absolute value
is that of \(s_\nu\) in the skew Schur function of a
ribbon of size four with \(\delta+1\) rows.  To see this
directly, apply the Murnaghan--Nakayama rule to the
multiplied cycle lengths, ending at \(\mu\).  Every
removal stays on its runner and no removal can occur on
an unchanged runner.  On the changed runner the signs
are precisely the ordinary ribbon signs, up to the
overall sign from crossing other runners.  The latter
telescopes by comparing the orders of beads by total
position and by runner followed by position.  On that
runner the single four-step change crosses \(\delta\)
beads, giving the indicated ribbon.

For completeness a ribbon with row lengths forming the
composition \(\alpha\) has skew Schur function
\(\sum_{\beta}(-1)^{\ell(\alpha)-\ell(\beta)}
\prod_j h_{\beta_j}\), summing over joins of neighboring
parts.  This follows by inclusion-exclusion on the
adjacent column inequalities, or by expanding the skew
Jacobi--Trudi determinant.  The coefficient of
\(s_{(4-b,1^b)}\) in \(\prod_jh_{\beta_j}\) is
\(\binom{\ell(\beta)-1}{b}\), by choosing the entries
below the top-left box in a semistandard hook tableau.
The alternating sum is one for \(b=\delta\) and zero
otherwise.  All \(D_\nu\) at a given target are
concentrated after the displayed shifts by the first
assertion, so the Euler computation proves the actual
support claim.
\end{proof}

\subsection{Using the two endpoints and a commuting square}

\begin{proof}[Proof of Theorem~\ref{gsq:formula}]
First suppose the target \(T\) admits the two-hook removal
at \(x+2\) or at \(y\).  The resulting \(H\) is obtained
from \(S\) by
\[
 (u,v)=(x+2,y)\quad\text{or}\quad (u,v)=(x,y-2),
                    \qquad v=u+4l .
\]
The closed piece \eqref{gsq:closed} cannot give this label
at the required weight.  It would need the same \(x,y\)
after the same two-hook removal from \(S\), which is
impossible.  On the remaining pieces use
Lemmas~\ref{gsq:pieces}--\ref{gsq:cable}.
Let \((i_1,j_1)\) be the common bidegree in
\eqref{gsq:anchor} at \(H\).  On the \(l\)-runner such a
chain uses each step from \(u+bl\) to \(u+(b+1)l\),
\(0\le b<4\), exactly once.  Indeed the net number of
beads crossing each cut is determined by the endpoints.
An occupied intermediate site must be emptied before
being filled and a vacant one filled before being emptied.
These relations orient a path on the four steps, so
there is a compatible order. The four source sizes form
the multiset \(\{m,m+l,m+2l,m+3l\}\) and the destinations
are \(u+l,u+2l,u+3l,u+4l\). These two multisets can be
summed separately, regardless of the order of the moves.
Thus the sum of the odd weights is
\[
       j_1=\sum_{b=0}^3\bigl(m+bl+u+(b+1)l-k\bigr)
            =4(m+v-k).
\]
In the first case \(j=j_1\), and in the second
\(j=j_1+8\).  Thus in
\eqref{gsq:local} the first case requires the lower
endpoint of Lemma~\ref{gsq:extreme} together with \(z\), and
the second requires the upper endpoint together with
\(p_0\).  Indeed the prefactor shifts the weight by
\(2t_0\) or \(2t_0+2\).  In the first case the unique
hook from Lemma~\ref{gsq:cable} forces \(t_0=3-\delta\)
and hence degree \(i_1+4-t_0=i_1+1+\delta\).
In the second it gives \(t_0=\delta\) and degree
\(i_1+8-\delta\).

These are the degrees of \eqref{gsq:degree}.  Here is
an explicit check.  The sum of the four counts in
\eqref{godd:degree} counts an entry strictly between
\(u+bl\) and \(u+(b+1)l\), \(0\le b<4\), exactly \(b\)
times plus once if it has the parity of \(u+bl\).
An entry above \(v\) is counted four times.  An occupied
intermediate site \(u+bl\), \(1\le b\le3\), contributes
\(b\) in total.  Indeed when making the step at site
\(u+cl\) its next site is vacant, and the number of
beads of the moving progression strictly above its
source is unchanged by the other steps already made.
On the strict intervals the indicated counts agree with
\(f_r\) in both cases, by substitution of \(r=2l+1\).
More explicitly, for even offsets \(c\) the value of
\(f_r(c)\) jumps from one to three at \(r\), and for odd
offsets it jumps from zero to two to four at \(r/2\)
and \(3r/2\).  Taking \(c\) from \(x\), the coefficients
at the three sites \(u+bl\) are \(b+1\) in the first
case and \(b-1\) in the second.  In the first case \(u\)
itself contributes one and \(x+1\) contributes zero.
In the second case \(v\) was vacant and \(y-1\) contributes
four in both calculations.  This proves the formula
whenever either endpoint is available.

We give a reduction that avoids any need to analyze the
middle weights of the four-dimensional galleries.  If
\(c>y+2\) is a two-hook removal on the same progression
as \(x\) in the target, it is also available in the
source.  Only the closed piece can give the resulting
label at weight \(j\).  Indeed the target of the
restriction has a loss at \(c\) above both gains
\(c-2,y\), so it cannot be reached from \(S\) by any
chain of upward hooks.  Every \(D_\nu\) is supported
on such chains by \eqref{gsq:anchor}.  In the closed
piece the weight forces the same \(x,y\), hence that
same lowering.  We conclude that the degree increases
by eight from the lowered source to the original one.
The proposed degree has the identical increment.  Thus
their difference is invariant under such a lowering,
or its reverse, regardless of the rank.

In particular we can move the finitely many beads above
\(y\) on that progression sufficiently far up to make
the sites \(y-2+d\) and \(y-4+d\) vacant.  Move them
in descending order by steps of two, using the preceding
invariance.  Both sites are strictly above \(y\) since
\(d\ge6\).  If \(y-2\) is now vacant we have the second
endpoint case.  Otherwise take the commuting move
\[
                     y-2\longmapsto y-2+d
\]
out of both the source and the target.  Each of these
two steps has the second endpoint available, since
\(y-4+d\) is vacant.  The original move from the new
source has that endpoint as well, since \(y-2\) has
been vacated.  Thus the difference between actual and
proposed degrees is zero on three sides of this square.
By the square identity at the beginning of the section
it vanishes on the fourth.  Reversing the initial
changes completes the proof.
\end{proof}

\begin{example}[A square at size six]
At \(m=0,\ k=d=6\) the offsets \(1,\ldots,5\) in
\eqref{gsq:degree} contribute \(0,1,2,3,4\).
For the hook \((x+1,1^{5-x})\), \(0\le x\le5\),
the formula gives \(j=4x\) and
\(i=4x+\binom{5-x}{2}\). In increasing order of \(x\)
the pairs are
\[
       (10,0),\ (10,4),\ (11,8),\ (13,12),\
       (16,16),\ (20,20).
\]
For \(x=3\) the move is \(3\mapsto9\) across two
occupied sites. Only the second of these sites changes
the degree relative to the weight.
\end{example}

\section{The remaining unitary square and its two-cycle comparison}
\label{gtail:section}

\begin{theorem}\label{gtail:formula}
Formula \eqref{gsq:degree} holds also for \(d=8a+2\),
\(a\ge1\).  At \(d=2\) it holds for the additional
relative full twist.  The empty word at \(d=2\) has \(i=j=0\).
\end{theorem}

We separate the proof into the relative galleries, the
braid calculations and the determination of the degrees.
Throughout the part with \(a\ge1\) put
\[
 s=4a,\quad r=s+1,\quad d=2s+2,\quad
 N=m+2s,\qquad A=2a-1,\quad B=6a+1,\quad A+B=2s .
\]
Thus \(N\) is the dimension after restricting to an isotropic
line.  In that dimension write \(\mathbf v_s\) for the
single word \(v\) of \eqref{gum:words} with index \(s\), and
put \(\mathbf h=\mathbf v_s^2\).  Its inner interval \(I\)
is the middle \(m\) coordinates.  Write \(\theta\) for
reversal on the simple reflections.

\subsection{The relative galleries in the four charts}

For \(0\le t_0\le3\) let
\[
 \mathbf b_{t_0}=\mathbf s_3\cdots\mathbf s_{t_0+1}
                      \mathbf s_{t_0}^{-1}\cdots\mathbf s_1^{-1}.
\]
Use \(P(\mathbf u)\) for the relative polynomial from
\(\mu\) at the given lower target, with final unitary
Frobenius, and put \(p_0=z^2t^2,\ G_0=z+p_0\).

\begin{lemma}\label{gtail:charts}
For the chart \eqref{gsq:chart} the restriction polynomial is
\begin{equation}\label{gtail:chartformula}
                  p_0^{t_0}G_0\, P(\mathbf b_{t_0}\mathbf h).
\end{equation}
All four indicated words are positive after cancellation.
The closed piece is still \eqref{gsq:closed}.
\end{lemma}

\begin{proof}
In the normalized coordinates of Section~\ref{gsq:section}
put
\[
 \begin{gathered}
 D=\langle v_1,v_2,v_3,w\rangle,\quad v_4=w,\qquad
 P_2=\langle v_1,v_2\rangle,\quad
 Q_2=\langle a_2,a_3\rangle,\\
 \beta(b,c)=(b,\sigma^{a-1}c),\qquad
 \gamma(b,c)=(b,\sigma^{a}c).
 \end{gathered}
\]
Here \(a_0=-w,\ a_i=v_i-\alpha_i w\) for \(1\le i\le3\).
As \(g=4a-1\), the equations become
\begin{equation}\label{gtail:incidence}
\begin{aligned}
 &(D,\sigma^jD)=0\quad(0\le j<a-1),\\
 &\beta(a_i,v_j)=0\quad(0\le i\le3,\ 1\le j\le\min(i+2,4)),\\
 &\beta(a_0,v_3)\beta(a_1,v_4)\ne0,\\
 &\gamma(a_2,v_1)\gamma(a_3,v_2)\ne0,\qquad
                                   \gamma(a_3,v_1)=0 .
\end{aligned}
\end{equation}
In \eqref{gsq:coordinates} the full blocks with
\(0\le t'<a-1\) give the first line by induction.
For \(t'=a-1\) the column \(j\) has offset
\(4a-4+j-i\) from row \(i\).  Thus the entries through
\(j=i+2\) vanish and \(j=i+3\), when present, gives
a pivot.  For \(t'=a\) only rows \(2,3\) and columns
\(1,2\) enter the tests.  All \(w\)-terms in the
\(V_0\)-component pair to zero with \(a_2,a_3\) since
\(\beta(Q_2,D)=0\).  In the \(e\)-component the only
term still to check is
\((\sigma^a v_j,w)=\beta(w,v_j)^q\), zero since
\(\beta(D,P_2)=0\).  This leaves precisely the last
line of \eqref{gtail:incidence}.  These substitutions
also prove the converse.  The four vectors spanning
\(D\) are independent.  Indeed the \(\beta\)-pivots
separate \(a_0,a_1\) modulo \(Q_2\), and the
\(\gamma\)-pivots give independence on \(Q_2\).
In particular the left and right radicals of \(\beta\)
on \(D\) are \(Q_2\) and \(P_2\), respectively.

Extend \(v_{j+4}=\sigma v_j\) for \(j\ge1\), and let
\(E_j=\langle v_1,\ldots,v_j\rangle\) for \(1\le j\le s\).
Define upper spaces \(U_j\) of codimension \(j\) in \(V_0\)
by
\[
 F_0(U_1)=\langle a_2\rangle,\qquad
 F_0(U_j)=Q_2+\sigma E_{j-2}\quad(2\le j\le s),
 \qquad E_0=0 .
\]
Use \(\mathcal B\) for this partial flag and
\(\mathcal C\) for the one obtained by replacing \(E_i\)
by \(C_i=\langle w\rangle+E_{i-1}\) for \(1\le i\le3\),
and put \(C_i=E_i\) for \(i\ge4\).  Then
\begin{equation}\label{gtail:orbit}
        \mathcal B\xrightarrow{s_3s_2s_1}\mathcal C
                                  \xrightarrow{h}F_0(\mathcal B).
\end{equation}
For the ranks consider a relation
\(\sum_{i=0}^{a-1}\sigma^i d_i=0\), \(d_i\in D\).
Pair it first with \(\sigma^{a-1}D\).  The terms with
\(i>0\) vanish, so \(d_0\in Q_2\).  Pair it next with
\(\sigma^a P_2\).  The term with \(i=1\), if present,
vanishes by \(\beta(D,P_2)=0\), as do all later terms.
Since \(\gamma\) pairs \(Q_2\) perfectly with \(P_2\),
we have \(d_0=0\).  Apply inverse \(\sigma\) and repeat.
Thus \(E_s=\bigoplus_{i=0}^{a-1}\sigma^i D\).
Also \(Q_2\cap\sigma E_{s-2}=0\), since
\(\sigma E_{s-2}\) pairs to zero with \(\sigma^a P_2\)
and \(Q_2\) pairs perfectly with it.  For the last
translate in \(\sigma E_{s-2}\) this uses
\((P_2,P_2)=0\), also true for \(a=1\) by \(\beta(D,P_2)=0\).

We have \(E_s\subset U_s=F_0(\sigma^{-1}Q_2+E_{s-2})\).
In fact
\[
 E_{s-2}=\sum_{i=0}^{a-2}\sigma^iD+\sigma^{a-1}P_2 ,
\]
so vanishing against \(E_{s-2}\) follows from the
first line of \eqref{gtail:incidence}, its \(q\)-th powers
and \(\beta(D,P_2)=0\).  Vanishing against
\(\sigma^{-1}Q_2\) follows from \((Q_2,E_s)=0\).
The definitions give \(C_{j+2}=C_2+F_0(U_j)\) and
\(U_{j+2}=U_2\cap F_0(E_j)\) through \(j=s-2\).
The \(\beta\)-pivots give \(C_1\not\subset F_0(E_{s-1})\),
\(C_2\cap F_0(E_{s-1})=\langle a_1\rangle\) and
\(C_2\cap F_0(E_s)=0\).  The \(\gamma\)-pivots give
\(\sigma^a v_1\notin U_1\) and
\(\sigma^a P_2\cap U_2=0\).  Thus the last two directions
of the transformed lower flag are \(\sigma^a v_1,\sigma^a v_2\)
modulo \(F_0(U_{s-2})=Q_2+\sigma E_{s-4}\).
To make the upper flag explicit put \(P=\sigma^a P_2\)
and \(M=F_0(E_s+\sigma^{-1}Q_2)\).
Taking \(q\)-th powers of \((E_s,\sigma^{a-1}P_2)=0\)
gives \(P\subset F_0(E_s)\). Since \(P\cap U_2=0\),
the intersections with \(U_2\) and dimensions give
\[
 \begin{aligned}
 F_0(E_j)&=U_{j+2}\oplus P &&(0\le j\le s-2),\\
 F_0(E_s)&=M\oplus P,\\
 F_0(E_{s-1})&=F_0(E_s)\oplus\langle a_1\rangle .
 \end{aligned}
\]
The last equality uses the two \(\beta\)-pivots.
As in \eqref{gsq:model}, in a basis adapted to
\(\mathcal C\) the transformed lower flag uses positions
\(3,\ldots,s,N,N-1\), and the upper flag omits
\(N-2,\ldots,N-s+1,1,2\) in order.  This proves
the second arrow of \eqref{gtail:orbit}.  The first
arrow moves the fourth basis line to the first position.

Conversely take \eqref{gtail:orbit} and a nonzero lift
\(w\) of \(C_1\).  The first arrow gives
\(C_i=\langle w\rangle+E_{i-1}\) for \(i\le4\), with
\(C_4=E_4\).  The second gives both recursions above.
In particular \(Q_2=F_0(U_2)\) is complementary to \(C_2\)
in \(E_4\), and
\[
 E_{j+4}=E_4+\sigma E_j \quad(0\le j\le s-4),\qquad
 F_0(U_j)=Q_2+\sigma E_{j-2}\quad(2\le j\le s).
\]
The first sum has full dimension.  It follows that
\(F_0(U_{s-1})=F_0(U_{s-2})+\sigma^a E_1\)
and \(F_0(U_s)=F_0(U_{s-2})+\sigma^a E_2\).
The positions \(N,N-1\) in the second arrow show that
\(\sigma^a E_1\not\subset U_1\) and
\(\sigma^a E_2\cap U_2=0\).  This proves the two
nondegeneracy tests on \(\gamma\).
Recover the lines of \(a_i\) in order as
\[
       C_2\cap F_0(E_{s-1}),\qquad F_0(U_1),\qquad
                   Q_2\cap F_0(\sigma^a E_1).
\]
For \(i=1,2\) the lines lie in \(C_{i+1}\) outside
\(C_i\) by the orbit.  The third line is complementary
to \(F_0(U_1)\) in \(Q_2\) by the first test on
\(\gamma\), so it lies outside \(C_3\).  Projecting
along \(w\) in \(C_{i+1}=\langle w\rangle\oplus E_i\)
recovers \(v_i,\alpha_i\) up to common scalar, with
\(v_i\) extending \(E_{i-1}\) to \(E_i\).  The recursions
recover every later step.  The inclusion \(E_s\subset U_s\)
gives all lower vanishings and the two radical conditions
on \(\beta\).  The positions of \(C_1,C_2\) with respect
to \(F_0(E_{s-1}),F_0(E_s)\) give the two \(\beta\)-pivots.
The definition of \(a_3\) gives the remaining zero of
\(\gamma\).  Thus the reconstruction satisfies all of
\eqref{gtail:incidence}, including when \(a=1\) and
\(E_{s-4}=0\).

We check the inner frame, since the left and right radicals
of \(\beta\) can meet.  In the normalized four-line model
the space \(K_0\) is the sum of \(\langle f\rangle\)
and \(E_s+\sigma^a P_2\), and \(S_0\) the sum of
\(\langle f+w\rangle\) and \(\sigma E_{s-2}\).
Thus the inner quotient is
\[
       F_0(E_s+\sigma^a P_2)/\sigma E_{s-2}.
\]
For \eqref{gtail:orbit} it is the quotient
\[
       F_0(E_s+\sigma^{-1}Q_2)/(Q_2+\sigma E_{s-4}).
\]
Here the first arrow leaves the middle quotient unchanged,
and the second identifies it by the common intersection
of the upper spaces as in \eqref{gsq:model}.  The common
model of these two quotients is
\[
       F_0(E_s+\sigma^a P_2+\sigma^{-1}Q_2)/
                                     \sigma E_{s-4}.
\]
On the first radical \(\sigma E_{s-2}\), the extra
equations against \(\sigma^{-1}Q_2\) vanish on
\(\sigma E_{s-4}\) and are independent on \(\sigma^a P_2\),
since
\[
       (\sigma^a P_2,\sigma^{-1}Q_2)^q=(Q_2,\sigma^a P_2)
\]
entrywise with the order of the arguments reversed.
On the second radical \(Q_2+\sigma E_{s-4}\), the equations
against \(\sigma^a P_2\) vanish on \(\sigma E_{s-4}\)
and are independent on \(Q_2\).  Thus both projections
from the common numerator are surjective and have exactly
the stated common kernel.  The induced isometry identifies
the two frame systems.

Finally impose \(\alpha_1,\ldots,\alpha_{t_0}=0\).
Successively these conditions mean
\[
 E_1\subset F_0(E_{s-1}),\qquad F_0(U_1)\subset E_2,
                         \qquad F_0(U_2)\subset E_3 .
\]
The second equivalence uses \(a_2=v_2-\alpha_2 w\).
The third uses also the second condition, since we already
have \(\langle a_2\rangle\subset E_2\).
For the successive deletions the first four inverse
positions of the remaining arrow to \(F_0(\mathcal B)\)
start at \((N-s+2,N-s+1,1,2)\).  Just before deletion
\(i\) the value at \(i\) is \(N-s+2\), followed by
\(N-s+1,1,2\) for \(i=1,2,3\), respectively, at \(i+1\).
In the two-dimensional quotient \(C_{i+1}/E_{i-1}\)
the smaller value picks out a unique line.  Requiring
\(E_i/E_{i-1}\) to be this line is precisely the
\(i\)-th displayed incidence, because the respective
transformed spaces are \(F_0(E_{s-1}),F_0(U_1),F_0(U_2)\).
In each case this interchanges the inverse positions
and decreases length by one.  Hence
\(\mathbf s_{t_0}^{-1}\cdots\mathbf s_1^{-1}\mathbf h\)
is the positive lift of the shortened arrow.

The forgotten \(i\)-space may be any line in that
quotient except the prescribed one.  This gives the
successive affine-line bundles, with factor \(p_0^{t_0}\).
The nonzero lift of \(C_1\) gives \(G_0\) before these
deletions, by the line-bundle calculation in
Lemma~\ref{gsq:pieces} applied to the outer quotient lines.
The restricting \(\mathrm{GL}_1(q^2)\) acts by scalars
on this lift.  The deleted simple steps have indices
at most three, strictly less than \(s\).  They leave
the middle quotient unchanged, and the shortened arrow
induces the same identification on it.  The coefficient
therefore descends throughout.  This proves
\eqref{gtail:chartformula}.
\end{proof}

\subsection{An auxiliary odd cycle}

For \(b=6a+1\) put \(r_0=(b-1)/2,\ p=r_0+1\).
In dimension \(m+b\) use the ordinary odd-cycle word
\(\mathbf u=\mathbf s_1\cdots\mathbf s_{m+r_0}\)
and set
\[
              \mathbf c_3=\mathbf u\,\theta(\mathbf u)\,\mathbf u .
\]
We need the support and weights for this third power
in the twisted coset.

\begin{lemma}\label{gtail:triple}
The relative word \(\mathbf c_3\) is reduced.  It has
exactly the \(b\)-hook support of Theorem~9.1 of \cite{ZConcentration},
each with multiplicity one.  The weight for a move
\(x\mapsto y=x+b\) is \(3(m+y-k)\).
The same assertions hold after diagram reversal.
\end{lemma}

\begin{proof}
The present word is a twisted cube, so we apply the
double coset test of Section~\ref{b:exchange} directly.
Use \(L_i=i,\ H_i=n+1-i,\ B_i=p+i,\ D_i=n-r_0+1-i\),
and \(J=[2p+1,n-2r_0]\), with \(n=m+b\).
In particular the outer cycle
\((L_1,H_1,\ldots,L_{r_0},H_{r_0},L_p)\) is now cubed.
It remains a single cycle since \(3\nmid b\).
The one-line list of \(c_3\) has low part
\(L_3,\ldots,L_p,H_1\), then the increasing middle
interval \(I\), then \(L_2,L_1,H_{r_0},\ldots,H_2\).
Its inversion count is
\(2(r_0-1)+(m+p)+2m+1=3(m+r_0)\).
This proves reducedness.  The angular relabeling
of \eqref{gum:angular} for \(\mathbf u\theta\) transports
its cube as well.  Three consecutive angular intervals
give the same length since their combined angle is less
than \(\pi\).  The same eigenvector now has eigenvalue
\(2\cos(3\pi/b)\) for the sum with the inverse.
The coset argument of Section~\ref{b:exchange} therefore
leaves \(b\) rotations and at most one exchange. At
\(m\ge b\) it remains to verify \eqref{gum:exchange} for
the corrected word \(h_3=a_3c_3\), with \(a_3\) the same
construction on the inner interval. The one-line list
shows that \(c_3\) carries \(\omega I\) increasingly to
\(I\), so \(\ell(a_3c_3)=\ell(a_3)+\ell(c_3)\).
The two outer cycles of \(h_3\omega\) are identical
under the exchange \(x\), and the restriction to \(J\)
is reversal. Hence \(xh_3=h_3\theta(x)\).

For the omission test of Section~\ref{b:exchange} consider
\[
 \Delta_{a_3}\Delta_{c_3}\nabla_{\theta(x)}
                     \nabla_{c_3^{-1}}\nabla_{a_3^{-1}}.
\]
Put \(n=m+b\).  Starting on the right of
\(\nabla_{\theta(x)}\), and later on the left using
inverse lists, we read the simple letters of \(c_3\)
from right to left.  They give three passes, specified
by the start and end positions of the carried entry,
\[
                n-r_0\longrightarrow1,\qquad
                p\longrightarrow n,\qquad
                n-r_0\longrightarrow1 .
\]
On the right list put \(B'_i=r_0+i\),
\(D'_i=n-p+1-i\).  The first \(r_0\) positions start
with \(B'_1,\ldots,B'_{r_0}\), the last \(p\) with
\(D'_p,\ldots,D'_1\), and the middle is increasing.
If the preceding passes are full, the three starting
entries are successively \(D'_p,B'_{r_0},D'_{r_0}\).
This follows by shifting the entries on each pass by
one position opposite to the carried entry.
For the left list, after a full right half the starting
list is \(xh_3\).  On the first \(r_0\) positions it
reads \(B_3,\ldots,B_p,D_1\), and on the last \(p\)
it reads \(B_2,B_1,D_{r_0},\ldots,D_2\).  The middle
contains the outer values and \(J\) in some order.
Thus the three left starting entries are \(B_2,D_1,B_1\).

On a leftward right-list pass, the first omission can
replace the carried entry only by a larger one, hence
one of the largest \(p\) values.  On the rightward pass
it can replace it only by one of the smallest \(r_0\)
values.  Indeed these are the only such values encountered
on the respective passes, by the two end lists and their
one-position shifts.  The resulting extreme value stays
in the indicated range until the endpoint.  It is still
in one of the first two or last two positions after the
remaining passes, and the subsequent inner word cannot
change it.  Hence in the inverse list for left multiplication
some high outer position contains one of the smallest
two entries, or some low outer position contains one of
the largest two.  Here the initial outer intervals have
sizes \(r_0,p\) from the left and right.  They change to
\(p,r_0\) after the first pass, back to \(r_0,p\) after
the second, and to \(p,r_0\) finally.

Such a defect cannot disappear.  On a leftward pass an
entry in the high interval stays there unless it is at
the start of the pass.  In that case an entry at least
as small reaches position one by the reversed omission
rule. In particular the limiting high value \(n-r_0\)
in the right list is the very first leftward starting
position in the inverse list. On a rightward pass the old
high interval stays
inside the new one, since entries can move left at most
once unless carried to the right endpoint.  The symmetric
argument applies to a large entry in the low interval.
An entry reaching either endpoint remains outer through
the remaining passes, as \(r_0\ge3\).  This rules out a
right outer omission.  If the right outer word is full,
the middle list is increasing, so the right inner word
admits no omission.

On the left, the same lists give that a first omission
in a leftward pass can replace \(B_2\) or \(B_1\) only
by a low outer value.  In the rightward pass it can
replace \(D_1\) only by a high outer value.  This again
leaves an outer value in an outer position.  The full
branch gives index \(a_3^{-1}x\) before the last inner
multiplication.  Since \(x\) is minimal, that remaining
product is
\(\Delta_{a_3}\nabla_{a_3^{-1}}\nabla_x=\nabla_x\).
The terms with an outer omission lie outside \(D_*\)
even after the last inner multiplication, since that
multiplication only permutes inner values.  Their
costandard restrictions by \(j_{D_*}^!\) vanish.
The surviving term gives \eqref{gum:exchange} without
a shift.

Write \(R_m^{(3)}\) for the induction attached to
\(\mathbf c_3\). The corrected exchange fixes the common
inner interval up to its specified reversal and interchanges
the two identically ordered cycles. It relabels only trivial
torus coefficients. Removing the correction as in
Section~\ref{b:exchange} gives the term
\(R_{m-b}^{(3)}(R_{m-b}^{(3)})^R\) if \(m\ge b\).
The other terms are \(b\) copies of the identity. We claim
that the endomorphism complex of \(R_m^{(3)}M\) for a
simple \(M\) is concentrated in degree zero. For these bounded functors on split semisimple
categories the left and right adjoints agree. Indeed both
are obtained by transposing the matrix of multiplicity
complexes and taking the linear dual in each entry.
Thus by adjunction
the extra term is the endomorphism complex of
\((R_{m-b}^{(3)})^R M\). By induction on \(m\) every simple
in this last object occurs in at most one degree, since
the previous assertion for each simple at size \(m-b\)
gives exactly this property for its induction, and adjunction
reverses the shifts. Semisimplicity puts the extra term in
degree zero, just as for the identity terms. This proves
the claim, including the initial case \(m<b\), and excludes
copies of any one label in different degrees.

The outer torus cycle still has length \(b\). Transitivity
and \eqref{half:LS} therefore give precisely the same
signed hook rule. The power relation for the cube has
\(D=2b\) and \(K_0=3\) by cubing \eqref{rwt:power}. The
weighted Euler identity \cite[Lemma~12.1]{ZConcentration}
applies to this power relation with any local label. Inverting
the unitary probe matrix at the level of weight-graded Euler
characters is legitimate since at weight variable one its
determinant is the nonzero character-table determinant up to
sign. Concentration thus gives
\(j=3(C_\lambda-C_\mu)/b=3(m+y-k)\) by the added contents.
Diagram reversal acts trivially on the labels by
\eqref{half:LS}.
\end{proof}

\subsection{Positive galleries and the rank-one triangles}

We only need positive relative galleries.  In what follows
a negative simple letter on the left of a positive lift
indicates cancellation of a left descent.  The resulting
word is again a positive lift.  For any positive relative
steps fixing the middle coordinates pointwise, their
polynomial is unchanged by a braid equality, or by
\[
             P(\mathbf p\mathbf X)=
                     P(\mathbf X\theta(\mathbf p)).
\]
Indeed insert any ordinary inner probe \(\mathbf y\).
Each step commutes with every simple letter of this
probe by length additivity on both sides.  Apply the
ordinary braid isomorphisms or positive cyclicity after
commuting \(\mathbf p\) past the probe, and cancel the
invertible probe matrix as in \eqref{rwt:calibrate}.

Write \(D_1\to D_2\to D_3\to\) for the assertion
that the indicated polynomials have, at each weight,
the dimensions of a long exact sequence
\[
             \cdots\to D_1^i\to D_2^i\to D_3^i
                                 \to D_1^{i+1}\to\cdots .
\]
Only dimensions and support will be used.  For any
outer simple \(\mathbf b\) and positive flanking words
\(\mathbf X,\mathbf Y\) as above we have
\begin{equation}\label{gtail:rankone}
  G_0P(\mathbf X\mathbf b\mathbf Y)
       \longrightarrow P(\mathbf X\mathbf b^2\mathbf Y)
       \longrightarrow p_0P(\mathbf X\mathbf Y)\longrightarrow .
\end{equation}
This is the relative form of the rank-one triangle of
\cite[Proposition~3.2.10]{DMR}. For cyclic shifts on the
cover see \cite[Lemmas~7.22--7.23]{PDM}.
Indeed in the two positive simple steps the intermediate
subspace
lies on a projective line.  When the two endpoint subspaces
are equal, the intermediate subspace has an affine line of
choices, giving the closed term.  When they are distinct,
the intermediate subspace has a punctured line of choices
over the gallery with one simple step.  This is the
complement of the zero section in the bundle of
homomorphisms between the two endpoint lines in their
rank-two quotient.  The first Chern class vanishes over
\(K\) by the same torsion argument as for
\eqref{gsq:local}.  It applies to all the outer line
quotients since every step preserves the middle block.
The coefficient is pulled back from the contracted
gallery in both descriptions, as the two steps act
only on outer coordinates and the torus label is trivial.
Thus compact Gysin gives the factor \(G_0\).
Localization, projection to the two labels and passage to
one weight give \eqref{gtail:rankone}.  This construction
uses only ordinary positive relative varieties.

\smallskip
\noindent\emph{Transporting the insertions.}
Put
\[
 \mathbf U_i=\mathbf s_i^{-1}\mathbf h\quad(i=1,2),
 \qquad
 \mathbf R=\mathbf s_2^{-1}\mathbf U_1,\qquad
 \mathbf W=\mathbf s_3^{-1}\mathbf R.
\]
These are positive lifts by the descents in
Lemma~\ref{gtail:charts}, including the descent at
\(2\) of \(h\) itself.  At each pair of labels use
the abbreviations
\[
\begin{array}{lll}
 S^+=P(\mathbf s_1\mathbf h),&
 Q=P(\mathbf s_2\mathbf s_1\mathbf h),&
 O=P(\mathbf s_2\mathbf s_1^2\mathbf h),\\
 S^-=P(\mathbf U_1),&
 R=P(\mathbf R),& W=P(\mathbf W).
\end{array}
\]
We also have \(S^+=P(\mathbf s_2\mathbf h)\) and
\(S^-=P(\mathbf U_2)\).  For the first equality use
\(\mathbf s_2\mathbf v_s=\mathbf v_s\mathbf s_1\),
\(\theta(\mathbf v_s)=\mathbf v_s\), and cyclicity.
For the second write \(\mathbf v_s=\mathbf s_1\mathbf u\)
by its first descent.  Then
\(\mathbf U_1=\mathbf u\mathbf v_s\) and
\(\mathbf U_2=\mathbf v_s\mathbf u\), as follows from
the same braid equality.

The four polynomials \(P(\mathbf b_{t_0}\mathbf h)\)
of \eqref{gtail:chartformula}, in order, are
\begin{equation}\label{gtail:fold}
                            O,\quad S^+,\quad S^-,\quad W .
\end{equation}
The last is the definition of \(W\).
For the first three, cyclically move the initial
letter \(\mathbf s_3\) to the end, applying \(\theta\).
The new adjacent pair can be moved back through
\(\mathbf h\) to the left.  Its indices then form the
image of the original pair under \(h\omega_N\).
On the outer list \(L_1,\ldots,L_s,H_1,\ldots,H_s\)
this permutation advances by \(s+2\).  After \(2a-1\)
such operations the pair starting at \(3\) starts at
\(1\), since \(3+(2a-1)(4a+2)=8a^2+1\).
No earlier iterate reaches \(1\) or returns to \(3\),
because the orbit has length \(s\).  The first list
index is always odd, so the pair stays adjacent on
one side.  At intermediate steps it is disjoint from
the first three coordinates.

More explicitly, if a pair at index \(i\) has image
at index \(j\), then
\(\mathbf h\theta(\mathbf s_i)=\mathbf s_j\mathbf h\).
For positive lifts this follows from the permutation
identity by length additivity, or by removing a common
simple factor in the descent case.  At intermediate
steps the same argument gives
\[
 \mathbf U_1\theta(\mathbf s_i)=\mathbf s_j\mathbf U_1,
 \qquad
 \mathbf R\theta(\mathbf s_i)=\mathbf s_j\mathbf R
\]
since \(s_j\) commutes with \(s_1,s_2\).
Thus in each of the three words the transported letter
can be brought to the beginning for the next cyclic
move.  At the final step \(j=1\), the products
\[
 \mathbf h\theta(\mathbf s_i),\qquad
 \mathbf U_1\theta(\mathbf s_i),\qquad
 \mathbf R\theta(\mathbf s_i)
\]
are respectively \(\mathbf s_1\mathbf h,\mathbf h,\mathbf U_2\).
For the last two this is a length-additive multiplication
by one simple letter.  Including the remaining initial
letters gives \eqref{gtail:fold}.

Put \(B_0=P(\mathbf s_2\mathbf U_1)\).
The four instances of \eqref{gtail:rankone} we need are
\begin{equation}\label{gtail:fourtriangles}
\begin{aligned}
  G_0 S^+ &\longrightarrow Q\longrightarrow p_0 B_0
                                                  \longrightarrow ,\\
  p_0 G_0 S^- &\longrightarrow p_0 B_0\longrightarrow p_0^2 R
                                                  \longrightarrow ,\\
  G_0 Q &\longrightarrow O\longrightarrow p_0 S^+
                                                  \longrightarrow ,\\
  G_0 R &\longrightarrow S^-\longrightarrow p_0 W
                                                  \longrightarrow .
\end{aligned}
\end{equation}
In order, use the following triples
\((\mathbf X,\mathbf b,\mathbf Y)\) in
\eqref{gtail:rankone},
\[
  (\mathbf s_2,\mathbf s_1,\mathbf U_1),\quad
  (1,\mathbf s_2,\mathbf R),\quad
  (\mathbf s_2,\mathbf s_1,\mathbf h),\quad
  (1,\mathbf s_3,\mathbf W).
\]
Multiply the second sequence by \(p_0\).  In the last
sequence \(\mathbf s_3\mathbf W=\mathbf R\) and
\(P(\mathbf s_3^2\mathbf W)=P(\mathbf s_3\mathbf R)=S^-\)
by \eqref{gtail:fold}.  In particular at any weight where
\(S^-\) vanishes the boundary map identifies degree \(i\)
of \(p_0 W\) with degree \(i+1\) of \(G_0 R\).

\subsection{The two unequal odd sizes}

\begin{lemma}\label{gtail:orders}
The polynomial \(Q\) is the product of the following
two relative steps, taken in the order listed.
\begin{enumerate}
\item the diagram reverse of Lemma~\ref{gtail:triple}
      for size \(B\),
\item the ordinary odd word for size \(A\).
\end{enumerate}
The polynomial \(R\) has the same steps in the other order.
\end{lemma}

\begin{proof}
We prove the positive braid comparisons explicitly.
In \(R\) the two inverses cancel by the descents in
Lemma~\ref{gtail:charts}.  This gives the positive
lift of \(s_2s_1 h\) of length \(\ell(h)-2\).
For \(Q\) move its two initial letters to the end,
giving the lift of \(h\theta(s_2s_1)\) of length
\(\ell(h)+2\).  Indeed \(h\) is increasing on the three
highest positions, including at \(s=4\).  The two
permutations in the twisted coset are therefore related
by conjugation by \(s_1s_2\).

For the first of them, \(s_2s_1 h\omega_N\), distinguish the
short cycle.  Its low and high coordinates in increasing
order of the respective subscripts are
\[
         L_{4i-1}\quad(1\le i\le a),\qquad
         H_{4i+1}\quad(1\le i<a).
\]
It alternates between these two lists, starting low.
The complementary lists belong to the long cycle.
Within them the permutation is the cube of the
alternating cycle starting high.  This follows by
advancing by \(s+2\) on the outer list and then
replacing the destinations \(1,2,3\) by \(3,1,2\),
respectively.  More explicitly, let \(M=3a\).
For the short lists, low \(i<a\) goes to high \(i\),
high \(i\) to low \(i+1\), and the last low to the
first low.  For the long lists, low \(j<M\) goes to
high \(j+2\), high \(j<M\) to low \(j+1\), the last
low to the first low, and high \(M,M+1\) to high
\(1,2\).  In the second permutation the short low at
\(L_3\) moves to \(L_1\), and all these internal orders
are unchanged.

We now separate the two lists by adjacent interchanges.
Here is the criterion for a single interchange.  Write
\(g=w\omega_N\), where \(w\) is the current ordinary
permutation, and let \(t\) exchange adjacent coordinates
on one side belonging to different cycles.  Suppose
\(g\) reverses their numerical order and \(g^{-1}\)
preserves it.  Then \(t\) is a left descent of \(w\)
and \(\theta(t)\) a right ascent.  The right ascent
persists after removing \(t\) on the left, since \(g\)
does not stabilize this pair.  Hence the lifts of \(w\)
and \(tw\theta(t)\) are \(\mathbf t\mathbf u\) and
\(\mathbf u\theta(\mathbf t)\) for the same positive
lift \(\mathbf u\).  They have the same polynomial by
cyclicity, and the new coset permutation is \(tgt\).

Number the short coordinates \(T_1,\ldots,T_A\) in
their cycle order, with \(T_1\) low.  On each side
order coordinates from the outside towards the middle,
that is, by increasing subscript in \(L_i,H_i\).
Thus increasing subscript has opposite numerical meanings
on the two sides.  Let \(X_j\) count the long coordinates
before \(T_j\) on its side.  For \(R\) the initial values
are
\[
 X^0_{2i-1}=3i-1,\quad X^0_{2i}=3i+1,\qquad
 c_j=X^0_{j+1}-X^0_j=
   \begin{cases}2&j\text{ odd},\\1&j\text{ even}\end{cases}
                      \quad(j<A).
\]
For \(Q\) only the first value changes, to zero.
For \(j<A\) a long coordinate of index \(k<M\) on the
side of \(T_j\) goes to index \(k+c_j\) on the opposite
side, where \(T_j\) goes to \(T_{j+1}\).  The remaining
long coordinates map to their own side.  In reverse,
for \(j>1\) and \(k>c_{j-1}\) the predecessor has index
\(k-c_{j-1}\) on the opposite side.  For \(k\le c_{j-1}\)
it stays on the same side.

For \(R\) move each short coordinate inside all the long
ones on its side.  Put \(Y_j=X_j-X^0_j\).  Its desired
final value is \(M-X^0_j\) for \(j\) odd and
\(M+1-X^0_j\) for \(j\) even.  These values are
nonincreasing.  Increase the \(Y_j\) one level at a
time from left to right, skipping completed indices.
They stay nonincreasing and \(Y_j-Y_{j+2}\le3\)
throughout, since the final values two apart differ by
three.  Thus \(X_j\le X_{j+2}\) throughout, so each
increment crosses a single adjacent long coordinate
of index \(k=X_j+1\), with \(T_j\) initially outside it.

For \(j<A\) the image order is reversed.  Indeed if
\(k<M\) both images change sides and
\(X_{j+1}<k+c_j\), so \(T_{j+1}\) is still outside the
long image on the opposite side.  If \(k\ge M\) only
the short coordinate changes sides.  At \(j=A\) there
is just one crossing, with the last long low, and
\(T_1\) lies inside the first long low.  This again
reverses order.  For \(j>1\), immediately before an
increment \(Y_{j-1}\ge Y_j+1\), so
\(X_{j-1}\ge k-c_{j-1}\).  Here \(k>c_{j-1}\), so
the short predecessor lies inside the long predecessor
on the opposite side.  The inverse thus preserves
numerical order.  At \(j=1\) the short predecessor
is low and the long predecessor high, with the same
conclusion.

For \(Q\) move the short coordinates outside, decreasing
\(X_2,\ldots,X_A\) successively to zero.  Each step
crosses the long coordinate \(k=X_j\le M-1\) just
outside \(T_j\), since the earlier short coordinates
are already outside all long ones.  For \(j<A\) we
have \(X_{j+1}=X^0_{j+1}\ge k+c_j\), so both images
change sides and the short image remains inside.
For \(j=A\) the long image is high and the short image
low.  Thus \(g\) reverses numerical order.  In reverse
\(X_{j-1}=0\), so the short predecessor is outside on
the opposite side, whether or not the long predecessor
changes sides.  Hence \(g^{-1}\) preserves numerical
order.  This verifies the criterion for every step.
When \(a=1\), \(Q\) needs no interchange and the only
one for \(R\) is the crossing at \(j=1=A\).

Having separated the cycles, for \(Q\) the short cycle
is outside and for \(R\) the long cycle is outside.
An outer low-first cycle uses \(a\) lows and \(a-1\)
highs, and the high-first cube uses \(3a\) lows and
\(3a+1\) highs.  In either arrangement the final
inner interval of size \(m\) is centered.  On the
complement of its outer cycle each relative word
composed with reversal acts by reversal of that
complement.  Thus the separated coset permutation is
\((w_{\rm in}w_{\rm out})\omega_N\), with \(w_{\rm in}\)
supported on this complement.  In particular the
inner cycle is the first induction.  The products are
reduced because \(w_{\rm out}\) takes the reversed
inner interval increasingly onto the inner interval.
Their lengths for \(Q,R\), respectively, are
\[
 3(m+3a)+(m+B+a-1)=\ell(h)+2,\qquad
 (m+a-1)+3(m+A+3a)=\ell(h)-2 .
\]
Actual transitivity proves the lemma.
\end{proof}

\subsection{The equal sizes and the single insertion}

\begin{lemma}\label{gtail:equal}
The relative polynomial \(P(\mathbf h)\) is the product
of two successive ordinary unitary words of size \(s=4a\).
The polynomials \(S^\pm\) are supported on the same
pairs of labels.  If the lower target \(H\) is obtained
from \(S\) by moving \(u\) to \(v=u+2s\), let
\((i_1,j_1)\) denote the degree and weight of this product,
and put \(\delta_2={\bf1}_{u+s\in S}\).  Then at \(H\)
the two indicated entries are monomials with bidegrees
\[
\begin{array}{c|cc}
             & S^+ & p_0 S^-\\ \hline
 \delta_2=0 &(i_1+2,j_1+2)&(i_1,j_1)\\
 \delta_2=1 &(i_1+1,j_1)&(i_1+1,j_1+2).
\end{array}
\]
\end{lemma}

\begin{proof}
Write \(c=s/2\).  On the low side call the odd and even
coordinates \(O_i=L_{2i-1}\), \(E_i=L_{2i}\),
\(1\le i\le c\), and use their mirrors on the high side.
The ordinary permutation \(h\) advances by one on each
of the two lists
\[
 O_1,\ldots,O_c,\omega_N O_1,\ldots,\omega_N O_c
 \quad\text{and}\quad
 E_1,\ldots,E_c,\omega_N E_1,\ldots,\omega_N E_c .
\]
For \(i=2,\ldots,c\) move \(O_i\) to the left across
\(E_{i-1},\ldots,E_1\) in that order, and make the
mirror interchange at each step.  The current permutation
\(w\) still acts by the indicated cycles in the relabeled
coordinates.  For the adjacent pair \(E_j,O_i\) the images
are \(E_{j+1},O_{i+1}\) in increasing order if \(i<c\).
At \(i=c\) the second image is the first odd high
coordinate, with the same ordering.  The inverse images
are in decreasing order, since \(O_{i-1}\) already
precedes every even low and the predecessor of \(E_j\)
is \(E_{j-1}\) or the last even high.

Let \(p=t\theta(t)\) be the two commuting interchanges.
By mirror symmetry both factors are left descents and
right ascents of \(w\).  The images of the exchanged
pairs lie outside both pairs, so both right ascents
persist after removing the left factors.  Hence the
lifts of \(w\) and \(pwp\) have the form
\(\mathbf p\mathbf u\) and \(\mathbf u\mathbf p\).
Cyclicity and \(\theta(\mathbf p)=\mathbf p\) preserve
the relative polynomial.  At the end the odd cycle
is outside and the even cycle inside, each advancing
by one on its outer list.  These are the two ordinary
words of size \(s\), with additive lengths because the
outer word fixes the whole inner interval pointwise.
Actual transitivity gives the first assertion.

Next group each successive pair of low positions together
and do the same for the highs.  Let \(\widehat h\) be
the permutation advancing the resulting \(s\) blocks
of size two by one, increasing within each block and
fixing the middle \(m\) positions.  Then
\[
          \mathbf h=\mathbf s_1\mathbf s_{N-1}
                                        \widehat{\mathbf h}.
\]
Indeed the two crossing pairs go to the opposite side
in reverse order, giving precisely the two extra
inversions.  The effective permutation
\(\widehat h\omega_N\) advances by \(s/2+1\) on the
\(s\) blocks, a single cycle since \(4\mid s\).
Each transition uses the unitary Frobenius on a
two-dimensional block, so the return after \(s\) steps
is split over \(q^s\).  The rational block Levi is
\(\mathrm{GL}_2(q^s)\times U_m\).

Let \(D_\nu\) denote the relative polynomial for
\(\widehat{\mathbf h}\) from this Levi with labels
\(\nu\vdash2\) and \(\mu\), at the chosen target.
Then for \(j=0,1,2\),
\[
 P(\mathbf s_1^j\mathbf s_{N-1}\widehat{\mathbf h})
    =\sum_{\nu\vdash2}D_\nu P^+_{\nu,\Delta_2^{j+1}} ,
\]
where \(P^+\) uses split flags over \(q^s\).
Indeed insert any ordinary probe on the middle block
and use transitivity through the block Levi.  Number
the moving blocks cyclically so that the local flags
\(B_i\) have galleries from \(B_i\) to \(F_2(B_{i+1})\)
with \(F_2\) the unitary Frobenius on two coordinates.
Their lengths are \(j\) and one on the two marked blocks
and zero elsewhere.  Applying \(F_2^{i-1}\) on the
\(i\)-th gallery concatenates them into a gallery from
\(B_1\) to \(F_2^s(B_1)\) of length \(j+1\).  The
inverse uses only inverse Frobenius maps.  This
identification is equivariant for the rational group,
and the middle probe is unchanged.  Cancelling the
probe matrix gives the formula with the indicated
coefficient \(\mu\).

The three values \(j=1,2,0\) give respectively
\(P(\mathbf h), S^+, S^-\), using direct cancellation
for \(S^-\).  The local entries are
\[
 \begin{array}{c|ccc}
      &\Delta_2&\Delta_2^2&\Delta_2^3\\ \hline
 (2)  &p_0&p_0^2&p_0^3\\
 (1,1)&z&z^2&z^3 .
 \end{array}
\]
For \(\Delta_2\) use the projective line minus its
rational points.  The remaining columns follow from
Theorem~7.1 of \cite{ZConcentration}, starting with the rational
flag set and with \(\Delta_2\), respectively.  Both
local rows are nonzero in each column, so all three
relative polynomials have the same support.

At the particular \(H\) in the lemma the two successive
\(s\)-moves have a unique order, determined by the
occupancy of \(u+s\).  Thus the full-twist calibration
has total multiplicity one.  The only supporting local
label of size two is the row for \(\delta_2=0\) and the
column for \(\delta_2=1\).  Indeed the coefficient up to
sign is that of \(s_H\) in
\(s_\mu\psi_s(s_\nu)\), by the same torus transitivity
as in Lemma~\ref{gsq:cable}.  Its one changed runner
gives a ribbon of size two of that shape.  Comparing
the local label polynomials gives the table.
\end{proof}

\subsection{The endpoint calculation}

\begin{proof}[Proof of Theorem~\ref{gtail:formula}]
First work with \(a\ge1\).  Suppose as in the proof of
Theorem~\ref{gsq:formula} that a removal at \(x+2\)
or \(y\) is possible.  Its resulting beta-set \(H\)
comes from \(S\) by the single move \(u\mapsto v=u+2s\).
The closed piece is excluded at the given weight for
the same reason as there.  In addition to \(\delta_2\)
in Lemma~\ref{gtail:equal} put
\[
        \delta_1={\bf1}_{u+A\in S},\qquad
        \delta_3={\bf1}_{u+B\in S}.
\]
The weight \(j_1\) of that lemma is \(4(m+v-k)\).
We require weight \(j_1\) in the first case and
\(j_1+8\) in the second.

We first compare \(Q\) and \(p_0^2 R\) at \(H\).
By Lemma~\ref{gtail:orders} a contributing chain must
pass through either \(u+A\) or \(u+B\).  There is one
loss and one gain in the beta-set, so the two moves
must cancel at their remaining site.  The following
table gives the condition for an occurrence in each
column at the specified weight.
\[
\begin{array}{c|cc}
              &Q&p_0^2 R\\ \hline
   j_1        &\delta_1=1&\delta_1=0\\
   j_1+4      &\delta_3=0&\delta_3=1 .
\end{array}
\]
For example in \(Q\), moving \(u+A\) to \(v\) and
then \(u\) to \(u+A\) gives
\(3(m+v-k)+(m+B+u+A-k)=j_1\).
Moving \(u\) to \(u+B\) first instead gives
\(3(m+u+B-k)+(m+B+v-k)=j_1+4\).
For \(p_0^2R\), using \(A\) first gives weights
\[
 \begin{aligned}
  (m+u+A-k)+3(m+A+v-k)+4 &= j_1 &&(\delta_1=0),\\
  (m+v-k)+3(m+A+u+B-k)+4 &= j_1+4 &&(\delta_3=1).
 \end{aligned}
\]
Here \(B-3A=4\).  In particular
there is exactly one occurrence across the two columns
at each weight and there are no other weights.

In the first two sequences of \eqref{gtail:fourtriangles}
the left terms together have exactly one copy at
weight \(j_1\), in degree \(i_1+1+\delta_2\).
At \(j_1+4\) they have exactly one in degree
\(i_1+4-\delta_2\).  This follows by multiplying the
table in Lemma~\ref{gtail:equal} by \(G_0\).
At either weight one of the two left terms vanishes,
so the corresponding middle-to-right map is an
isomorphism in every degree.  In the remaining sequence
one of the middle and right terms vanishes by the
preceding weight table.  If \(Q\) is the nonzero
column its degree is that of the left occurrence.
If \(p_0^2 R\) is the nonzero column its degree is
one less, by the boundary map to the next degree of
the left occurrence.

Now the four charts have polynomials
\[
         G_0 O,\quad p_0G_0 S^+,\quad
                 p_0^2 G_0 S^-,\quad p_0^3 G_0 W .
\]
The two middle charts have weights in
\([j_1+2,j_1+6]\), excluding both required weights.
Multiply the third sequence of \eqref{gtail:fourtriangles}
by \(G_0\) and the fourth by \(p_0^2G_0\).  At either
required weight the third sequence identifies the
first chart with \(G_0^2Q\) in each degree.  In the
fourth the middle term vanishes, so the boundary map
identifies degree \(i\) of the last chart with degree
\(i+1\) of \(G_0^2p_0^2R\).
Thus only one chart contributes at each endpoint.
At the lower endpoint the two factors \(G_0\) contribute
degree two, and at the upper they contribute four.
We obtain
\begin{equation}\label{gtail:degree}
 i-i_1=
  \begin{cases}
    1+2\delta_1+\delta_2 &(u,v)=(x+2,y),\\
    8-2\delta_3-\delta_2 &(u,v)=(x,y-2).
  \end{cases}
\end{equation}
This reasoning uses only the forced isomorphisms in
the indicated rank-one sequences and the presence of
the desired constituent in the restriction.

To compare \eqref{gtail:degree} with \eqref{gsq:degree},
extend the function \(f_{s/2}\) in \eqref{gfour:degree}
by zero on negative inputs and by two above \(s\).
Write \(f_*\) for this extension.  In the two-step
calculation of \(i_1-j_1\), an entry at \(u+b\) other
than \(u,u+s,v\) contributes
\(f_*(b)+f_*(b-s)\).  An occupied \(u+s\) contributes
two in total, since the move from it is then performed
first.  For even \(0<b<s\) the sum is one, and for
even \(s<b<2s\) it is three.  For odd \(b\) it is
zero below \(2a\), two between \(2a\) and \(6a\),
and four above \(6a\).  In \eqref{gsq:degree} the
corresponding jumps, measured from \(x\), occur at
\(4a+1\) on even inputs and at \(2a+1/2,6a+3/2\)
on odd inputs.  With \(u=x+2\) the difference is
one for the position \(u\), two for the occupied
position at offset \(A\) from \(u\), and one at
offset \(s\).  Every other position agrees.  With
\(u=x\) the
differences are minus two at offset \(B\) and minus
one at offset \(s\).  The position \(v\) is vacant
and \(y-1\) counts four times in both computations
in this latter case.  Including the weight differences
gives precisely \eqref{gtail:degree}.

The reduction to endpoints at the end of
Section~\ref{gsq:section} applies unchanged.  In fact
all charts outside the closed piece are supported on
chains of upward hooks by \eqref{gtail:fold}, the last
two rank-one sequences of \eqref{gtail:fourtriangles},
and Lemmas~\ref{gtail:orders} and~\ref{gtail:equal}.
Thus any removal above \(y+2\) on the same progression
again forces the closed step and gives the same increase
by eight.  Move the finitely many upper beads out of
the way and use the same commuting square at \(y-2\).
This proves the formula for \(a\ge1\).

Finally let \(d=2\) and \(r=1\), without using any of
the four-line calculations.  For the empty word
we have Harish--Chandra induction on adding
the two-hook, in degree and weight zero.  For
\(\mathbf c=\mathbf v_1^2\) the relation
\(\mathbf c\boldsymbol\pi_I=\boldsymbol\pi_G\)
gives the absolute shifts directly.  Insert the local
probe \(\boldsymbol\pi_I\mathbf y\) before \(\mathbf c\).
Since \(\mathbf c\) commutes with inner letters, the
ordinary ambient word is \(\boldsymbol\pi_G\mathbf y\).
By Theorem~7.1 of \cite{ZConcentration}, this multiplies the ambient
probe rows by \(z^{2d_\lambda}t^{2C_\lambda}\) and the
local probe rows by \(z^{2d_\mu}t^{2C_\mu}\) compared
with the ordinary choice.  Cancelling the unshifted
probe matrix as in \eqref{rwt:calibrate} gives
\[
              i=2(d_\lambda-d_\mu),\qquad
              j=2(C_\lambda-C_\mu).
\]
This uses the same positive ordinary probe comparison,
valid also for \(m=0,1\), when the inner full twist
is the identity.  The contents give \(j=4(m+y-k)\)
and \(i-j=2\Delta a=4\#S_{>y}
+2{\bf1}_{x+1\in S}\), exactly \eqref{gsq:degree}
since \(f_1(1)=2\).  For \(m=0\), for instance, the
two labels in the additional twist have bidegrees
\((4,4)\) and \((2,0)\).  The ordinary choice gives
both at \((0,0)\).
\end{proof}

\begin{corollary}\label{gtail:all}
For every size \(d\) of Section~\ref{b:cycles} the
relative polynomial has a closed expression in the
source beta-set and the position of the moved bead.
Use \eqref{godd:degree} at odd sizes,
\eqref{gfour:degree} at multiples of four, and
\eqref{gsq:degree} for the square at sizes congruent
to two modulo four, with the ordinary two-hook exception
as above.  These expressions are independent of the
defining field.  Successive induction multiplies these
matrices, and for repeated equal sizes with the same
word all chains at fixed endpoints have the same
degree and weight.
\end{corollary}
\begin{proof}
Only the last assertion requires comment.  The degree
statement is Corollary~9.7 of \cite{ZConcentration} for the
ordinary choices, and follows by the displayed
full-twist shifts also for the additional square at
size two.  The weights telescope by \eqref{rwt:shift}.
\end{proof}

\begin{example}[The first square of size \(8a+2>2\)]
For \(m=0,\ k=d=10\) the word has length \(18\).
The offset function at \(1,\ldots,9\) now takes the values
\[
              0,\ 1,\ 2,\ 1,\ 2,\ 3,\ 2,\ 3,\ 4 .
\]
For \(x=4\) one crosses the first five offsets. Hence
\(\lambda=(5,1^5)\), \(j=16\) and \(i=16+6=22\).
The next hook \((6,1^4)\) has weight \(20\) and degree
\(24\). The repeated values of the offset function
explain why the quadratic expression for size six does
not extend unchanged to this case.
\end{example}

\begin{proof}[Proof of Theorem~\ref{mainB}]
The signed formula in \textup{(i)} is the last expression
for \(i-j\) in Theorems~\ref{coh:formula} and~\ref{dcoh:formula}.
For \textup{(ii)} put \(d=b\) and \(2\kappa=c\) in
Theorem~\ref{godd:summary}, treating the ordinary choice
at size two separately. These two calculations fix the
absolute degree of every nonzero entry. In \textup{(iii)},
the multiplication law follows from the contracted product
of \cite[Proposition~7.19]{PDM}, as in \eqref{b:trans}.
The common degree at equal sizes follows from the fixed-word
concentration of \cite[Theorem~1.1]{ZConcentration}, and
the weights in \eqref{rwt:shift} telescope. Finally
Corollaries~\ref{coh:all} and~\ref{dcoh:all} identify the
products in \textup{(iv)} with the graded cohomology of
a minimum. The conjugacy comparison in
Section~\ref{b:ordinary} transports the polynomial to
every minimum.
\end{proof}

\end{document}